\documentclass[10pt]{article}
\usepackage[letterpaper,margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+latxfont.map}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Output Complexity and Optimizer Geometry in Tensor Approximation},pdfauthor={Jonathan M. Alter},pdfsubject={Tensor approximation, output complexity, optimizer geometry and attainment}}
\usepackage{enumitem}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\nrm}[1]{\left\|#1\right\|}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\title{Sharp Output Complexity and Optimizer Geometry\protect\\in Tensor Approximation}
\author{Jonathan M. Alter}
\date{December 30, 2026}
\begin{document}
\maketitle
\begin{abstract}
For ordinary three-way tensor approximation over the real and complex fields, we prove a universal literal-output bound: at rank budget $r$, input length $L$, and additive squared accuracy $2^{-p}$ (or relative factor $1+2^{-p}$ for positive infimum), rational or Gaussian-rational factor lists and reconstructed arrays have combined binary length $2^{O(r^2)}(L+p+1)^{O(1)}$. Together with the published lower bounds of \cite{alter}, this identifies the sharp quadratic exponent at fixed relative accuracy on polynomial-size inputs. We realize affine and quartic optimizer geometries, independent field attainment decisions, and sharp cancellation-mass laws. An explicit calibrated source combines fixed-relative output hardness, independent attainment, certified distinguished-subarray rank, proportional surplus, exact rational packet prices, and high-accuracy noncompact polynomial witness recovery. On that family we derive spectral and structural extraction, implicit determinant and moment certificates, and exact price-preserving block criteria. For any satisfiable Boolean verifier, a single-instance construction forces direct accepting-code recovery from every short competitive factor list. The alternative is a certified exponentially long literal output, which permits an output-sensitive search fallback; it does not imply an all-list direct decoder. A distinct attained-donor variant gives direct recovery even on hard long lists, with a controlled but not necessarily rational or field-common price offset. We also characterize zero infima of supplied binomial-square residuals and structured overlapping monomial objectives. Literal size, compressed expressions, direct recovery, and algorithmic runtime remain distinct.
\end{abstract}
\par\smallskip
\noindent{\small\textbf{AI assistance.} This research was directed by Jonathan M. Alter and developed with substantial assistance from ChatGPT 6.3 Astra and other AI research agents in conjecture generation, proof development, mathematical checking, literature exploration, and manuscript preparation. No independent human verification of the proofs is claimed.}
\section{Introduction and conventions}
Tensor approximation separates the numerical value of an infimum from the resources needed to exhibit a near-minimizer. Nonattainment is classical \cite{desilva}; the hard families of \cite[Theorems 12.1 and 12.5]{alter} show that a simple optimal value can coexist with expensive literal output. Here the first main result gives the matching universal upper bound (Theorem~\ref{thm:upper}).

The paper then asks which optimization information an ordinary low-rank fit can encode and recover. Theorems~\ref{thm:affine}--\ref{thm:precision} establish the optimizer geometries, field switches, value transfer and mass/precision laws underlying the construction. The joint formulation of Theorem~\ref{thm:joint} describes the required source interfaces; Theorem~\ref{thm:fixedmenu} gives a rational calibration and Theorem~\ref{thm:explicitmenu} explicitly discharges those interfaces for the specified source menu, with no inherited donor price table.

The remaining results separate three types of witness recovery: structured analytic or algebraic recovery from supplied or generated spectral data; direct recovery through verifiable codes and certified price-preserving blocks; and recovery by a single-instance verifier inside the source itself. Theorem~\ref{thm:directlong} preserves the calibrated source and reads every short competitive list directly, with a certified large-literal-output alternative. Theorem~\ref{thm:alllistvariant} reads even long lists directly in a separate attained-donor variant, but its unknown price offset need not be rational or common to the two fields. These are complementary statements, not one assertion of simultaneous exact rational pricing and all-list direct recovery. The binomial and overlapping monomial results identify concrete objective classes with usable witness certificates or coefficient-side formulas. A final price-isolation result distinguishes knowing the exact price from recovering it from a competitive list. Throughout, the accompanying proof record \cite{jointproof} supplies detailed local source locators and precise dependency conditions. Numerical Section references in proof maps without a named work refer to local sections of that proof record, except when explicitly identified as this article.

An input $T\in\Q^{d_1\times d_2\times d_3}$ is stored as a dense array with its dimensions and binary rational entries. Write $L$ for its binary length, $\F=\R$ or $\C$, and
\[
 E_{r,\F}(T)=\inf_{X=\sum_{i=1}^r a_i\otimes b_i\otimes c_i}
                 \nrm{T-X}_F^2 .
\]
Zero terms are allowed. A literal factor list uses ordinary rational coordinates over $\R$ and Gaussian-rational coordinates over $\C$, represented by explicit binary numerators and denominators. The literal array of such a list means its full, exact reconstructed array in the same representation. All logarithms are binary. The bounds in this article are for existence of these representations, not for their construction in a prescribed running time.
 
\begin{theorem}[Universal literal output upper bound]\label{thm:upper}
Let $r\ge1$ and $p\ge0$ be integers. If $E=E_{r,\F}(T)>0$, there exists a literal list of rank at most $r$, with squared loss at most $(1+2^{-p})E$, whose combined binary length with its full reconstructed array is at most
\[
                 2^{O(r^2)}(L+p+1)^{O(1)} .
\]
For arbitrary $E\ge0$ the same length bound holds at squared loss at most $E+2^{-p}$. The constants in the asymptotic notation are absolute.
\end{theorem}

In the fixed-relative-slack setting of \cite[Theorem 12.1]{alter}, for each fixed $A>1$ that theorem supplies polynomial-size inputs requiring $2^{\Omega(r^2)}$ bits in each of the literal-list and literal-array models at actual budget $r$. Apply Theorem~\ref{thm:upper} with fixed $p$ such that $1+2^{-p}\le A$. The result is a matching $2^{\Theta(r^2)}$ worst-case exponent for either literal model on those polynomial-size families, over either field. The upper bound is independent of the construction and applies also at an actual budget $j=\Theta(r)$ in the proportional-surplus formulation of \cite[Theorems 12.1 and 12.5]{alter}; its proof does not use the lower-bound theorem. We explicitly rely on the published lower theorem for sharpness, rather than reprove it. The certified starting rank in those constructions belongs to a distinguished subarray, not to the full positive-error target.

\section{A quantitative polynomial infimum lemma}
We first bound the encoding cost of approaching an arbitrary nonnegative sextic infimum. The regularization and finitely many pure-power reductions are related to the value-comparison method in \cite[Section 9]{alter}; the quantitative encoding estimate below is given in full.

\begin{lemma}[Sextic near-minimizers]\label{lem:sextic}
Let $f\in\Q[x_1,\ldots,x_n]$, $n\ge1$, be nonnegative on $\R^n$, of total degree at most six, with coefficient bit lengths at most $B$. Put $m=\inf f$. If $m>0$, then
\[
 m\ge 2^{-2^{O(n)}(B+1)} .
\]
For every integer $s\ge0$ there exists a dyadic point $x$ with $f(x)\le m+2^{-s}$ and coordinate bit lengths at most $2^{O(n)}(B+s+1)$.
\end{lemma}
\begin{proof}
For $t>0$, let $g_t(x)=f(x)+t\sum_i x_i^8$ and $v(t)=\min_x g_t(x)$. Coercivity gives a minimizer. The value is continuous for $t>0$ by concavity and is nondecreasing. Testing each fixed $x$ and using $g_t\ge f$ gives $v(t)\to m$ as $t\downarrow0$. Since $v(t)\le f(0)$, all minimizing coordinates tend to zero as $t\to\infty$; hence $v(t)\to f(0)$.

At a minimizer the relations
\[
             x_i^7=-\frac{\partial_i f}{8t}
\]
hold. Consider the $N=7^n$ monomials with each exponent below seven. Reduce $g_t$ times each bank monomial by repeatedly substituting a displayed relation wherever a seventh power occurs; use any fixed choice rule. Each replacement decreases total degree (the derivative has degree at most five). There are at most $6n+8$ replacements along a root-to-leaf path. The resulting row matrix has the nonzero bank evaluation vector (its constant entry is one) as an eigenvector of eigenvalue $v(t)$. No normal-form uniqueness is required.

Choose a common integer denominator $D$ of the coefficients of $f$ with $\log D=O((n+1)^6(B+1))$. Multiplying the row matrix minus $zI$ by $(8Dt)^{6n+10}$ clears denominators. Entries of the resulting matrix are integer polynomials of degree $O(n+1)$ and logarithmic coefficient one-norm at most $\operatorname{poly}(n)(B+1)$: each elimination branches into at most $(n+6)^6$ terms, has the indicated length, and uses cleared coefficients or their derivatives. The determinant is nonzero by its leading $z$ coefficient. Divide out the largest common power of $t$ to obtain an integer polynomial $Q(t,z)$ with $Q(0,z)$ not identically zero and $Q(t,v(t))=0$ for every $t>0$. The determinant expansion bounds its degrees and logarithmic coefficient one-norm by $2^{O(n)}(B+1)$; its $z$ degree is at most $N$. Taking the limit gives $Q(0,m)=0$. Factor out any zero root and apply the usual reciprocal root bound for nonzero roots of an integer polynomial, $|u|\ge(1+\max_i|a_i|)^{-1}$ when the nonzero constant coefficient is an integer. This proves the positive-infimum lower bound.

If $f(0)\le m+2^{-s}$, the zero point suffices. Otherwise choose a dyadic $q$ strictly between $m+2^{-s-2}$ and $m+2^{-s-1}$ that is not a root of $Q(0,z)$. The mesh $2^{-s-4-\lceil\log N\rceil}$ provides more than $N$ choices. Since $0\le m\le f(0)$, the chosen $q$ has bit length $O(B+s+n+1)$. By continuity and the limiting values of $v$, there exists $t>0$ with $v(t)=q$. The polynomial $Q(t,q)$ has nonzero constant term. Clearing its denominator and using the reciprocal root bound gives $t\ge2^{-H}$, for $H=2^{O(n)}(B+s+1)$ with a sufficiently large absolute constant. At a minimizing point, $t\sum_i x_i^8\le f(0)$; all coordinates are bounded in magnitude by $2^{O(H)}$. On the resulting box enlarged by one, termwise differentiation bounds the gradient one-norm by $2^{O(H)}$. Rounding the minimizing point to $O(H+s+1)$ fractional bits changes $f$ by at most $2^{-s-1}$. Since $f(x)\le v(t)=q$ before rounding, the result follows.
\end{proof}

\section{Proof of the universal bound}
\begin{proof}[Proof of Theorem~\ref{thm:upper}]
For each mode let $d'_i$ be the rank of the corresponding matrix unfolding. If $d'_i\le r$ in all modes, choose independent rational columns of the unfoldings as bases for their ranges. The product of the three orthogonal range projections fixes $T$. Projecting a competitor cannot increase its loss or rank. It follows that the same infimum is obtained by taking all factors in these rational bases. Splitting complex coefficients into real and imaginary parts where necessary, the resulting loss is a nonnegative rational sextic in at most $2r\sum_i d'_i\le6r^2$ real variables. Its coefficients have polynomial bit length in $L$ by expansion and rational fraction arithmetic.

Lemma~\ref{lem:sextic} with $s=p$ gives additive accuracy. For positive relative accuracy use the lower bound on the positive infimum in that lemma and take $s=p+\lceil 2^{O(r^2)}(L+1)^{O(1)}\rceil$ sufficiently large that $2^{-s}\le2^{-p}E$. The two singly exponential bounds multiply to $2^{O(r^2)}$. The zero tensor is immediate.

Otherwise one unfolding contains a nonsingular $(r+1)$-square submatrix $M$. Clearing denominators by their product bounds $|\det M|$ below by $2^{-O((r+1)L)}$. The smallest singular value is at least $|\det M|/\max(1,\nrm{T}_F)^r$ by the singular-value product. Every rank-$r$ competitor restricts to a singular matrix on these rows and columns. Acting on a unit null vector of the restricted competitor shows that its squared loss is at least the square of that singular-value lower bound, independently of the fitting field. In this case $E\ge2^{-\operatorname{poly}(L)}$ because $r+1$ is at most a dense unfolding dimension.

Put $\delta=2^{-p}\min(1,E)>0$. Choose a rank-at-most-$r$ fit $X$ of loss at most $E+\delta/4$. Then $\nrm{X}_F\le2\nrm{T}_F+1=:U$; if $X=0$, the claim follows. In each mode choose an orthonormal frame spanning the factors of a list for $X$. Round the frame, not the individual (possibly enormous cancelling) factors, to dyadics with Frobenius error at most $\eta=\delta/(100U^2)$. Complex entries are rounded in their real and imaginary parts. Each entry uses $\operatorname{poly}(L)+O(p)$ bits; frames have full column rank since $\eta<1$. Let $P_i$ be orthogonal projection to the rounded span. For a unit vector in the original span, its distance to the rounded span is at most $\eta$, using the same coefficients in the rounded frame. Thus for $Y=(P_1\otimes P_2\otimes P_3)X$,
\[
 \nrm{Y-X}_F\le3\eta U.
\]
Here the product projections telescope and each has norm one. Since $\nrm{T-X}_F\le U$, the squared loss increases by at most $6\eta U^2+9\eta^2 U^2\le\delta/4$. The restricted sextic in the rounded bases has at most $6r^2$ real variables and coefficient bit length polynomial in $L+p+1$; its infimum is at most $E+\delta/2$. Apply Lemma~\ref{lem:sextic} with $s=\lceil\log(2/\delta)\rceil$ to get loss at most $E+\delta$. This suffices for both claims.

Finally, expanding the rounded rational frames, taking products, and summing at most $r$ terms increase the bit lengths by at most a polynomial factor in the dense input length, besides polynomial factors in $r$ absorbed by $2^{O(r^2)}$. The number of literal coordinates in both the list and reconstructed array is polynomial in $L$ whenever this nontrivial rank bound is needed. At larger budgets allowing a coordinate-fiber expansion, an exact rational list is obtained by elementary expansion; zero padding, if required, costs at most a polynomial in $r,L$. Thus the combined encoding bound holds.
\end{proof}

\section{Affine optimizer sets and rational prices}
The following construction is independent of the hard family of \cite{alter}. Identify a three-way array with a matrix of vectorized two-mode slices. For a linear subspace $U$ of the two-mode matrix space, write $P_U$ for its orthogonal projector. The projections used to construct the rational input coefficients, such as $P_U$ and $P_A$, are rational.

\begin{theorem}[Affine solution sets at proportional surplus]\label{thm:affine}
Given rational affine quadratic equations in $n\ge1$ explicit variables and a fixed $c>0$, there is a polynomial-size rational three-way tensor with a distinguished subarray of common border rank $r$ such that, for every integer $r\le j\le r+\lfloor cr\rfloor$, its squared optimal error is a positive explicitly computable integer, the same over both fields. Attainment over $\F$ is equivalent to feasibility over $\F$. At rank $r$ its optimal arrays are semialgebraically homeomorphic, in real coordinates, to the solution set over $\F$ times a finite sign set. A separate single-budget version can remove the signs.
\end{theorem}
\begin{proof}
Use left coordinates $(t,x,p)$ of sizes $1,n,m$ and right coordinates $(s,y,z,q)$ of sizes $1,n,n^2,m$. Here $z_{ij}$ denotes the coordinate for an ordered pair. Define a linear subspace $U$ of matrices by specifying the equations on a product:
\[
 x_i s=t y_i,\quad x_i y_j=t z_{ij},\quad
 p_i s=t q_i,\quad p_i q_i=ts,\quad p_iq_j=p_jq_i.
\]
Impose each original equation linearly with monomials $ts,x_i s,x_i y_j$ representing $1,x_i,x_ix_j$. Denote the coordinate spaces by capital letters, and set
\[
 A=X\otimes(Q\oplus Z)\ \oplus\ P\otimes(Y\oplus Z),
 \qquad a=\dim A,\qquad r=a+1 .
\]
Then $A\subset U$. Choose an integer $m$ with $\binom m2>1+c(a+1)$; this is possible at polynomial size since $a=n(m+n^2)+m(n+n^2)$.

Classify the nonzero products in $U$. If $t=0$, then $s=0$ (otherwise the entire left vector is zero). The rank-at-most-one symmetric matrix $p q^\top$ has zero diagonal, hence is zero: the principal two-row minors force every off-diagonal entry zero over either field. Also $xy^\top=0$. The product therefore belongs to $A$. If $t\ne0$, then $s\ne0$, because otherwise all right coordinates vanish. Up to a nonzero overall scale the remaining products are exactly
\[
             (1,x,p)\otimes(1,x,x\otimes x,p),
               \qquad p_i\in\{1,-1\},
\]
where $x$ solves the original system. The signs are the same over either field.

Take the slice matrix $M=P_U+P_A$. Its rational projectors are found by rational elimination and Gram inversion; their bit costs are polynomial by determinant bounds. Given a plane $W$ spanned by at most $j$ product matrices, the best slice matrix in $W$ is $P_W M$ and is realized by expanding columns in a product basis. The captured squared norm is
\[
             \tr(P_W P_U)+3\tr(P_W P_A)\le j+3a .
\]
Equality holds precisely when $\dim W=j$ and $A\subset W\subset U$.

To realize the bound as an infimum, put $k=j-a$ and start with the coordinate-product basis of $A$. Fix one coordinate $z_*$ in $Z$. For each basis element $e_i\otimes z_*$ in $P\otimes Z$, replace it by $e_i\otimes(z_*+h f_i)$, where $f_i$ is the corresponding $Q$ coordinate. Add the $k$ products
\[
         (e_i+e_l)\otimes(z_*+h(f_i+f_l))
\]
for distinct unordered pairs $i<l$. Subtract the two modified basis elements and divide by $h$; this gives $e_i\otimes f_l+e_l\otimes f_i$. These independent symmetric off-diagonal vectors belong to $U\cap A^\perp$. As $h\to0$, the planes converge to an equality plane, by continuity of orthogonal projection on independent frames. Consequently
\[
                 E_{j,\F}=\dim U-j>0 .
\]
The strict inequality follows from the available $\binom m2$ off-diagonal directions. For the distinguished subarray, take the third-mode columns indexed by the $a$ coordinate products of $A$ and one $P_i Q_l$ coordinate, $i<l$. They have matrix rank $a+1$, and the extra column is half the corresponding symmetric off-diagonal direction. The same one-pair limiting construction gives border rank at most $a+1$. Thus its border rank over either field is exactly $r$.

An equality plane must contain a product outside $A$, hence a solution. Conversely fix a solution $x$ and vary the signs of $p$. Modulo $A$, the resulting product classes span at least $\binom m2$ dimensions: their entries $p_ip_l$ for $i<l$ are mutually orthogonal functions under uniform signs. Choose $k$ independent classes and adjoin the basis of $A$. The equality condition proves attainment at every specified budget. Every optimal array is $P_W M$ for an equality plane; this follows from orthogonal least squares.

At $k=1$, the normalized product projected off $A$ is a vector $v$ with $v_{ts}=1$. The optimal slice matrix is
\[
                       2P_A+\frac{vv^*}{\nrm v^2}.
\]
Its $ts$ column divided by the $ts$ entry recovers $v$, and hence the coordinates $x,p$. These are continuous semialgebraic inverse maps in real coordinates, giving the claimed homeomorphism.

For a sign-free variant, delete $P,Q$ and enlarge $x$ by two dummy coordinates constrained to zero (use the corresponding $ds=bs=0$ equations), with the enlarged $y,z$ relations. Now $A=X\otimes Z$. For each dummy $i$, the product curve $(e_i+h e_t)\otimes(z_{ii}+h e_{y_i})$ has first derivative $e_i\otimes e_{y_i}+e_t\otimes z_{ii}$ in $U\cap A^\perp$, because the original equations concern only the original variables. The two independent derivatives ensure positive infimum at $a+1$; adjoining one curve to the basis of $A$ yields the limiting equality plane. The column indexed by $t z_{ii}$ gives half that derivative in the distinguished core. The preceding classification and projector recovery prove the single-budget homeomorphism without signs. Division-free polynomial equations can be reduced to quadratics by adjoining uniquely determined gate variables, preserving the graph homeomorphism.
\end{proof}

\section{Quartic objective values and projective optimizers}
\begin{theorem}[Quartic objective realization]\label{thm:quartic}
For every rational homogeneous quartic $f$ in $n\ge2$ explicit variables there is a polynomial-size rational tensor whose rank-one optimal arrays, over either field, are homeomorphic to the real unit-sphere maximizers of $f$ modulo sign. Its squared optimum is $C-\max_{\nrm{x}=1}f(x)$ for a computable rational $C$, and each real unit vector gives an explicit rank-one array of loss $C-f(x)$.
\end{theorem}
\begin{proof}
Symmetrize the coefficients to write $f(x)=B(x,x,x,x)$ for a symmetric four-linear form $B$, and put $K=1+\nrm{B}_1$, where the norm is the sum of absolute entries. On real unit pairs define
\[
                      H(a,b)=B(a,a,b,b)+K(a^\top b)^2.
\]
Change a sign so $a^\top b\ge0$. Write $a=u x+v y$, $b=u x-v y$ with $x,y$ orthonormal and $u^2+v^2=1$ (interpret a degenerate difference by any perpendicular unit vector). The first term is
\[
     u^4 f(x)+v^4 f(y)-2u^2v^2 B(x,x,y,y).
\]
If $m_f=\max f$ on the unit sphere, $|m_f|\le\nrm B_1$, so this is at most $m_f+4\nrm B_1u^2v^2$. Since $(a^\top b)^2=1-4u^2v^2$, the maximum of $H$ is $m_f+K$, attained only when the lines coincide with a maximizing line of $f$.

Represent $H$ by a rational symmetric matrix $G$ on $a\otimes b$, separately symmetric in the two indices of $a$ and of $b$, by averaging the respective swaps of coefficient indices. For complex unit pairs its Hermitian evaluation is a convex combination of real evaluations on normalized real and imaginary parts, omitting zero parts, with weights given by the products of their squared norms. This follows because the antisymmetric imaginary terms in the two outer products cancel separately. Equality forces every nonzero part onto the same real maximizing line.

Choose an integer $\lambda>1+\nrm G_1$ of polynomial bit length. Construct a rational matrix $R$ with $RR^\top=G+\lambda I$ using, for each off-diagonal pair, the signed vector weight $|G_{il}|(e_i\pm e_l)(e_i\pm e_l)^\top$ and positive diagonal remainders. Any positive rational weight $a/b$ is a sum of polynomially many rational squares: expand $ab$ in binary, express odd powers of two as two equal squares, and divide the roots by $b$. Hence $R$ has polynomial size and full row rank.

Use $R$ as the tensor slice matrix. Projection onto a product line captures $\lambda+H(a,b)$ for real pairs and the corresponding Hermitian value otherwise. In particular the correct rational constant is
\[
                     C=\nrm R_F^2-\lambda-K.
\]
For $a=b=x$ this gives loss $C-f(x)$. Full row rank implies positive residual and allows recovery of the line projector by right inversion from the optimal array. The map from compact projective maximizers is continuous and injective because $x\otimes x$ determines the line of $x$; its inverse onto its image is continuous.
\end{proof}

\section{Objective-dependent attainment and escape at rank two}
The previous result transfers objective values but does not yet make attainment depend on an objective threshold. The next construction combines an attained quartic branch with a rank-two tangent degeneration. Let $\mathcal M(Y)$ denote the sum of Frobenius norms of the simple tensors in a specified list representing $Y$.

\begin{theorem}[Threshold and sharp escape law]\label{thm:threshold}
Let $f$ be a rational homogeneous quartic as in Theorem~\ref{thm:quartic}, $q\in\Q$, and $m=\max_{\nrm{x}=1}f(x)$ over real vectors. There exists a polynomial-size rational three-way tensor at budget two with common real and complex squared optimum
\[
                         E=C-\max(q,m)>0
\]
for an explicit rational $C$. Attainment holds precisely when $m\ge q$, including equality. When attained, the optimal arrays are homeomorphic to the projective maximizers of $f$. Every real unit vector gives a list of squared loss $C-f(x)$. If $m<q$, the infimal list mass $\mathcal M$ among fits of squared loss at most $E+\epsilon$ is $\Theta(\epsilon^{-1/4})$ as $\epsilon\downarrow0$, with constants allowed to depend on the instance. If $m>q$, every sufficiently accurate full-span fit permits recovery of a real near-maximizer by the explicit operations given below.
\end{theorem}
\begin{proof}
Extend both matrix indices by $0,1$ disjoint from the quartic index set $I$. Put $A=e_0e_0^\top$ and $D=(e_0e_1^\top+e_1e_0^\top)/\sqrt2$. The matrix $G'=G-KI$ from Theorem~\ref{thm:quartic} has maximum $m$ on unit products, real or complex. Choose an integer $\lambda>2+\nrm{G'}_1+|q|$, set $B=\lambda I+G'$ on $I\times I$, $\tau=\lambda+q$, $M=\lambda+m$, and $S=\max(M,\tau)$. Choose a polynomial-bit integer $b>1+\lambda+\nrm{G'}_1+|q|$ and put $H=100b^2$. Prescribe the covariance of the slice matrix $R$ by
\[
           RR^\top=H P_A+J,\qquad J=\tau P_D+B,
\]
with the last two terms extended by zero beyond their blocks. The rational square expansion from the preceding proof realizes it (use weight $\tau/2$ on $\sqrt2 D$). Include in $R$ a pure anchor column and one pure coordinate column in the $I\times I$ block, made possible by the positive diagonal remainder. These give a distinguished subarray of common border rank two by flattening rank and their product forms. Put $C=\nrm{R}_F^2-H-\lambda$. Since $B$ is positive definite on a space of dimension at least four and $\tau>0$, $\tr J>S$, so $E>0$.

As before, optimize captured trace on planes spanned by two products (a smaller span can be extended using coordinate products). The plane spanned by $A$ and $xx^\top$ captures $H+\lambda+f(x)$. The plane spanned by $(e_0\pm h e_1)^{\otimes2}$ for real $h>0$ has orthogonal basis proportional to $A+h^2e_1e_1^\top$ and $D$, and captures $H/(1+h^4)+\tau$. These prove the two required lower bounds for the supremum.

For an arbitrary two-product plane $W$ put $d=1-\nrm{P_W A}^2$. Since $\nrm J_{\rm op}\le b$, if $d\ge1/2$ the capture is at most $H/2+2b<H$. Otherwise choose orthonormal vectors $u=P_W A/\sqrt{1-d}$ and $v\in W$ perpendicular to $u$. Then $v\perp A$ and $\langle u,Ju\rangle\le bd$. Write $V=v_{II}$, $\alpha=\langle D,v\rangle$ and $\rho^2=1-|\alpha|^2-\nrm V_F^2$.

All columns of the two generating products lie in a space $L$ of dimension at most two. From $\nrm{P_W A}^2=1-d$ we have $\nrm{P_L e_0}^2\ge1-d$. Put $w=P_L e_0/\nrm{P_L e_0}$ and express $v=w a^\top+z c^\top$ with $z$ a perpendicular unit vector in $L$ (omit the second term if $\dim L=1$). Then $z_0=0$, $\nrm{w_I}\le\sqrt d$ and $\nrm{a_I}\le\rho/\sqrt{1-d}\le\sqrt2\rho$, since the $0,I$ entries of $v$ are among the coordinates counted in $\rho$. The rank-at-most-one matrix $Z=z_I c_I^\top$ has norm at most one and
\[
                      \nrm{V-Z}_F\le\sqrt{2d}\rho.
\]
By the product bound of Theorem~\ref{thm:quartic}, the form $B-MI$ is nonpositive on $Z$ and its operator norm is at most $2b$. Consequently subtraction of the two quadratic forms incurs an error at most $4\sqrt2 b\sqrt d\rho\le6b\sqrt d\rho$. Retain the nonnegative gap $\Delta_Z=M\nrm Z_F^2-\langle Z,BZ\rangle$. Using $6b\sqrt d\rho\le18b^2d+\rho^2/2$, $S>1$, and $H=100b^2$, the deficit from $H+S$ is at least
\begin{equation}\label{eq:deficit}
    \frac H2d+\frac12\rho^2+
    (S-M)\nrm V_F^2+(S-\tau)|\alpha|^2+\Delta_Z .
\end{equation}
This also proves that the infimal squared error is $C-\max(q,m)$ over either field.

Equality requires $d=\rho=0$, so $A\in W$ and $v=\alpha D+V$. The two summands cannot both be nonzero, since their disjoint row and column blocks would make the rank at least three. A pure tangent plane $\operatorname{span}(A,D)$ has only one product line: its $0,1$ principal minor forces the coefficient of $D$ to vanish for a rank-one matrix. A pure core plane requires $M=S$ and a maximizing product $V$ (which is rank one, since the combined column span with $A$ has dimension at most two). Thus attainment is exactly $m\ge q$. Every optimal array is $P_W R$. Its column span equals $W$ since the covariance is positive definite on that plane, and the same compact projective injection argument as in the preceding theorem gives the homeomorphism. A one-dimensional span captures at most $H$, because $J$ vanishes on $A$ and has operator norm at most $b$; it cannot attain $H+S$.

For $m>q$, a fit with deficit at most $\epsilon$ has $|\alpha|^2\le\epsilon/(m-q)$ and $\nrm{V-Z}_F=O(\epsilon)$ by \eqref{eq:deficit}; in particular $\nrm{Z}_F\to1$. The retained gap bounds the loss of the normalized product relative to the maximum of $B$ by $\epsilon/\nrm Z_F^2$. Choose a nonzero normalized real component pair whose value is at least the convex average in the complex-product argument in Theorem~\ref{thm:quartic}. Change a sign so its inner product is nonnegative, form the normalized sum and difference, and take whichever real unit vector has larger quartic value, omitting a zero difference. The same symmetric four-linear expansion bounds the objective recovered this way by $f(x_*)\ge m-\epsilon/\nrm Z_F^2$. This is quantitative recovery from any sufficiently accurate full-span fit on the attained strict side.

For $m<q$, a fit $Y$ at squared loss at most $E+\epsilon$ has a plane of deficit at most $\epsilon$ and satisfies $\nrm{Y-P_WR}_F\le\sqrt\epsilon$ by orthogonal least squares. For small $\epsilon$ its span must be two-dimensional. Equation \eqref{eq:deficit} implies, after a phase choice, $u=A+O(\sqrt\epsilon)$ and $v=D+O(\sqrt\epsilon)$. In particular,
\[
                       \nrm{D^*Y}\longrightarrow\sqrt\tau>0.
\]
Indeed $D^*RR^\top D=\tau$. Any unit product $p\in W$ satisfies $p=aA+cD+O(\sqrt\epsilon)$ with bounded coefficients. Since its principal determinant on indices $0,1$ is zero, $|c|^2/2=O(\sqrt\epsilon)$. Hence $|\langle D,p\rangle|=O(\epsilon^{1/4})$, including for complex products. Expanding $Y$ in its two unit product matrices times the corresponding third-mode vectors proves $\mathcal M(Y)=\Omega(\epsilon^{-1/4})$. Conversely take $h=(\epsilon/H)^{1/4}$ in the secant construction. The captured trace is within $\epsilon$ of the supremum, since $H-H/(1+h^4)\le Hh^4$. The orthogonal basis there is obtained from the two generators by their half-sum and a difference divided by $2\sqrt2 h$. Projection coefficients are bounded as $h\to0$, so the mass of the resulting list is $O(h^{-1})$. This completes the sharp law.
\end{proof}

\paragraph{Compact affine sets with a common rational price.}
Suppose rational quadratic equations $g_i(x)=0$ include $\sum_i x_i^2=1$ over the reals. Homogenize the equations to degree two with a new coordinate $t$, writing $g_i^h$. Apply Theorem~\ref{thm:threshold} to $f(t,x)=-\sum_i (g_i^h(t,x))^2$ and $q=0$. It gives the same polynomial-bit rational price $C$ regardless of feasibility. Every projective real zero has $t\ne0$ by the sphere equation. Division by $t$ and $x\mapsto[1:x]$ identify the real solution set with the optimal arrays over either fitting field. If the set is empty, compactness gives $m<0$, and the sharp escape law applies. More generally a real homogeneous quartic $f$ with prescribed sphere upper bound $q$ realizes its projective level set $f=q$ in this manner. This threshold construction encodes the real set over both fitting fields; Theorem~\ref{thm:affine} separately addresses actual complex affine solutions and proportional surplus.

\section{Arithmetic resources and limits of compression}
The sign-free construction of Theorem~\ref{thm:affine} gives exact arithmetic consequences. Impose $x_1^2=2$ and $x_{i+1}^2=x_i$ for $1\le i<n$. Every optimal array generates a field over $\Q$ containing $x_n$, by its column ratios. The element satisfies $X^{2^n}-2=0$; Eisenstein's criterion at two gives degree $2^n$. Every exact algebraic factor list must also generate a field containing the reconstructed array. With instead $x_1=2$ and $x_{i+1}=x_i^2$, the unique recovered ratio is $2^{2^{n-1}}$. The unique array is rational by the projector formula; at least one of the numerator or denominator entries of the recovered ratio requires $\Omega(2^n)$ bits, since rational division increases bit length at most additively up to constants. These are exact optimizer statements, not fixed-relative-slack claims.

The inherited hard-array bound of \cite[Theorem 12.1]{alter} also imposes a depth lower bound for binary rational arithmetic circuits with sharing, when internal operations are restricted to $+,-,\times,/$, inputs have binary length at most $b$, and real and imaginary outputs are separate. At depth $d$ the numerator and denominator lengths are bounded by $(b+1)2^d$ (cross multiplication adds lengths and at most one bit per layer). Polynomially many outputs of total length $2^{\Omega(r^2)}$ thus require depth $\Omega(r^2)$ for polynomial $b$. This is a depth bound, not a size lower bound for circuits of sufficient depth; arbitrary free internal exponent shifts are not permitted.

Unrestricted decoding changes the problem fundamentally.
\begin{theorem}[Short unrestricted program description]\label{thm:program}
For the inputs of Theorem~\ref{thm:upper} with $E>0$, some literal rational or Gaussian-rational list and its full reconstructed array with squared loss at most $(1+2^{-p})E$ admit a single binary program of length
\[
                      O(L+\log(r+1)+\log(p+2))
\]
on a fixed universal machine, with no bound on decoding time or workspace.
\end{theorem}
\begin{proof}
Encode the tensor, the budget, the choice of field and $p$ with self-delimiting lengths. Enumerate all literal lists in length order. For each candidate list test the strict condition
\[
             \forall z\quad \operatorname{loss}(\mathrm{list})
                        <(1+2^{-p})\operatorname{loss}(z),
\]
where $z$ ranges over all rank-$r$ lists in the fitting field. Split complex coordinates into real and imaginary parts. This is a first-order sentence over the real closed field with rational data, decidable by quantifier elimination \cite{tarski}. A passing rational list exists by density, $E>0$, and the definition of an infimum: choose a list whose loss is strictly less than $(1+2^{-p})E$. Conversely the universal strict condition implies the desired weak relative bound by taking the infimum, even if the infimum is not attained. Print the first passing list and its exact reconstructed sum. The decoder is fixed, giving the stated program length. No runtime or workspace bound is used.
\end{proof}

This argument excludes a superpolynomial minimum description-length lower bound for unrestricted programs on polynomial-input families at fixed slack. It is compatible with the literal lower bound and with arithmetic-circuit depth lower bounds; it neither gives a small straight-line arithmetic circuit nor a fast decoder. It also works with any computable change in the printed output syntax.

There is a separate incompatibility between universal rational prices and an exact rational affine transfer of arbitrary real objective optima through a nonzero scalar. The homogeneous quartic $(x^2+y^2)(x^2+2xy-y^2)$ has maximum $\sqrt2$ on the real unit circle, by the eigenvalues of the symmetric $2\times2$ matrix with rows $(1,1)$ and $(1,-1)$. Every nonconstant rational affine image of this value is irrational. This does not exclude other exact value encodings, numerical comparison reductions, or separate rational-price constructions.

\section{Retaining objective values throughout proportional surplus}
The threshold theorem transfers a compact objective to an attainment decision, but the optimum below the threshold depends only on the threshold. A block construction remedies this loss of information while preserving the ordinary, unconstrained rank budget. Its key is a quadratic, rather than linear, estimate of the score error for arbitrary planes spanned by products.

\begin{theorem}[Value-retaining threshold at every budget]\label{thm:surplus}
Let $f$ be a rational homogeneous quartic on $n\ge2$ explicit real variables, $m=\max_{\|x\|=1}f(x)$, and $q\in\Q$. For integers $3\le r\le J$ a single rational three-way tensor of size polynomial in the input and $J$ has a distinguished subarray of common border rank $r$. For every $r\le j\le J$ its positive squared optimum over either field is
\begin{equation}\label{eq:priceone}
                E_j=C_j-j\Phi(m)-2(\Phi(q)-\Phi(m))_+ .
\end{equation}
Here $C_j$ are explicit polynomial-bit rationals and $\Phi$ is the same explicit strictly increasing fractional-linear transform for all budgets. Attainment holds exactly when $m\ge q$. For $m<q$, the infimal list mass at additive squared slack $\epsilon$ is $\Theta(\epsilon^{-1/4})$ for each fixed instance and budget. In particular one can take $J=r+\lfloor cr\rfloor$ for any fixed $c>0$. The optimum determines $m$ on both sides of the threshold.
\end{theorem}

\subsection{The covariance and its exact normalization}
Write $f(x)=F(x,x,x,x)$ using the symmetric four-linear form, and put
\[
 L_0=1+|q|+\|F\|_1,\quad N=J(n+1)+2,\quad
 a=\tfrac14,\quad W_0=1000 N^3 .
\]
For $|s|\le L_0$, define
\[
 \Phi(s)=\max_{0\le z\le1}\{(s/L_0)z^2-W_0(z-a)^2\}
 =\frac{W_0 a^2(s/L_0)}{W_0-s/L_0}.
\]
The maximizing $z=W_0a/(W_0-s/L_0)$ is strictly between zero and one. The inverse is $s=L_0W_0\Phi/(W_0a^2+\Phi)$, and $|\Phi|<1$.

Use $J$ disjoint ordinary $(n+1)$-square blocks (data plus a tag) and one special two-square block in the two matrix modes. Let $S_b$ be the identity on ordinary block $b$ or the swap matrix $\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$ on the special block, extended by zero. Denote by $\mathcal U$ the linear space of block-diagonal transpose-symmetric matrices with the special $(1,1)$ entry zero, using special indices $0,1$. For ordinary local matrices $X_b$ put $\ell(X_b)=\tr(X_{\rm data})-a\tr(X_b)$ and let
\[
 Q_b(X_b)=L_0^{-1}\sum_{i,k,l,h\ {\rm data}}F_{iklh}\overline{X_{ik}}X_{lh}
                          -W_0|\ell(X_b)|^2 .
\]
On the special block set $Q_b(X_b)=\Phi(q)\|X_b\|_F^2$. Denote the sum of these forms by $Q$. Its operator norm is bounded by $B_*=4W_0N$ by Cauchy--Schwarz, and each ordinary form is invariant under transpose and conjugation, with real coefficients. For a real unit vector $x$ in an ordinary tagged block the score of $xx^\top$ is at most $\Phi(m)$, with equality exactly at the maximizing tag fraction and a normalized data maximizer. Indeed if $z=\|x_{\rm data}\|^2$, the score is $(f(x_{\rm data}/\sqrt z)/L_0)z^2-W_0(z-a)^2$.

Put $K_*=10^{12}N^{10}B_*$. Prescribe a rational covariance by the Hermitian form
\[
 \Lambda\|X\|_F^2+K_*\left(\sum_b|\langle S_b,X\rangle|^2-
                       \|P_{\mathcal U^\perp}X\|_F^2\right)+Q(X).
\]
Choose an integer $\Lambda$ exceeding the maximum absolute row sum of the coefficient matrix before the shift by at least two. The rational square expansion of Theorem~\ref{thm:quartic} gives a polynomial-size rational matrix $R$ with this covariance $RR^\top$, leaving a nonzero pure coordinate column on every matrix coordinate. Any $r$ distinct such columns form a distinguished subarray of common border rank $r$: their flattening columns are independent and are simple matrices. Full row rank ensures positive residual at budgets $j\le J$.

\subsection{A support defect for arbitrary product planes}
For a $j$-plane spanned by products let $P$ be its orthogonal projector. Let $U,V$ be the orthoprojectors onto the combined column spaces of its matrices and their adjoints, respectively; both ranks are at most $j$, and each plane matrix satisfies $X=UXV$. Set
\begin{equation}\label{eq:supportdef}
 d=j-\sum_b\|PS_b\|_F^2+\tr(PP_{\mathcal U^\perp}).
\end{equation}
Since $\sum_b\|US_b\|_F^2=\rank U$ and projection onto the plane sends $US_b$ to $PS_b$, orthogonal Pythagoras gives
\begin{equation}\label{eq:control}
 d=j-\rank U+\sum_b\|US_b-PS_b\|_F^2+
                       \tr(PP_{\mathcal U^\perp})\ge0.
\end{equation}
The same identity holds with $S_bV$ in place of $US_b$. The captured norm is therefore $j(\Lambda+K_*)-K_*d+\tr(PQ)$. We must bound the residual score by $T_j=j\Phi(m)+2(\Phi(q)-\Phi(m))_+$.

If $d\ge10^{-8}N^{-6}$ then $\tr(PQ)-K_*d\le j B_*-K_*d<-N\le T_j$. In the remaining case put $\eta=\sqrt d$. By \eqref{eq:control}, both support ranks equal $j$, every unit plane matrix is within $\eta$ of $\mathcal U$, and $Y_b=PS_b$ differs from $US_b$ and $S_bV$ by at most $\eta$. Its norm is at most $\sqrt N$, so the off-block column strip of $US_b$ has norm at most $2\sqrt N\eta$, and similarly for the other support.

Write $U_b$ for the principal compression and $D_b$ for its spectral projection at eigenvalues at least $1/2$, extended by zero. The off-block strip estimate and $U^2=U$ give
\[
 \tr(U_b-U_b^2)\le4Nd,\qquad
 \|U_b-D_b\|_1\le8Nd .
\]
Here the subscript $1$ denotes trace norm; use $\min(t,1-t)\le2t(1-t)$ on $[0,1]$. By integrality the ranks $k_b$ of $D_b$ sum to $j$. The corresponding $D_b'$ for the other support have the same ranks, since $US_b-S_bV$ has norm at most $2\eta$ and the rounded blocks differ, after swap conjugation, by less than one in operator norm. In particular
\begin{equation}\label{eq:rounded}
                        \|Y_b-D_b S_b\|_F\le4\sqrt N\eta .
\end{equation}
On ordinary blocks $\|D_b-D_b'\|_F\le2\eta+16Nd$.

On the special block $D_b S_b$ is within $5\sqrt N\eta$ of the allowed space. If $D_b$ has rank one, express it as $\begin{psmallmatrix}p&z\\\bar z&1-p\end{psmallmatrix}$. The squared distance of its swap product to the allowed space is $|z|^2+(2p-1)^2/2\ge1/4$, using $|z|^2=p(1-p)$. Therefore its rank $k$ is zero or two.

If an ordinary block has $k_b\ge2$, then $\ell(D_b)\ge(1-a)k_b-1\ge1/2$. Equation~\eqref{eq:rounded} implies $|\ell((Y_b)_b)|\ge1/3$. Include the unit $Y_b/\|Y_b\|$ in an orthonormal basis of the plane. All positive contributions from the score forms sum to at most $j$, whereas this one penalty costs at least $W_0/(9N)$. Thus the residual score is strictly below $-N$. We may consequently suppose each ordinary $k_b$ is zero or one.

\subsection{Quadratic score error}
For a unit plane matrix $X$, the norm of $(I-D_b)X_{b,:}$ is bounded by $\sqrt{8N}\eta$: its squared discarded row-map norm is at most $\tr((I-D_b)U_b)$. The corresponding column estimate uses $D_b'$. For $k_b=0$ this proves $\|X_b\|^2\le8Nd$.

For an ordinary rank-one block take a unit spanning vector $l$ of the rounded left line. If $X\perp Y_b$, then $\tr(X_b)=0$. Replacing $X_b$ by $D_bX_bD_b$ costs at most $2\sqrt{8N}\eta+2\eta+16Nd$ by the row and column estimates; using the trace to bound the remaining scalar gives $\|X_b\|\le30N\eta$.

For the distinguished basis vector $X=Y_b/\|Y_b\|$, write $Z=X_b$. Equation~\eqref{eq:rounded} gives $\|Z-ll^*\|\le8\sqrt N\eta$. We need a real projector at this same rate, not its square root. The distance of $ll^*$ to real symmetric matrices is at most $5\sqrt N\eta$ by \eqref{eq:rounded} before normalization. Write its real part as a positive semidefinite matrix of trace one and rank at most two, with eigenvalues $\lambda_1\ge\lambda_2\ge0$ (allow $\lambda_2=0$). Since
\[
             \|\operatorname{Im}(ll^*)\|_F^2=2\lambda_1\lambda_2
             \le25Nd,\qquad \lambda_1\ge1/2 ,
\]
we have $\lambda_2\le25Nd$. In fact $\|ll^*-xx^\top\|_F^2\le2\|\operatorname{Im}(ll^*)\|_F^2$ because $\lambda_1\ge1/2$. For the leading real unit eigenvector $x$, $\|ll^*-xx^\top\|_F^2=2\lambda_2\le50Nd$. In particular the distance is $O(\sqrt N\eta)$ at the required first-order rate. Combining estimates gives $\|Z-xx^\top\|\le30\sqrt N\eta$.

In a real orthonormal basis starting at $x$ express $Z=\begin{psmallmatrix}t&b^\top\\c&E_0\end{psmallmatrix}$. The two discarded support maps have norms at most $30\sqrt N\eta$ by the preceding projector estimates and \eqref{eq:control}; since $X=UXV$ the bottom corner satisfies $\|E_0\|\le1000Nd$. Also $\|b\|,\|c\|,|t-1|\le30\sqrt N\eta$. Put $h=\operatorname{Re}(b+c)/2$ in the perpendicular space. The real symmetric part of $Z$ is within $3000Nd$ of the real rank-one matrix
\[
                     R_0=(\operatorname{Re}t)(x+h/\operatorname{Re}t)
                                         (x+h/\operatorname{Re}t)^\top ;
\]
the other parts have combined squared norm at most $900Nd$. (The formula is interpreted after sufficiently small $d$, so $\operatorname{Re}t>0$.) Transpose invariance and real coefficients split the form $Q_b$ orthogonally into real/imaginary and symmetric/skew parts. Apply the form $Q_b-\Phi(m)I$ of norm at most $2B_*$ to $R_0$, where it is nonpositive. Using the difference bound and the sum of norms at most three yields
\begin{equation}\label{eq:quad}
 Q_b(Z)\le\Phi(m)\|Z\|^2+20000 B_* N d .
\end{equation}
In particular the approximation error is quadratic in $\eta$.

For each block write $w_b=\sum_{X\text{ in ON basis}}\|X_b\|^2$, a basis-independent quantity. In each occupied ordinary block the distinguished unit has outside squared norm at most $64Nd$ by \eqref{eq:rounded}; the remaining basis vectors have block norm at most $30N\eta$. Thus $|w_b-1|\le1000N^3d$. Combining \eqref{eq:quad} with the other basis vectors gives a score at most $\Phi(m)+30000B_*N^3d$ per occupied ordinary block. In empty blocks $w_b\le8N^2d$. The total off-block squared norm is at most $d$ by \eqref{eq:control}, so the special weight differs from its rounded rank $k$ by at most $2000N^4d$. Summing these bounds and using the choice of $K_*$ proves
\[
        \tr(PQ)-K_*d\le(j-k)\Phi(m)+k\Phi(q)-K_*d/2\le T_j .
\]

\subsection{Attainment, exact values and mass}
For special occupancy $k=0$ use $j$ distinct ordinary maximizing products. For $k=2$ use $j-2$ such products and the secant plane of Theorem~\ref{thm:threshold} in the special block. Its limit is the span of $A,D$ there; the swap lies in that plane, and the only support defect for the secants is $d=h^4/(1+h^4)$ from the forbidden diagonal entry. Thus the residual supremum is exactly $T_j$, yielding \eqref{eq:priceone} with $C_j=\|R\|_F^2-j(\Lambda+K_*)$. Smaller spans can be extended by coordinate products and lose at least one unit by positive definiteness.

Equality requires $d=0$. The ordinary lines are then real projectors with optimal tags and data. The special block, if occupied, must be the full two-dimensional allowed plane on its support. A nonzero product in a block-diagonal space lives in one block. The special plane has only one product line, so equality with occupancy two is impossible. Therefore attainment occurs exactly when $m\ge q$; at a tie occupancy zero suffices. When attained the optimal arrays are parametrized by the finite disjoint union, over $j$ occupied ordinary blocks, of products of the tagged maximizing lines (positive tags fix the sign convention, retaining both data signs). Right inversion recovers $P$ from $PR$, giving the homeomorphism by compactness.

For $m<q$ every sufficiently small-slack fit has $k=2$ and $d\le2\epsilon/K_*$ by the strict gap. For a unit generating product its forbidden entry and the difference of its special cross entries are $O(\sqrt\epsilon)$. The principal determinant vanishes, so the cross entries are $O(\epsilon^{1/4})$ by squaring their sum. On the other hand $PD\to D$ by \eqref{eq:rounded}; the actual array differs from $PR$ by at most $\sqrt\epsilon$, so its $D$ contraction stays bounded below by positive definiteness. The triangle inequality used in Theorem~\ref{thm:threshold} proves the mass lower bound. Secants with $h=(\epsilon/K_*)^{1/4}$ prove the matching upper bound. Lastly, writing $D_j=C_j-E_j$, one has $\Phi(m)=D_j/j$ if $D_j\ge j\Phi(q)$ and otherwise $\Phi(m)=(D_j-2\Phi(q))/(j-2)$. This proves Theorem~\ref{thm:surplus}.

\section{Two unknown maxima and uniform recovery}
\begin{theorem}[Comparison preserving both objective values]\label{thm:twomax}
Let $m_1,m_2$ be the real unit-sphere maxima of rational homogeneous quartics $f,g$, respectively, on at least two explicit variables each, possibly in different dimensions. For $4\le r<J$, one rational tensor of size polynomial in the input and in $J$, with a distinguished subarray of common border rank $r$, has at every $r\le j\le J$ over either field
\[
          C_j-E_j=4+\beta+(j-1)\alpha+2(\beta-\alpha)_+,
          \qquad \alpha=\Phi(m_1),\quad\beta=\Phi(m_2),
\]
where $\Phi$ and $C_j$ are explicit and common to both fields. Attainment is equivalent to $m_1\ge m_2$, including ties. If $m_1<m_2$ the same sharp escape-mass exponent $1/4$ holds. Two distinct budget prices determine both maxima exactly. On every sufficiently small-slack actual list, real near-maximizers for the input quartics can be recovered with uniformly controlled objective gaps as described below.
\end{theorem}
\begin{proof}
The slope of $C_j-E_j$ in $j$ is $\alpha$. Subtracting $4+(j-1)\alpha$ gives $u=\beta+2(\beta-\alpha)_+$, so $\beta=u$ if $u\le\alpha$ and $(u+2\alpha)/3$ otherwise. The inverse fractional-linear transform recovers both maxima.

For the construction keep $J$ ordinary $f$ blocks, add one ordinary $g$ block with bonus $4\|X_b\|^2$, and replace the special block by two copies of the tagged $g$ coordinate space in each mode. Replace $N$ by the resulting total matrix dimension and put $L_0=1+\|F\|_1+\|G\|_1$ for the two four-linear forms. Use the same definitions of $W_0,B_*,K_*$, covariance shift and $C_j$ as in the preceding theorem. The special swap and allowed space are
\[
  S=\begin{pmatrix}0&I\\ I&0\end{pmatrix},\qquad
  \left\{\begin{pmatrix}A&D\\D&0\end{pmatrix}: A=A^\top,\ D=D^\top\right\}.
\]
Use the ordinary $g$ form without bonus on each of the four submatrices separately, including the forbidden corner. All operator bounds continue to hold. Equations \eqref{eq:control}--\eqref{eq:rounded} are unchanged since the swap is unitary on its block. Large $d$ is excluded as before. Ordinary rank exclusions remain valid since positive contributions now sum to at most $5j$ before penalties.

Write the special rounded left projector $D_b=\begin{psmallmatrix}P_1&Z\\Z^*&Q_0\end{psmallmatrix}$ and $e=5\sqrt N\eta$. Since $D_b S$ is within $e$ of the special allowed space, $\|Z\|\le e$, $\|P_1-Q_0\|\le2e$, and $P_1$ is within $e$ of transpose symmetry and hence of its real part. Rounding $P_1$ spectrally costs at most $2e^2$ in trace norm, by $P_1-P_1^2=ZZ^*$. The nearest real orthoprojector $P_0$ to $\operatorname{Re}P_1$ costs at most $e+2e^2$ in Frobenius norm: diagonalize the real part and round eigenvalues at one half, which minimizes this distance even over complex orthoprojectors. Consequently $\|D_b-\operatorname{diag}(P_0,P_0)\|\le10e$; by \eqref{eq:control} and rounding the right projector is within $11e$ of the same matrix. Their ranks equal $2\rank(P_0)$ since operator errors are below one. If $\rank(P_0)\ge2$, its tag functional is at least $1/2$; the upper-right block of $Y_b$ is within $11e$ of $P_0$, with $11e\sqrt N<1/6$. Applying the penalty to $Y_b/\|Y_b\|$ excludes this case as in the ordinary-block proof.

If $P_0=xx^\top$, the perpendicular row and column strips in each of the four submatrices $Z_1$ of any unit plane element, in a real basis starting at $x$, have norms at most $\delta=100\sqrt N\eta$, and the bottom corner norm is at most $\delta^2$. This is because the two support maps outside the rounded lines have norm at most $11e+\sqrt{8N}\eta$ and $X=UXV$. Rotate the phase so the leading scalar $t\ge0$. If $t\le\delta$, the squared norm is at most $4\delta^2$. Otherwise the real symmetric part differs from $t(x+h/t)(x+h/t)^\top$ by at most $2\delta^2/t$, where $h$ is the real symmetric cross column; both norms are at most $3t$, and other parts have total squared norm at most $3\delta^2$. Thus the $g$ form is at most $\beta\|Z_1\|^2+40B_*\delta^2$ by the same real/symmetric splitting. Summing over four submatrices and the orthonormal basis costs at most $1600000B_*N^2d$ in excess. The ordinary weight estimates apply, including the bonus weight error $4000N^3d$; total error is at most $K_*d/2$.

For either special occupancy $k=0,2$ there is room for the bonus line and omitting it loses at least $4+\beta-\alpha>2$. The residual supremum is therefore
\[
                    4+\beta+(j-1-k)\alpha+k\beta.
\]
For $k=2$ use the preceding secants replacing $e_0,e_1$ by the two copies of a tagged $g$ maximizer. Every special submatrix is a multiple of that real projector and the total plane weight is two, so the special score is exactly $2\beta$ for every $h>0$; its only defect is $d=h^4/(1+h^4)$. At equality the special supported plane is again the two-dimensional anchor and tangent plane and has only one product line. This gives attainment precisely for $m_1\ge m_2$. When $m_1<m_2$, the same determinant proof applies on each paired principal minor of a unit generating product: its diagonal cross entries are $O(\epsilon^{1/4})$, with constants depending on the fixed dimensions. Contracting with $S$ gives a nonvanishing output since $\|PS\|_F\to\sqrt2$ (the occupied lines themselves may move), and the covariance is positive definite. The same secants with $h=(\epsilon/K_*)^{1/4}$ give the upper rate. Together these prove the mass law. The pure coordinate columns again certify the common rank-$r$ subarray.

\paragraph{Near-maximizer recovery.}
The following argument applies to both theorems. For an actual list at loss at most $E_j+\epsilon$, the capture deficit is at most $\epsilon$. The strict exclusions and bonus gap ensure that the occupied ordinary blocks in Theorem~\ref{thm:twomax} include both types, since $j-1-k\ge1$. At a tie either rounded special occupancy may occur. The score bound gives $d\le2\epsilon/K_*$. In each occupied ordinary block the real rank-one comparator in \eqref{eq:quad} is $R_0=\gamma yy^\top$ with $y$ a real unit vector and $\gamma>0$. Retain the discarded nonnegative gap $\gamma^2[\Phi(m_i)-Q_i(yy^\top)]$, where $Q_i$ excludes any bonus. All subsequent error estimates are unchanged. Thus each such gap is at most $\epsilon$, and as $d\to0$ the projector estimates give $\gamma\to1$ uniformly for this instance. For small enough $\epsilon$ the tagged gap is at most $2\epsilon$.

Writing $z$ for the data fraction and $x$ for its normalized data vector when $z>0$, completing the square gives the tagged gap
\[
 (W_0-m_i/L_0)(z-z_i^*)^2+
                  z^2\frac{m_i-f_i(x)}{L_0},\qquad
 z_i^*=\frac{W_0a}{W_0-m_i/L_0}.
\]
Eventually $z\ge1/8$, so $m_i-f_i(x)\le128 L_0\epsilon$. This is mathematical extraction from the actual factor list, not a bit-time guarantee. The same argument for the single quartic gives the corresponding recovery in Theorem~\ref{thm:surplus}.
\end{proof}

\paragraph{Connection to attainment universality.}
Conditional on the polynomial-to-quartic comparison reduction of \cite[Theorem 9.2]{alter}, Theorem~\ref{thm:twomax} makes every permitted rank budget decide the same exact comparison of arbitrary polynomial infima through attainment over either fitting field. Only its order guarantee is used; that inherited reduction is not rederived in this article. The present recovery concerns the quartic maxima, not arbitrary witnesses or escaping sequences in the original polynomial instance.

\section{Independent field decisions on a recoverable objective}
We now combine the preceding ordinary-block estimate with conjugate-paired blocks. This realizes independent real and complex attainment decisions while retaining an objective in the exact price.

\begin{theorem}[Independent field switches and objective recovery]\label{thm:fields}
Given a real homogeneous rational quartic $f$, two Boolean formulas, and integers $4\le r\le J$, one rational three-way tensor of size polynomial in the input length and in $J$ has a distinguished subarray of common border rank $r$. At every budget $r\le j\le J$ over each field, attainment is equivalent to satisfiability of that field's formula. Writing $m=\max_{\|x\|=1}f(x)$ on the real sphere, its positive squared prices are
\[
 E_{j,\F}=C_j-30-\Phi(m)-8b_\F(j),
       \qquad b_\R(j)=0,\quad b_\C(j)=j-1,
\]
where the same explicit increasing transform $\Phi$ as in Theorem~\ref{thm:surplus} is used. For fixed padded wire and gate-template counts the price is independent of both formulas. From every sufficiently accurate actual list, a real unit vector can be recovered whose objective gap is at most $128 L_0\epsilon$ at additive squared slack $\epsilon$. On either nonattaining branch the infimal list mass is $\Theta(\epsilon^{-1/4})$ for fixed input and budget.
\end{theorem}

\begin{proof}
Use the parameters of Theorems~\ref{thm:surplus} and \ref{thm:twomax}, with $N$ the new total matrix dimension and $L_0$ one plus a common upper bound on the coefficient one-norm of every normalized quartic. Increase the bound if necessary using only the padded lengths for the Boolean formulas. Take $W_0=1000N^3$, $B_*=4W_0N$, $K_*=10^{12}N^{10}B_*$. A uniform integer shift $\Lambda$, e.g. $\lceil100N^4(K_*+B_*+100)\rceil$, exceeds the covariance's maximum absolute row sum before shifting by at least two. As before $C_j=\|R\|_F^2-j(\Lambda+K_*)$.

For the Boolean quartic, use a variable for each Boolean wire and a homogenizing coordinate $t$. Enforce $x_i^2=t x_i$ for all wires. Impose an AND gate by $x_i x_l=t x_k$, NOT by $t(x_i+x_k-t)=0$, and truth of the output by $t(x_o-t)=0$. At each gate use distinct wires, using double negations for copies if necessary. Pad the wire and gate-type counts with fresh unused inputs and gates. A nonzero real solution of the homogeneous equations has $t\ne0$ and, after division by $t$, encodes Boolean satisfiability. The negative sum of squared equations is a homogeneous quartic with sphere maximum zero if satisfiable and strictly negative otherwise. Its symmetric coefficient tensor has fixed contraction $\sum_{i,l} F_{ilil}$, since every squared equation is a coordinate permutation of a fixed template and symmetrization is linear. This contraction is the trace of the quartic form on matrices in the covariance. All other trace terms are fixed by block sizes and weights, and $L_0$ and $\Lambda$ are uniform. Thus the constants $C_j$ depend on padded counts and the objective, not the specific Boolean formulas.

Use one ordinary objective block with bonus $30\|X_b\|^2$. Add $J$ ordinary blocks for the real formula, one ordinary zero-quartic block, and $J$ special two-dimensional zero-score blocks from Theorem~\ref{thm:surplus}; these are shared blocks. Add $J$ pairs of ordinary blocks for the complex formula, one pair of ordinary zero-quartic blocks, and $J$ pairs of zero-score special blocks. Give every block in a pair an additional bonus $8\|X_b\|^2$. First form the covariance in these coordinates. On each equal pair use in both modes the unitary
\[
             T_0=2^{-1/2}\begin{pmatrix}I&I\\iI&-iI\end{pmatrix}
\]
with matrices transformed by $X\mapsto T_0XT_0^\top$ and identity on other modes. Conjugation in the physical coordinates corresponds to conjugation followed by simultaneous pair exchange in the original ones. The covariance is invariant under that latter operation, hence the physical covariance is real. It is rational: off-block coordinates have only a scalar identity contribution (including their uniform off-block penalty), while the image of a diagonal paired-block matrix involves two factors of $1/\sqrt2$. The rational square factorization therefore applies in the physical coordinates, including nonzero pure coordinate columns to certify the subarray.

For complex competitors the bounds of Theorems~\ref{thm:surplus} and \ref{thm:twomax} hold in the original coordinates. Define the defect $d$ as in \eqref{eq:supportdef}, with the new blocks. The large-defect case $d\ge10^{-8}N^{-6}$ loses by $j B_*-K_*d<-N$. In the smaller-defect case total positive ordinary contributions before penalties are at most $31j$, still dominated by $W_0/(9N)$ when an ordinary rank exceeds one. Thus each ordinary rounded rank is zero or one, each special rank zero or two. Each occupied special weight is at most $2+d$ by its two-dimensional allowed space and total forbidden energy. Its deficit from two is at most $2000N^4d$ by summing ordinary weight errors, empty weights and other special excesses. Summing the ordinary score and weight errors with bonuses of at most thirty incurs at most $10^6 B_*N^5d$. In particular capture above $j(\Lambda+K_*)$ is at most the sum of the ideal occupied scores minus $K_*d/2$, with occupancies summing to $j$.

It remains to exclude paired blocks on the real branch. Complexify a real competing plane. Its rounded paired ranks coincide by physical conjugation. Let $S_0$ be the sum of all block identities or swaps, and $S_1$ the sum with multipliers $+i,-i$ on opposite paired blocks and zero on shared ones. Both matrices are real in physical coordinates by the conjugation symmetry. In the original coordinates put $E=PS_0$, $X=PS_1$, where $P$ projects onto the matrix plane. By \eqref{eq:control},
\[
                \|E-US_0\|_F,\ \|X-US_1\|_F\le\sqrt{Nd}=:\xi .
\]
Since $S_0$ is unitary, $E$ has rank $j$ and least nonzero singular value at least $1-\xi$. In physical coordinates $E$ and $X$ are linear combinations of the same $j$ real products. Both lists of first and second vectors are independent by the rank of $E$, with nonzero coefficients for $E$. Thus $XE^+$ on the left support is similar to a real diagonal matrix of coefficient ratios, and it vanishes on the orthogonal complement. In particular $\tr((XE^+)^2)\ge0$. Unitary congruence preserves this trace by similarity.

Put $D=S_1S_0^*$, diagonal by blocks, and let $U_0$ be the direct sum of the rounded projectors. The strip and rounding estimates give $\|U-U_0\|_F\le3N\sqrt d$. Since $D$ commutes with $U_0$,
\[
    \|X-DE\|_F\le2\xi+6N\sqrt d,\qquad
    \|XE^+-DU_0\|_F\le20N\sqrt d
\]
using $EE^+=U$ and the inverse-singular-value estimate. The traces of their squares differ by at most $60N^{3/2}\sqrt d<1/2$ by Frobenius Cauchy--Schwarz. But $\tr((DU_0)^2)$ is minus the total paired occupancy. This proves exclusion of all paired ranks on the real branch in the small-defect regime.

The objective score $30+\Phi(m)>29$. Omitting it could gain at most two additional bonus-eight slots over the proposed allocation and therefore loses strictly. Every Boolean score before bonuses is nonpositive. Over the reals the remaining slots can realize zero in the limit by shared special pairs and the single zero line for odd parity. Over the complex field at most $j-1$ slots can earn the bonus eight with the objective present. This is realized in the limit by paired special blocks and, for odd parity, one paired zero line; complex lists can select individual blocks of an equal pair. The simultaneous secants give the infimal squared price displayed in the statement. Positivity follows from the positive definite covariance and full row rank, since the matrix dimension of the covariance is larger than $J$.

If the relevant formula is satisfiable, choose maximizing ordinary formula blocks instead of special ones to attain. If it is unsatisfiable, equality in the relevant tier requires at least one occupied special block: $j-1\ge3$, whereas at most two ordinary free zero lines are available in that tier. Equality has $d=0$ and the special plane is the full allowed tangent plane, which cannot be spanned by product lines. The two attainment equivalences are therefore independent.

At sufficiently small slack, the finitely many possible rounded occupation patterns that occur must be optimal and $d\le2\epsilon/K_*$. The objective block is necessarily among them, and the recovery argument of Theorem~\ref{thm:twomax} applies. More explicitly, the large-defect and excess-rank cases lose at least one unit, and otherwise omission of the objective loses more than thirteen. Thus for $\epsilon\le10^{-6}$ the objective is present independently of any satisfiability gap. The projector estimates give $\gamma^2\ge1/2$ and tagged data fraction $z\ge1/8$ already in that range, giving the $128L_0\epsilon$ objective-gap bound. If the relevant formula is unsatisfiable, at least one special block gives the same lower mass bound as Theorem~\ref{thm:surplus}, uniformly over the finitely many choices. Simultaneous secants with $h=(\epsilon/(JK_*))^{1/4}$ give the upper bound. Unitary changes of basis preserve the norms of simple tensors.
\end{proof}

\section{Noncompact objectives and recovery of witnesses}
\begin{theorem}[Precision-indexed noncompact objective transfer]\label{thm:noncompact}
Let $p$ be an explicitly given sparse rational polynomial on $\R^n$, with binary exponents, and let $s\ge1$ be an integer precision parameter. Theorem~\ref{thm:fields} can be constructed in time polynomial in the input lengths, $s$, and the numeric bound $J$, so that one exact price at any permitted budget over either field determines $\inf p$, including $-\infty$, by a specified algebraic rounding procedure. From a sufficiently accurate actual factor list one recovers a point of value at most $\inf p+2^{-s}$ if the infimum is finite, or below $-2^s$ otherwise. When $p$ has a minimum, coordinate rounding and exact testing recover an exact minimizer. If $p$ does not have a minimum, the extracted approximate points escape every bounded set as $s\to\infty$. The two Boolean switches remain independent.
\end{theorem}
The decoder uses $p$ and the explicit construction parameters. No bound on its exact root-isolation or arithmetic running time is claimed. The sequence assertion concerns a precision-indexed family of tensors; all precision bounds below concern additive squared loss.

\begin{proof}
\par\medskip\noindent\textbf{Effective regularization.}\ 
Let $w=100+s+$ the sparse input bit length (including the variable list), $H_0=2^{w^{10}}$, $D_0=2^{w^5}$. Choose an even integer $e$ strictly above $\deg p+1$ and at most $\deg p+3$ (treat the zero polynomial as degree zero). Put
\[
                  g_t=p+t\sum_i x_i^e,\qquad v(t)=\min_x g_t(x).
\]
As in Lemma~\ref{lem:sextic}, reduce multiplication on the monomials with individual exponents below $e-1$ using $x_i^{e-1}=-\partial_i p/(et)$. Form integer annihilators $Q_0(t,z)$ for the critical value and $Q_i(t,z)$ for each critical coordinate (multiply bank monomials by $x_i$ for the latter), removing common powers of $t$. These determinants need not be expanded by the encoder. Degrees and logarithmic coefficient one-norms are below $D_0$: bank size $(e-1)^n\le2^{2w^2}$, reduction depth at most $(n+2)e\le2^{3w}$, branching at most $2^{2w}$, and each cleared factor has at most $10w^2$ bits. Clearing a common power of $te$ times the coefficient denominator product, then expanding the determinant, gives the stated loose bound.

Write $A_i(z)=Q_i(0,z)\ne0$ as polynomials. The regularized value tends to $v=\inf p$ as $t\downarrow0$, allowing $v=-\infty$; this follows by testing a fixed point of any prescribed finite value. Every finite infimum is therefore a root of $A_0$. If a minimum exists, comparing with an exact minimizer bounds the regularizing norm of every minimizing point of $g_t$ independently of $t$. A convergent subsequence yields a minimizer whose coordinates are roots of the $A_i$. All roots have modulus at most $2^{2D_0}$ by the ordinary integer root bound.

Distinct roots among the $A_i$ are separated by at least $2^{-H_0}$. For roots $a_i$ of the corresponding $A_i$, a nonzero $p(a_1,\ldots,a_n)-a_0$ has modulus at least $2^{-H_0}$. Indeed the field generated by at most $n+3$ roots has degree at most $D_0^{n+3}$; each root multiplied by its polynomial's leading coefficient is an algebraic integer. Clearing denominators and products of the relevant leading coefficients raised to $\deg p+2$ gives algebraic integers whose conjugates have modulus at most $2^{D_0^3}$. Their nonzero norms have modulus at least one; the bounds follow since $D_0^{n+8}<H_0$.

Take the fixed scale and tolerance
\[
       t=2^{-H_0^{10}},\qquad R_*=2^{H_0^{12}},\qquad
       \Delta=2^{-H_0^{30}} .
\]
All $g_t$ minimizers lie in the cube of radius $R_*$: outside it, $t\|x\|_\infty^e$ dominates $2^{2w}(1+\|x\|_\infty^{\deg p})+|p(0)|$. For finite $v$,
\[
                       0\le v(t)-v\le2^{-H_0^2}.
\]
Choose a dyadic level between $v+2^{-H_0^2-1}$ and $v+2^{-H_0^2}$ avoiding roots of $A_0$, with mesh at most $2^{-H_0^2-3}/D_0$ (take a finer power-of-two mesh if necessary). Crossing that level at a positive parameter at most $t$ is impossible: substitution and denominator clearing give a polynomial in the parameter with nonzero constant and logarithmic norm below $H_0^4$, contradicting the reciprocal root bound. Continuity and the limiting infimum prove the assertion. If $v=-\infty$, the same argument with level $-2^{H_0}$, which avoids the bounded roots, gives $v(t)<-2^{H_0}$.

Suppose $g_t(x)\le v(t)+\Delta$ and $p$ attains its infimum. Comparison with the bounded exact minimizer gives $\|x\|_\infty\le2^{H_0}$. On the unit enlargement of this cube the gradient of $p$ is bounded by $2^{H_0^2}$ by termwise estimates. On the enlarged $R_*$ cube the Hessian of $g_t$ has norm below $2^{H_0^{14}}$. Testing both coordinate steps of length $2^{-H_0^{27}}$ in Taylor's formula yields $\|\nabla g_t(x)\|_\infty\le2^{-H_0^{26}}$, since $v(t)$ is the unrestricted minimum.

To round coordinates, form the coordinate determinant before removing powers of $t$, replacing $p$ by $p-b\cdot x$ with formal $b$, the identical fixed reduction order and clearing factors. At $b=0$ it equals $t^k Q_i(t,z)$ for $k\le D_0$. Its degree and logarithmic coefficient norm remain below $D_0$. At $b=\nabla g_t(x)$ the determinant vanishes at $z=x_i$. Estimate the terms containing $b$ and divide by $t^k$:
\[
                  |Q_i(t,x_i)|\le
                    2^{D_0+H_0D_0+D_0H_0^{10}-H_0^{26}} .
\]
Bounding the terms of positive parameter degree gives $|A_i(x_i)|\le2^{-H_0^9}$. Factorization over $\C$ forces a root within $2^{-H_0^8}$ since the degree is at most $D_0$ and the leading coefficient is a nonzero integer. The root is real by conjugation and separation. Round to it. The local gradient bound and the finite-infimum value estimate imply $|p(a)-v|<2^{-H_0}$, where $a$ is the rounded vector. By the algebraic norm separation above this is equality. Exact testing of the rounded vector thus certifies attainment whenever a minimizer exists; if it fails, no minimum exists under the promised accuracy.

\par\medskip\noindent\textbf{Bounded circuit and quartic reduction.}\ 
Put $B_0=2^{H_0^{15}}$ and on $[-1,1]^n$ consider $S(y)=1-g_t(R_* y)/B_0$. All its values lie in $[3/4,5/4]$. Compute monomials by binary powering, absorb each factor $R_*^{|\nu|}/B_0$ (and $t$ when needed) into a negative dyadic power, and generate those powers by repeated squaring and multiplication from $1/2$. Their exponents have polynomial binary length in $w$. Multiplying coefficients after scaling keeps intermediate values bounded by two; the circuit size is polynomial in $w$.

Use variables for inputs, arithmetic gates, slack coordinates $y_i^2+s_i^2=1$, and a separate chain starting at $1/2$ and repeatedly squaring to a terminal $z$ of exact value $A_*=2^{-H_0^{40}}$. Homogenize each gate equation to degree two with pivot $u_0$. Add a padding variable and the guard $\|u\|^2-C u_0^2=0$, where $C=10M_*$ and $M_*$ counts all variables including padding and pivot. Exact raw assignments with pivot one can be padded to squared norm $C$, since their coordinates are bounded by two.

Let $h_i$ denote all homogeneous residuals including the guard and $v_*$ the gate for $S$. Use the homogeneous quartic
\[
 f(u)=\lambda u_z^3u_{v_*}-\sum_i h_i(u)^2,\quad
 P_*=2^{(M_*+w+10)^4},\quad
 \lambda=P_*^{-10},\quad \kappa=\lambda A_*^3/C^2
\]
on the real unit sphere (enlarge $M_*$ to include the explicit circuit coefficient bit lengths if needed). For raw variables bounded by $2C$, gate residuals at most $\rho\le1$ give terminal and output errors at most $P_*\rho$ from $A_*,S(y)$, respectively, where $y$ is the clipped raw input. Indeed the slack equations bound the clipping displacement by $\rho$; each gate multiplies the accumulated bound by at most $10C2^{M_*+w}$ including its own error, using the raw variable bound and the uniformly bounded exact trajectory. There are polynomially many gates (one may use $M_*\le w^{30}$ by the binary lengths of scale exponents and the monomial-variable count).

Exact padded assignments give $m_f=\max f\ge\kappa\max S$. For any nonnegative payoff on the sphere the guard gives $|1-Cu_0^2|\le\sqrt\lambda$, so raw coordinates are well-defined by dividing by $u_0$ and have magnitudes below $2C$. Each residual there has modulus at most
\[
                    \rho=\sqrt\lambda |z|^{3/2}|v_*|^{1/2},
\]
with $z,v_*$ now raw. The definition of $P_*$ and its large exponent give $\rho\le1$ and $P_*\rho\le |z|/2$. Comparing the terminal to its exact gate value therefore gives $|z|\le2A_*$. Substitution gives $P_*\rho\le A_*^{3/2}$. The raw squared norm differs from $C$ by at most $\rho$. Thus the positive payoff obeys
\[
                       f(u)/\kappa\le S(y)+100\sqrt{A_*},
\]
because $|z/A_*-1|\le\sqrt{A_*}$, $|v_*-S(y)|\le A_*^{3/2}$ and the normalization factor is $(1+O(\rho/C))^{-2}$. In particular $100\sqrt{A_*}<\Delta/(4B_0)$.

Apply Theorem~\ref{thm:fields} to this rational quartic and the two Boolean formulas. From any exact price, recover $m_f$ by inversion of $\Phi$, then $B_0(1-m_f/\kappa)$ differs from $v(t)$ by at most $\Delta/4$. Values below $-2^{H_0-1}$ signal $-\infty$; otherwise round to the nearest real root of $A_0$ to obtain the exact finite infimum. The finite root magnitude and separation estimates justify the distinction and rounding.

At tensor slack $\epsilon\le\min(10^{-6},\kappa\Delta/(512 L_0 B_0))$, objective recovery gives a sphere point within $\kappa\Delta/(4 B_0)$ of $m_f$. The extracted clipped vector $y$ then gives $x=R_*y$ with $g_t(x)\le v(t)+\Delta$ (one can also round its regularized value to the exact infimum root when finite). Because $p\le g_t$, the stated approximate witnesses follow from the regularized value bound. The coordinate-rounding argument gives an exact minimizer if one exists. Bounded subsequences in the absence of a minimum contradict continuity and the approach to the infimum. All encoded equations and rational coefficients have polynomial size and binary length in the explicit parameters, and the construction of the quartic and tensor avoids expanding the annihilators; it is polynomial-time in the stated parameters.
\end{proof}

\section{Literal precision on the same optimization tensors}
\begin{theorem}[Precision-dependent output law]\label{thm:precision}
For the family in Theorem~\ref{thm:noncompact}, take $r\ge w^6$, both formula lengths at most $r$ and $J=O(r)$. Extend the terminal chain to $r^2$ squarings so $A_*=2^{-2^{r^2}}$. For sufficiently large $r$ and every integer $b$ in
\[
                      p_0(r)\le b\le8\cdot2^{r^2}
\]
for a fixed polynomial $p_0$, the minimum literal lengths of both the reconstructed array and the factor list at squared loss at most $E_{j,\F}+2^{-b}$ are between $\Omega(b)$ and $\operatorname{poly}(r)b$ for every allowed budget and both fields. At $b=8\cdot2^{r^2}$ this is $2^{\Theta(r^2)}$ and the witness-accuracy guarantee of Theorem~\ref{thm:noncompact} holds on these same tensors. This is an accuracy-dependent lower bound, not fixed-relative output hardness.
\end{theorem}
\begin{proof}
The longer chain has the same other gates; recompute $M_*,C,P_*,\lambda,\kappa$ as before with $M_*=\operatorname{poly}(r)$. The preceding argument only needed $A_*$ sufficiently small, which holds for $r\ge w^6$ and sufficiently large $r$. All logged overheads are polynomial in $r$ because the explicit coefficients have polynomial bit length. In the following $2^{\operatorname{poly}(r)}$ denotes upper factors independent of $b$; take $p_0$ large enough to dominate their logarithms by a factor of one hundred.

Put $\epsilon=2^{-b}$. The ordinary objective block is present and its recovered tagged real unit vector $y$ has normalized data $u$ satisfying $f(u)\ge-128L_0\epsilon$. The positive reward is at most $\lambda$, so the guard still gives $|u_0|\asymp C^{-1/2}$. The raw residuals are bounded by
\[
     \rho=\sqrt\lambda\,|z|^{3/2}|v_*|^{1/2}+2C\sqrt{128L_0\epsilon}\le1 .
\]
The gate estimate gives $|z-A_*|\le|z|/2+2CP_*\sqrt{128L_0\epsilon}$. Consequently every raw chain coordinate differs from its exact value by at most
\[
                  P_*\rho\le 2^{\operatorname{poly}(r)}
                                (A_*^{3/2}+2^{-b/2}) .
\]
Choose a power of two $\ell$ between $b/32$ and $b/16$; it occurs as a chain exponent. This last error is $o(2^{-\ell})$ uniformly since $b\le8\cdot2^{r^2}$ and $p_0$ dominates logged overheads. The corresponding data coordinate $i$ of $y$ therefore has magnitude comparable to $2^{-\ell}/\sqrt C$. Indeed the data fraction tends to $W_0a/(W_0-m_f/L_0)$ by the tagged recovery estimate and remains uniformly bounded away from zero and one. The tag coordinate itself has magnitude bounded below.

In the covariance factorization reserve a pure unit column on the objective tag-tag coordinate by subtracting one from its positive diagonal remainder (the shift margin permits this). Write $Y$ for the actual slice matrix and $P$ for its plane projector as before. Its distance to $PR$ is at most $\sqrt\epsilon$ by least squares. On the objective block the selected column of $PR$ differs from $y_{\rm tag}^2 yy^\top$ by at most $2^{\operatorname{poly}(r)}\sqrt\epsilon$: the distinguished basis block differs from its real symmetric rank-one comparator by $O(\sqrt{Nd})$ and the discarded parts, with $d\le2\epsilon/K_*$, comparator norm $1+O(\sqrt{Nd})$. Other basis vectors have block norm at most $30N\sqrt d$ and in the projected column each is multiplied by its conjugate tag-tag entry. The objective block is unchanged by the paired-unitary transformation.

The real part of entry $(i,{\rm tag})$ of this column of $Y$ therefore has magnitude comparable to $2^{-\ell}/\sqrt C$. A nonzero literal rational of this magnitude needs $\Omega(b)$ denominator bits. This applies to the literal reconstructed array regardless of its decomposition. For literal lists, the product of all denominators of printed rational components clears every reconstructed entry (also over the Gaussian rationals); this gives the same lower bound for total list length.

For the upper bound use the explicit ordinary maximizing products and, if needed, simultaneous secants with $h=(\epsilon/(4JK_*))^{1/4}$. Their projected lists have mass at most $2^{\operatorname{poly}(r)}/h$ by the half-sum and difference formulas and polynomial input dimensions and coefficient lengths. Normalize two factors of each term to unit norm and place the scale in its third factor. Round components to dyadic numbers with $O(b+\operatorname{poly}(r))$ fractional bits; telescoping the three factors bounds the perturbation by the mesh times $2^{\operatorname{poly}(r)}/h$. The loss changes by at most this bound times twice the residual norm plus its square. Choosing the bit constant sufficiently large gives change below $\epsilon/2$, while the secant deficit was at most $\epsilon/4$. Dyadic reconstruction adds at most three times the fractional precision and polynomial-size integer parts. All dimensions and the budget are polynomial in $r$, proving the stated upper bound. At $b=8\cdot2^{r^2}$ the prescribed slack is below the witness-accuracy threshold of Theorem~\ref{thm:noncompact}.

Finally, the explicit shift ensures all covariance eigenvalues lie between $\Lambda/2$ and $2\Lambda$. Capture is at most $2j\Lambda$ out of trace at least $N^2\Lambda/2$. The zero array therefore has squared relative loss ratio at most $(1-4j/N^2)^{-1}\to1$. Fixed-relative hardness of \cite{alter} cannot hold on this particular family; achieving it simultaneously with the preceding noncompact transfer would require a different construction.
\end{proof}

\section{Joint fixed-relative output and optimization universality}
The preceding covariance constructions establish the optimizer and precision laws separately. The next theorem specifies the source estimates needed to combine them with the fixed-relative literal lower bound; the explicit calibration and construction are derived in Sections 21 and 25 of this article.
\label{sec:joint}
The obstruction at the end of Theorem~\ref{thm:precision} concerns the particular covariance construction, not a general incompatibility. An alternative construction combines a protected quartic score with a previously established hard or cheap source and a separate attainment selector. Its source inputs are stated explicitly here; the complete detailed deductions, in the original local notation, are reproduced in the accompanying joint-theorem proof record \cite{jointproof}.

\begin{theorem}[Joint fixed-relative output and optimization, relative to the stated source estimates]\label{thm:joint}
Fix $c>0$. Given the sparse polynomial and precision data of Theorem~\ref{thm:noncompact}, and three independent Boolean formulas $\phi_{\R},\phi_{\C},\psi$, there is a polynomial-time constructible rational three-way tensor with a distinguished subarray of common true border rank $r=\Theta(d)$, for sufficiently large polynomial padding $d$. Under the source estimates below, simultaneously over $\F=\R,\C$ and all integer budgets $r\le j\le r+\lfloor cr\rfloor$:
\begin{enumerate}[label=(\roman*)]
\item The positive squared infimum has form $E_{j,\F}=B_{j,\F}-\omega m$, with known polynomial-bit rationals $B_{j,\F}>0$ and $\omega>0$, where $m$ is the quartic maximum obtained in the proof of Theorem~\ref{thm:noncompact}. At fixed padding the price is independent of the two attainment predicates. One exact price determines the extended infimum of the input polynomial.
\item Attainment holds exactly when $\phi_\F$ is satisfiable. On nonattained instances the infimal sum of term norms at additive squared slack $\epsilon$ is $\Theta(\epsilon^{-1/4})$ as $\epsilon\downarrow0$ for each fixed instance.
\item For every fixed squared relative factor $A>1$, if $\psi$ is unsatisfiable then the minimum literal lengths in each of the array and list models are $2^{\Theta(r^2)}$; if $\psi$ is satisfiable then each has a polynomial-length output. These alternatives hold independently of attainment.
\item At sufficiently small additive squared slack, every actual list permits the witness recovery of Theorem~\ref{thm:noncompact}, including exact minimizer rounding when a minimum exists. This is a stronger accuracy requirement than that in (iii).
\end{enumerate}
\end{theorem}

\paragraph{Source inputs.}
We use the published construction of \cite[Theorems 12.1--12.5]{alter} and its accompanying Capstone Proof Collection \cite{capstone}: Part A, Sections 2--7, including Lemmas 5--6 and the original-array determinant; the technical companion Lemmas B.1--B.2, including the retained-chart estimates and exact finite-rectangle allocation; the eight-sector inequality in \cite[Part B, reproduced source, Section 15.3, Lemma 26]{capstone}; and the corrections and measured-bank argument in \cite[Appendix to Part G, Sections 12 and 18, record pp. 232 and 238]{capstone}. In particular the proof requires the incidence localization, quantitative retained conorm, simultaneous mixed-error comparison, repeated hard-packet small-row estimates and measured bank, and the calibrated rational donor price. These are inherited mathematical results: the new deductions are conditional on these inputs, not a fresh verification of the entire incidence construction. No uniform assertion about arbitrary source implementations is made. Theorem~\ref{thm:explicitmenu} later verifies the required interfaces for a specific explicit menu.

\begin{proof}[Construction and detailed proof map]
Use the unnormalized hard or cheap donor $D_0$ of \cite{capstone}, with the two attainment formulas of that donor tautological and trivial admissible arithmetic prescriptions, preserving its price-cancelling helper and selector. Orient strong matrix slices along the middle mode. Add two private rectangular pivots on disjoint axes, one for the objective and one for attainment.

\paragraph{Protected objective.}
Let $f$ be the homogeneous quartic of Theorem~\ref{thm:noncompact} with maximum $m$ on the real unit sphere of its data dimension $n$. Choose a power of four $l\ge n$, $l=O(n)$, $a=4l$ and put $D=2+\|\operatorname{coeff}(f)\|_1$. The score $g(x)=f(x_{1:n})+D\|x_{1:n}\|^4$ on the sphere in $\R^l$ has maximum $M=D+m$. Every sufficiently good $x$ has nonzero data part and
\[
 m-f(x_{1:n}/\|x_{1:n}\|)\le M-g(x).
\]
The balanced cube, square marker and identity layers of \cite[Part A, Lemma 5 and Sections 4.1--4.3; companion Lemma B.1]{capstone} supply a balanced free frame with columns $\tfrac12(r_i,sr_i,tr_i,st u_i)$ ($s,t=\pm1$), the $r_i$ a rational orthonormal Hadamard basis, and $(u_i)$ an arbitrary real orthonormal basis. Its base price $e_0$ is known rational in both fields; the first column $u_1=x$ is free. The inherited correction gives gauged paired factors within $C\sqrt\zeta$ of this frame at base excess $\zeta$, with bounded inverse conorm. A strong middle slice has conorm at least $\Gamma/2$ on its core; weak target and base residual bounds are independent of increasing $\Gamma$ at fixed weak scales. The paired-mode Gram matrices have form $a_A I+b_A\mathbf1\mathbf1^\top$, and likewise for $B$. Rational reads in each mode produce prescribed fixed-degree polynomial vectors $q$ of $x$, both shared and column-tagged. The two distinct local/summed cube mixtures recover the sum, quadratic addresses isolate a column, and a fixed number of identity layers realizes the necessary products (\cite{jointproof}, Section 30).

For $v=x\otimes x$, write $g=v^\top Fv$ with rational symmetric $F$. On the virtual variables $q=(t,x,v)$ at $t=1$, let $Q_i$ be the matrices of $tv_{ij}-x_ix_j$ and $\|x\|^2-t^2$, let $Q_g$ represent the score and $Q_0$ the form $t^2$. With multipliers $\lambda_{ij}=-2(Fv)_{ij}$ and $\lambda_s=-2g(x)$, differentiation yields
\[
 (Q_g+\textstyle\sum_i\lambda_i Q_i-g(x)Q_0)q
 =(0,\tfrac12\nabla_Sg(x),0).
\]
The pivot contribution is $-g+2g-g=0$. Lift quadratic forms by the actual read operator $R_A(Q)=a_A\sum_h L_h^\top QL_h+b_A L^\top QL$, and likewise in the second paired mode. With forms $U_i,U_g$ reading multiplier times pivot and score times pivot on that mode, set
\[
 N=R_A(Q_g)\otimes I+\sum_i R_A(Q_i)\otimes R_B(U_i)
 +(I-R_A(Q_0))\otimes R_B(U_g).
\]
For the exact paired column matrix $Z$ and Gram $G=Z^*Z$, one has $Z^*NZ=gG$. Holding the scalar $g$ fixed, every second-mode derivative of $Z^*NZ-gG$ vanishes; the first-mode derivatives are bounded by a tame multiple of $\|\nabla_Sg\|$, by the virtual identity and actual read equations. This holds for all complex physical variations under real differentiation. With a uniform great-circle second derivative bound $L_0$, $\|\nabla_Sg\|^2\le 2L_0(M-g)$. Taylor expansion on the correction neighborhood and Young's inequality therefore give
\[
 \operatorname{tr}(P_WN)\le aM-\tfrac a2(M-g(x))+C'\zeta.
\]
Append ordinary middle slices with rational covariance $\delta(N+c_0I)$, taking rational $c_0$ above the row-sum norm and $\delta>0$ small (rational diagonal dominance and binary squares suffice). Put $T_*=\operatorname{tr}(N+c_0I)$. Least squares and the last display give exact helper price
\[
 e_H=e_0+\delta(T_*-c_0a-aM),
\]
attained on any maximizing frame; excess dominates $\zeta/2+\delta a(M-g)/2$. Choose $\delta C'\le1/2$ and $\delta T_*$ below half the correction threshold; outside the correction neighborhood the original base loss already exceeds the displayed candidate price. The fixed number of derivatives, products and inverse conorm powers has polynomial bit complexity in the source scales. First choose the scale $\sigma$ small enough that the weak parts and residual of $\sigma H$ are negligible relative to the last unused tail and retained chart floor, then increase $\Gamma$ to secure the pivot conorm, and finally decrease $\delta$ after recomputing the read estimates. The objective score does not require printing the extremely small regularization terminal. See Sections 30--32 of \cite{jointproof} for the exact lifted-variation and read formulas.

\paragraph{Independent selector.}
The new selector uses a rational symmetric space $V$ of size $h$ with equal diagonal and linear tests indexed by difference classes of an elementary abelian two-group. A nonzero rank-one element normalizes to $xx^\top$ with $x_u\in\{\pm1\}$ over either field; the tests encode sign relations and sign multiplication, hence the Boolean predicate. Success supplies an orthonormal product basis by sign-character multiplication; failure supplies no nonzero rank-one element even over $\C$. With outer group $\mathbb Z/4\times\mathbb Z/2$ and outer action matrices $D_g,J_f$, use the source eight-sector construction. Let $n_0=16h$ and use block space $U$ consisting of $\left(\begin{smallmatrix}A&B\\C&A\end{smallmatrix}\right)$ with $C\in I_8\otimes\operatorname{Mat}_h+D'\otimes V_\R+J'\otimes V_\C$, $A$ unrestricted and $B$ a rational extension of $(D+J)\otimes\operatorname{Mat}_h$ of dimension $30h^2-\dim C$. Thus $\dim U=94h^2$ is formula-independent. Include the identity slice, weak projected units $\xi P_UE_{ij}$, and character and translation edge slices (including the rational-square weighting $\nu$ of source Lemma 26). With $N_0=n_0$ times the edge count the exact price is
\[
 e_{\rm sel}=\xi^2\left(\dim U-n_0+
 \begin{cases}(1+\nu)N_0,&\F=\R,\\N_0,&\F=\C.\end{cases}\right)
\]
Indeed the sector inequality and projected-unit loss bound excess below by $a_0^2/2+\xi^2(n_0-\operatorname{tr}(P_WP_U))$, $a_0=\|(I-P_W)I\|$, with $\xi^2B_1<1/2$ in the off-identity inequality. At small excess $\epsilon$, the identity-normalized plane is within $O(\sqrt\epsilon)$ of $W$, commutative by the dual-basis representation, and the preferred sector projectors lie within $O(\sqrt\epsilon)$ of it. Every unit product localizes to a sector to that accuracy. In a failing sector its lower-left rank-one block has norm $O(\sqrt\epsilon)$ because the space $V_\F$ has positive distance from unit products. Equality of the two diagonal blocks up to $O(\sqrt\epsilon)$ and the product identity $\|A\|\|D\|=\|B\|\|C\|$ bound their norms and the trace by $O(\epsilon^{1/4})$. The fitted identity slice has trace tending to $n_0$; hence mass is $\Omega(\epsilon^{-1/4})$. On success exact sector projectors attain. On failure use the two rank-one products $\left(\begin{smallmatrix}1&\pm t^{-1}\\\pm t&1\end{smallmatrix}\right)\otimes P_i$ on coordinate lines, whose span contains the identity and tends to the desired equal-diagonal and upper-right span with projection error $O(t^2)$. Loss excess $O(t^4)$ at mass $O(t^{-1})$ proves the matching rate and infimum. These arguments, including the exact difference-class sign encoding and the sector stability estimate, are detailed in Sections 33--36 of \cite{jointproof}.

\paragraph{Joint rank allocation and value.}
Form $D_0\oplus\sigma H\oplus S_{\rm sel}$. The retained outer unfolding ranks and concatenated border paths give the common distinguished-subarray border rank $r=r_0+a+n_0$. Both new pivot budgets are linear in $d$. Enlarge the prior constant surplus parameter and provide enough principal tails for all extra slots and one unused tail. Make weak new targets negligible relative to the last unused tail and retained chart scale. The retained floor and the source residual-to-floor ratio then satisfy the hypotheses of Lemma B.2 of \cite{capstone} for each fixed $A$, for sufficiently large polynomial padding. That lemma allocates exactly $a,n_0,j-a-n_0$ independent products, extracts ordinary lists with summed loss at most the raw loss minus half the squared mixed error, and permits grouping the donor by killing just the fresh rectangles with the last-coordinate shear. Concatenation yields the converse, and thus
\[
 E_{j,\F}=E^{D_0}_{j-a-n_0,\F}+e_{\rm sel}
 +\sigma^2[e_0+\delta(T_*-c_0a-aD)]-\sigma^2\delta a\,m .
\]
The first three terms are known rational of polynomial bit length. The last gives $\omega=\sigma^2\delta a$. No claim that the total is rational is made for an arbitrary polynomial. The donor and objective helper attain, so precisely the selector governs attainment. The transfer of the mass lower bound uses actual products: at total excess $\epsilon$, the mixed error is $O(\sqrt\epsilon)$ and the extracted selector differs from its raw restriction by $O(\epsilon)$ by Lemma B.2. If raw mass is at most $\epsilon^{-1/4}$, foreign normalized products have pure selector projection $O(\epsilon)$ and deleting them changes the selector restriction by $O(\epsilon^{3/4})$. The extracted and raw retained selector lists have the same middle-last factors; their identity-slice matrices $Y'=F'L$ and $Y=FL$ both tend to $I$. Hence $F'=Y'Y^{-1}F$ with bounded multiplier. The extracted mass is bounded by a fixed multiple of the raw mass, giving the desired lower bound; concatenation gives the upper bound. The helper excess is at most $\epsilon/\sigma^2$; after least squares and frame correction its quartic gap is at most $2\epsilon/\omega$. A nearest corrected frame can be selected in the canonical gauge by algebraic minimization, including finite column permutations. Below the local thresholds and $\epsilon\le\omega\kappa\Delta/(8B_0)$ in the source precision notation (Section 38 of \cite{jointproof}), this permits the witness extraction in Theorem~\ref{thm:noncompact}. From an algebraic array a decomposition may be found by real closed field elimination; no polynomial-time extraction is asserted.

\paragraph{Literal relative-error hardness.}
The actual source bank estimate permits restoration of the fresh rectangular slots as unrestricted exceptions. With $K_0$ repeated hard packets, $s=s_0+a+n_0$ rectangular slots and $u=O(K_0)$ central losses, choose the fixed packet count $K_0$ so $b-s-u\ge\gamma d$ where $b\ge b_0K_0d$ is the number of small directions. The original helper stores one packet and multiplicity, so its slot count is independent of this fixed amplification. Additional principal tails supply one retained row and bank line per slot. The retained square factors of the original list obey
\[
 L=L_0+L_s,\quad \rank L_0\le j-b,\quad
 \|L_s\|\le B\lambda_*,\quad
 \lambda_*\le2^{-2^{\Omega(d^2)}},\qquad B=2^{\operatorname{poly}(d)} .
\]
The bounded inverse on the source isolated rows, extended by zeros, forms $F_b=FK'D'$ with $\|F_b\|\le B$ from the actual array and $\rank(F-F_b)\le s+u$. A Vandermonde integer contraction on the middle axis avoiding all nonzero middle-factor zeros gives an invertible $FDL$ with $\|D\|\le B$. The decomposition
\[
 FDL=(F-F_b)DL+F_bDL_0+F_bDL_s
\]
has first two terms of total rank at most $j-b+s+u$ and final norm at most $B^3\lambda_*$. The contraction's norm is bounded by the raw array and the covector. Consequently its determinant has modulus at most $B^{O(j)}\lambda_*^{b-s-u}$. If $Q$ clears printed rational or Gaussian-rational array denominators, $Q^j\det(FDL)$ is a nonzero Gaussian integer on the source coordinate pivots (preparatory rational maps cost polynomial bits). Thus
\[
 \log_2 Q\ge\frac{b-s-u}{j}\log_2(1/\lambda_*)-O(\log B)
 =2^{\Omega(r^2)}.
\]
The product of denominators of a literal list likewise clears its reconstructed array. Theorem~\ref{thm:upper} supplies the matching upper bound. The cheap branch uses the cheap donor list at factor $(1+A)/2$, the original core matrices of the two strong pivot slices and zero other entries, including the appended identity-layer coordinates even on the pivot slice, at precisely the reserved budgets. Its extra loss is $o(E^{D_0}_{j-a-n_0,\F})$, so it admits polynomial-length literal outputs at factor $A$. This completes the deductions from the stated source estimates. Sections 37--39 of \cite{jointproof} give the full detailed allocation, measured-bank and determinant argument.
\end{proof}

\paragraph{Exact boundaries.}
The price is affine in the encoded quartic maximum and therefore need not be rational. The fixed-relative lower bound is about literal output at a given accuracy, not the running time of computing an output or arbitrary unbounded decoding programs. The witness guarantee requires sufficiently small additive slack, not merely a fixed relative fit. The theorem is initially expressed relative to the cited hard-source estimates; Theorem~\ref{thm:explicitmenu} derives the needed interfaces for the specified explicit menu rather than assuming the inherited price table.

\section{What fixed-relative fits do and do not reveal}
The joint construction carries optimizer information, but recovering that information is distinct from finding a fit. The following results separate unrestricted decoding, spectral data, and limits of small representations.
The small physical objective score in Theorem~\ref{thm:joint} is deliberate: it preserves the absolute floor and the hard donor's relative-error separation. This also implies an information limit. All statements in this section use the hypotheses of Theorem~\ref{thm:joint}; the detailed derivations are in Sections 40--54 of \cite{jointproof}.

\begin{theorem}[Information loss in the untagged construction]\label{thm:infoloss}
For each fixed squared relative factor $A>1$ and sufficiently large padding, two instances of the untagged joint construction can have disjoint sets of acceptable polynomial witnesses and the same literal $A$-fit at each allowed budget, in either field and on either output branch. No decoder given only the list, budget and field can always recover even a one-bit-accuracy witness.
\end{theorem}
\begin{proof}
Take $p_\pm(x)=(x\pm2)^2$ and precision parameter $s=1$. Use identical formula data, padding and common size and scale bounds. The signs of coefficients can be changed without changing the number of arithmetic gates; the strong objective matrices are independent of those signs. Use the same donor and selector, and take a donor list at squared relative factor $(1+A)/2$. On the new rectangular pivots retain just the common strong core matrices. The omitted weak squared norms are $o(E^{D_0}_{j-a-n_0,\F})$ uniformly by the source scale estimates. Both full infima are at least the donor price. A strictly smaller initial slack allows rational or Gaussian-rational approximants common to both targets. Their acceptable half-unit sublevel intervals around $2$ and $-2$ are disjoint. The argument does not prevent a decoder supplied with the polynomial from solving a new optimization problem.
\end{proof}

\begin{theorem}[Output-sensitive decoding by instance transmission]\label{thm:transmit}
A modification retaining the guarantees in Theorem~\ref{thm:joint} admits a decoder from a literal $A$-fit alone in a known format at sufficiently large polynomial padding, for either the list or array representation. For polynomial and unary-precision description length $w$ and literal output length $b$, it recovers the witnesses of Theorem~\ref{thm:noncompact} at bit cost $\operatorname{poly}(b)+2^{w^{O(1)}}$, including an exact algebraic minimizer in the attained polynomial case. On the hard branch, polynomial padding can make this polynomial in $b$. The decoder explicitly solves an auxiliary global minimization; it is not a direct extraction from a near-minimizer, and has no polynomial-time guarantee on the cheap branch.
\end{theorem}
\begin{proof}
Encode a prefix-free description of the polynomial and unary precision as binary pairs $01$ and $10$ for bits zero and one, with a terminal $01$ guard. Write $u$ for that binary fraction and multiply the selector by $1+u$. This changes only its price by the known squared scale factor, preserves rank, attainment and mass exponent, and changes weak norm by at most a factor of two. Place the first diagonal identity-slice entry at the first physical entry. The inherited unnormalized donor tail and weak-scale estimates ensure absolute Frobenius error below $2^{-d}$ for sufficiently large $d$ at any allowed budget and fixed $A$. Take $d$ at least twice the unpaired description length plus four (and enlarge the polynomial padding as needed). The paired-digit cylinders have a quarter-cylinder margin owing to the terminal guard; hence the real part of the first fitted entry recovers the instance description. For a rational or Gaussian-rational list this entry is computed by rational arithmetic in polynomial time in the literal length.

The recovery does not transmit a solution. To compute one, specialize the cleared coordinate critical matrices of the regularized polynomial used in Theorem~\ref{thm:noncompact} at its prescribed nonzero regularization parameter. Their determinants have nonzero leading coefficients, and each coordinate of every coercive global minimizer lies in the finite root list of its coordinate polynomial. Enumerate the Cartesian product of the real root lists and choose the tuple of lowest regularized objective; every tuple is a feasible argument, and a global minimizer occurs in the grid. The cutoff, nearest-root and exact evaluation tests in Theorem~\ref{thm:noncompact} then give the finite-infimum or minus-infinity witness and the exact algebraic minimizer whenever one exists. Cache the reduction of each monomial up to the total degree of the critical bank, rather than expanding every reduction tree. The bank size, coefficient bit lengths after specialization, number of tuples, and algebraic comparison separation-bit bounds are each $2^{w^{O(1)}}$; determinant interpolation, rational elimination, univariate root isolation and interval refinement take this bound as well (see \cite{jointproof}, Section 42 for the detailed counting and number-field norm bounds). Polynomial padding makes $2^{w^{O(1)}}$ bounded by a polynomial in the hard-branch printed length $b\ge2^{\Omega(d^2)}$. The same auxiliary search could be performed directly if the original polynomial were supplied. This proves precisely the claimed output-sensitive cost.
\end{proof}

\begin{corollary}[Limits of direct recovery and explicit witness time]\label{thm:limits}
At every fixed squared relative factor $A>1$, every real unit direction of the protected objective frame occurs in a concatenated mathematical $A$-fit at sufficiently large padding, on either field and any allowed budget. Even if the polynomial is supplied, a decoder returning explicit binary rational approximate witnesses cannot always have runtime polynomial in the polynomial length and a supplied literal constant-relative fit length on the cheap branch.
\end{corollary}
\begin{proof}
Complete any unit direction $x$ to the free orthogonal frame and use least squares on its exact paired plane. Relative to the optimum the objective block adds exactly $\sigma^2\delta a(M-g(x))\le\sigma^2\delta T_*=o(E_{j,\F})$, since all exact base losses agree and each plane captures between zero and the total weak score norm. Use actual donor and selector lists with joint excess less than the remaining strict slack. Concatenation works even when the infimum is unattained. Strict slack also allows rational or Gaussian-rational perturbations of the mathematical factors, but no decoding continuity follows.

For the second claim take the sparse quartics
\[
 p_n(x)=(x_1-2)^2+\sum_{i=1}^{n-1}(x_{i+1}-x_i^2)^2.
\]
Their minimum is zero by exact iteration. If $p_n(x)\le1/16$, then $x_1\ge7/4$ and $x_{i+1}\ge x_i^2-1/4$, so $x_{i+1}-1/2\ge(x_i-1/2)^2$ whenever $x_i\ge7/4$. Induction gives $x_n-1/2\ge(5/4)^{2^{n-1}}$. Explicit positive-denominator binary rational output requires $\Omega(2^n)$ numerator bits, yet the polynomial input has polynomial length and the cheap switch gives a polynomial-length literal fit with polynomial padding. Writing the witness itself takes exponential time. This does not cover compressed witnesses or rule out other constructions admitting output-sensitive direct decoding.
\end{proof}

\paragraph{Source-estimate refinements and their limits.}
Sections 43--49 of \cite{jointproof} supply additional proofs of the balanced cube, real-frame correction, read transport, sector inequality and rectangular mixed-loss comparison under the retained-space/localization hypotheses. In particular the direct correction avoids a spectrally separated contraction: a complex symmetric slice $M_k$ with transpose-orthogonal eigenvector $a_i$ admits
\[
 a_i^\top(M_k-\overline{M_k})\overline{a_i}
   =(\lambda_{ki}-\overline{\lambda_{ki}})\|a_i\|^2,
\]
whence its imaginary eigenvalue part is controlled by the actual imaginary slice norm. The corrected real frame follows by polar normalization. \cite[Section 53]{jointproof} proves the measured-bank split by maximum-volume minors: a selected base $q\times n$ row matrix $U$ of conorm $h>0$ has a column minor of conorm at least $h/C$, $C=\sqrt{1+q(n-q)}$. The actual selected matrix $K$ is full column rank if its selected rows differ by at most $h/(2C)$; other rows need not be bounded. In the actual unfolding $Y=FP$, writing $K=P_{:,I}$ and $D=(K^*K)^{-1}K^*$ gives $F_b=Y_{:,I}D=FKD$ with $\|F_b\|\le2C\|Y\|/h$ and $\rank(F-F_b)\le j-q$. Restoring deleted rectangular and tail rows adds their number to the rank, with tail pivot columns cleared and rectangular rows zero on old columns after the assumed bounded complementary-coordinate elimination, so a restored rectangular column pays its rows only once; see \cite[Section 53]{jointproof}. Inverse transformations multiply the perturbation by their inverse norms. Neither this linear algebra nor the measured split proves the needed base conorm and actual repeated-packet perturbation estimates. Sections 50--52 further give a rational-baseline cancellation conditional on a normalized regular minimum chart, tame derivative and inverse bounds, center computation and the exact source scale order. These chart assumptions, incidence localization, repeated-packet estimates, rank and measured-bank hypotheses, and donor price calibration remain necessary sources. These refinements alone do not validate all source inputs; Theorem~\ref{thm:explicitmenu} gives the explicit-menu assembly.

\section{Direct extraction from spectral candidates}
\begin{corollary}[Direct spectral-candidate decoding]\label{thm:pencil}
Retain the source price, margin, retained-conorm and localization hypotheses of Theorem~\ref{thm:joint}. Suppose a sparse rational polynomial is supplied with a rational matrix $C$ of simple real spectrum and dense rational univariate coordinate maps $h$ such that $\{h(\alpha):\alpha\in\operatorname{spec}C\}$ contains a global minimizer. Assume the total and composed degrees are polynomially bounded and precision is unary. An extension by a zero-price ordinary pencil preserves the price, both independent attainment switches, sharp nonattainment mass exponent, common distinguished-subarray border rank with fixed proportional surplus, and sharp literal hard/cheap output laws, with the rank budget translated by $n=\dim C$. A literal constant-relative factor list gives a direct decoder of a minimizing candidate through its component ratios and algebraic comparisons, without solving the original optimization again. Array-only ratio extraction is not asserted.
\end{corollary}
\begin{proof}
Append on disjoint axes the slices $I_n,C$, with first-mode row space $\{(y,C^\top y):y\in\F^n\}$. Spectral dual bases express both slices using $n$ products and the identity certifies the corresponding border rank. Increase the reference rank by $n$, enlarge the original constant surplus parameter to absorb the shift, and pad with $n=o(d)$. At a competitive fit with residual norm $v$ and mixed error $b_0$, set $\theta=b_0/m_0$, where $m_0\le1$ is the retained conorm. The old retained combinations and new identity rows give a graph over old leading coordinates $x$ and pencil coordinates $y$; the full budget dimension is attained. The mixed strips have norm $O(\theta)$, and the second pencil row equals $C^\top y$ up to $O((1+\|C\|)v/m_0)\|(x,y)\|$.

All unit products concentrate on individual pure blocks; identify the new terms by majority squared mass of both paired factors on the new axes. The second-row bound forces their zero middle entry nonzero. With that entry normalized to one, the mixed graph equations are
\[
 C_i y+D_i x=u_i y,\qquad x=P_S[(u_i(Ay+Bx))_i],
\]
with stacked maps $A,B,C_i,D_i$ of norm $O(\theta)$. The fixed-point contraction from the rectangular allocation proof gives $x=Xy$, $\|X\|=O(\theta^2)$, for every new product. Old localization bounds the old counts by $j$, so the independent list contains exactly $n$ new products with $y$ vectors a basis. The second row induces one matrix $R$ on the new graph, differing from $C^\top$ by $O((1+\|C\|)v/m_0)$. These basis vectors are eigenvectors of $R$, whose eigenvalues are precisely the ratios of the two normalized middle entries.

Root and discriminant bounds give inverse-exponential separation and exponential projector-norm bounds, with polynomial logarithms in the dense input. On disjoint circles about the roots the resolvent of $C^\top$ is bounded by the sum of spectral projector norms divided by the radius. Taking the source residual-to-conorm ratio below its reciprocal gives the same root count for $R$ on each circle by the inverse series and a homotopy. Every candidate is therefore recovered as one measured ratio. Take real parts and compare values of $p(h(t))$. For exact selection, the square-free resultant of the characteristic polynomial and $z-p(h(t))$ gives inverse-exponential distinct-value separation; ties are harmless. Return the selected isolated root and coordinate maps. All tolerances and costs have polynomial bit bounds in the dense data, unary precision and literal list length.

The new last coordinates have old component $(A+BX)y$. Shearing by that graph kills the new products and leaves an old list with residual at most $a+O(\theta)b_0$, where $a$ is old raw pure residual. Its square is at most $a^2+b_0^2/2$ within the retained onset. Exact loss addition, concatenation and the bounded shear therefore preserve price, attainment and cancellation mass. For the cheap branch, rational approximation of the fixed spectral products costs polynomial bits by the projector bounds and the donor floor. For the hard branch the extracted $j\times j$ retained contraction is invertible and within $B^{O(1)}\lambda_*$ of rank at most $j-b+s+u$. The raw old contraction differs from the extracted one by rank at most $n$ (the shear factors through the $n$ new last coordinates). Its rank is at least $j-n$, and its distance to rank $j-b+s+u+n$ is equally small. A nonzero $(j-n)$ minor has determinant bounded by $B^{O(j)}\lambda_*^{b-s-u-2n}$ by singular values. Since $b-s-u=\Omega(d)$ and $n=o(d)$, clearing actual printed-array denominators gives the unchanged exponential lower bound. The universal upper bound matches it as before. Full details: \cite{jointproof}, Sections 55--57.
\end{proof}
A concrete class requiring no supplied matrix is a coercive univariate polynomial with real-rooted derivative, using the companion matrix of its square-free derivative and the identity coordinate map. Independent sums admit disjoint translated root intervals and separate candidate comparisons, and rational invertible affine changes can be undone. Arbitrary noncompact polynomials do not necessarily have such a polynomial-size spectral candidate set.

\section{An obstruction even for compact individual algebraic coordinates}
\begin{theorem}[Witness representation obstruction]\label{thm:compressedwitness}
No extension retaining polynomial-size inputs and a polynomial-length cheap branch for arbitrary polynomials can guarantee a decoder polynomial in those lengths returning explicit rational witnesses in ordinary binary, rational significands with separate integer exponents, or individual algebraic coordinates specified by sparse integer annihilators with binary exponents. This holds at a fixed witness accuracy, even if the decoder may solve a new optimization problem. Unrestricted arithmetic circuits and witness-length-sensitive algorithms are not covered.
\end{theorem}
\begin{proof}
For $n\ge3$ take the rational quartic
\[
 p_n(x,y)=(x_1-3)^2+\sum_{i=1}^{n-1}(x_{i+1}-x_i^2)^2+
 (x_n(y-1)-1)^2.
\]
The minimum is zero by squaring and solving the final reciprocal. At value at most $1/2$, $x_1>2$, $x_2-1>2$ and $x_{i+1}-1\ge(x_i-1)^2$, so $x_n>2^{2^{n-2}}$ and $0<t=y-1<2/x_n$. Thus $1<y<2$. For a rational significand $y=(a/b)2^k$ with positive integers $a,b$, $|k|$ is bounded by their combined bit length plus one. Clearing $2^k$ and using $y\ne1$ forces $\Omega(2^n)$ significand bits.

More generally, let $P$ be a nonzero sparse integer annihilator of $y$ of binary length $B$ and degree $D\le2^B$; it has at most $B$ distinct terms and coefficients of modulus at most $2^B$. Its order $m$ at $1$ is less than the number of terms by the Vandermonde determinant on distinct exponents, using powers of $X\,d/dX$. In $P(1+t)/t^m$ the constant term is a nonzero integer. If $Dt\le1/2$, binomial expansion bounds the remaining absolute sum by $2B2^BD^{m+1}t$, which must be at least one. Otherwise $t>1/(2D)$. In either case $t\ge2^{-O(B^2)}$, implying $B=\Omega(2^{n/2})$. A satisfiable cheap switch and fixed accuracy allow a polynomial-length input and admissible literal fit by polynomial padding and the assumed cheap guarantee. The output length alone rules out polynomial runtime. The example itself has a short repeated-squaring circuit, which is why the conclusion does not cover general compressed witnesses. See \cite{jointproof}, Section 58.
\end{proof}

\paragraph{Further incidence-source deductions.}
Sections 59--75 of \cite{jointproof} give detailed source-geometry proofs at their stated row-layout, pivot, conorm and tolerance hypotheses. The explicit private-pivot row/sample menu gives product localization and transverse derivative bounds, repeated-packet Schur comparison and removal of divergent cross-packet scales, seed-independent measured-bank pivots, relative-incidence reconstruction with error proportional to the extracted multiplier, address and strip-division controls for the hard recurrence, and retained principal-tail loss addition. The local inverse incidence chart is proved by graph substitutions with independent masters and single final comparisons, transverse projection estimates, and radial integration to give a bounded left inverse. In particular these results reduce the source assumptions: they did not by themselves derive a regular normalized arithmetic center (addressed for the specified packet in Corollary~\ref{thm:regularcenter}) and the uniform source-price construction (the fixed-menu case is proved in Theorem~\ref{thm:fixedmenu}), or establish that all exterior conorm/perturbation bounds and the needed scales hold simultaneously for every budget. Those remain explicit inputs, as stated in the detailed proof record. The direct pencil construction above uses the stated source tolerance and price calibration, supplied on the explicit menu in Theorem~\ref{thm:explicitmenu}; no unrestricted general direct decoding is inferred.

\section{Noncompact linear fibers and a spectral limitation}
The retained graph tolerance in the pencil construction permits a more direct localization argument. In the orthogonal block sum of leading spaces, a unit product in the fitted plane has block masses $p_i,q_i$ with $1-\sum_i p_iq_i\le\eta^2$, where $\eta$ is the projector error. The largest $p_i$ is at least $1-\eta^2$ and its corresponding $q_i$ at least $1-2\eta^2$. An isolated old product is close to an original label by the local localization result in Section 60 of \cite{jointproof}. In its affine pivot chart, added foreign-factor directions have disjoint mixed blocks perpendicular to the local derivative and original leading sum; these directions preserve the transverse conorm. A chord between two products in the same chart has projected norm at least $(1/B-O(B\eta))\|h\|$ by bilinearity, but at most $B\eta\|h\|$ by fitted-plane membership. Thus they coincide for small retained error. Coordinate tails have a single label; rectangles retain their fixed-point dimension bound when the pencil graph is included in the foreign space. This removes the separate enlarged-ambient uniqueness assumption from Corollary~\ref{thm:pencil}, provided the original quantitative localization and graph tolerances hold (\cite{jointproof}, Section 76).

\begin{theorem}[Direct recovery with noncompact linear fibers]\label{thm:fibers}
Retain the price, margin and scale hypotheses of Corollary~\ref{thm:pencil}, using the preceding localization result. Let $F$ be a dense rational coercive univariate polynomial with real-rooted derivative, $A(x)$ a rational polynomial matrix of size $m\times l$, $1\le m\le l$, of full row rank over $\Q(x)$, and $b(x)$ a rational polynomial column of length $m$. With dense univariate entries and unary precision, for
\[
 P(x,y)=F(x)+\|A(x)y-b(x)\|_2^2
\]
every sufficiently padded literal constant-relative factor list, together with the polynomial, supports direct recovery of a global minimizer when one exists and otherwise rational points of loss at most $\inf P+2^{-s}$. The bit cost is polynomial in the input, unary precision and literal list length. The tensor's own attainment predicates remain independent of attainment of $P$. The conclusion applies to sums on disjoint variables in the stated coordinates.
\end{theorem}
\begin{proof}
A nonzero maximal minor vanishes at finitely many points. Off them the system is solvable, hence $\inf P=\min F$ by continuity and density. Attainment is equivalent to consistency at some minimizing critical root. Encode $P$ in the old objective block at polynomial size (the entries are quadratic in $y$) and append the pencil of the square-free derivative of $F$ without supplying a minimizing root. At the measured real parts of the pencil ratios, take isolation radius below one quarter of root separation, reserving half for spectral error and half for dyadic rounding, and small enough to guarantee value error less than an eighth of a lower bound on distinct critical-value gaps (use gap bound one when there is just one distinct value). Keep every value within half that bound of the smallest; exactly all minimizing critical roots survive, including ties. Exact minor-zero tests by gcd with the square-free derivative and root counting in the isolating interval, followed by Cramer solves with free variables zero, yield an algebraic witness if any fiber is consistent. The determinant polynomial degrees and coefficient bits are polynomial by determinant expansion and interpolation, and only polynomially many pivots are needed.

If every minimizing fiber is inconsistent, take a retained root with measured center within $2^{-s}/(8L)$ of it, where $L\ge1$ bounds $|F'|$ on an enlarged root interval. Test $mD+1$ distinct rational points within distance $2^{-s}/(4L)$ of the center, where $D$ bounds degrees of matrix entries (the constant matrix case uses the center). A nonzero maximal minor has degree at most $mD$, so one test permits an exact rational solve. The mean-value bound gives total loss at most $\inf P+2^{-s}$. Ordinary fraction arithmetic gives polynomial bit cost. Bounded subsequences as $s\to\infty$ in the unattained case would contradict nonattainment by continuity. Split precision by adding $\lceil\log_2 k\rceil$ bits for each of $k$ disjoint summands; rational approximations for individually consistent summands are available by the same full-rank sampling argument if another summand is nonattaining. Exact tied-root checks are essential: for $(x^2-1)^2+((x-1)y-1)^2$, only the minimizing root $-1$ has a consistent fiber. If the univariate base is unbounded below, choose its negative leading direction and $mD+1$ successive sufficiently large integers avoiding rank drops; the leading term dominates the lower-term coefficient sum and requested negative threshold, so no spectral read is needed for this case. The zero-price pencil, shift of budget and mixed-loss comparison are unchanged. See \cite{jointproof}, Sections 76--78.
\end{proof}

\begin{corollary}[Finite linear-pencil spectral obstruction]\label{thm:spectralobst}
Polynomial-order rational regular linear pencils, even arbitrarily many finite pencils, cannot universally recover exact minimizers of sparse rational quartics by rational field operations on their finite eigenvalues. This does not exclude approximate recovery or additional algebraic root operations.
\end{corollary}
\begin{proof}
The sparse quartic $(x_1^2-2)^2+\sum_{i=1}^{n-1}(x_{i+1}^2-x_i)^2$ has minimum zero and forces $x_n^{2^n}=2$ at every minimizer. Eisenstein gives degree $2^n$. If the compositum $K$ of the finite pencils' splitting fields contains $x_n$, normality contains all its conjugates and thus a primitive $2^n$th root of unity by their ratios. For pencils of orders at most $D$, the Galois group of $K$ embeds in a finite product of $S_D$ by its action on all roots (complex eigenvalues included). Restriction surjects onto the cyclotomic Galois group. Its automorphism given by fifth powers has order $2^{n-2}$ for $n\ge3$, by successive squaring. A lift has order divisible by $2^{n-2}$. The order of an element in the product of symmetric groups is the least common multiple of its cycle lengths, forcing a cycle of length at least $2^{n-2}$ and hence $D\ge2^{n-2}$. This rules out polynomial-order pencils in the stated exact field-operation model, not arbitrary compressed algebraic descriptions.
\end{proof}

\section{Successive algebraic extraction and degree barriers}
\begin{corollary}[Successive algebraic-root extraction]\label{thm:successive}
Under the source hypotheses of Theorem~\ref{thm:fibers}, let $P(u)$ be a base objective covered there (including independent sums, or its unbounded case) and append successive fresh variables,
\[
 Q(u,z)=P(u)+\sum_{i=1}^kR_i(u,z_1,\ldots,z_i)^2.
\]
Assume polynomial-size sparse expansion and the preceding degree and unary-precision conditions. At each stage assume a prescribed real root rule succeeds at every base point along the chosen path: for example a monic odd-degree equation or a nonnegative even root of a power equation with nonnegative radicand. Use shared finite expressions with rational operations, the isolated algebraic roots of the base decoder, and least real zeros of nonzero univariate polynomials in previously computed real coefficients (zero for an identically zero specialization), or a prescribed nonnegative even root. Constant-relative literal factor lists yield exact minimizing expressions when a minimum exists and expressions meeting requested sublevels otherwise, retaining the original source-conditioned tensor guarantees at the shifted budgets. The expression length is polynomial in the supplied residual descriptions and references; there is no bound asserted on expression evaluation or sign-testing time.
\end{corollary}
\begin{proof}
Use $Q$ as the original arbitrary sparse polynomial input of Theorem~\ref{thm:joint}, with the pencil for $P$ and with padding accounting for the entire input size. Its source-conditioned rank allocation and price-preservation argument depends on dimensions and bounds, not on the pencil being a derivative of $Q$. By successively taking the indicated roots, every base point lifts to one with $Q=P$; conversely $Q\ge P$ on every point. Infima and attainment agree, so the base decoder followed by those root gates gives the exact or approximate-sublevel expression. Each gate can refer to earlier coordinates by index, avoiding duplication. A nonattained escaping base sequence remains escaping; for rational sublevel witnesses first reserve half the slack and approximate the lifted algebraic point with dyadic vectors using exact comparisons until the change in $Q$ is less than the other half. Continuity ensures termination, not polynomial running time. In the unbounded case the base construction needs no pencil. See \cite{jointproof}, Section 79.
\end{proof}

\begin{theorem}[Sharp quadratic-chain degree trade-off]\label{thm:degree}
Let $n\ge3$, $\beta^{2^n}=2$, and let $K$ be a compositum of splitting fields of any finite collection of rational regular linear pencils of orders at most $D\ge1$. Then
\[
 2^{\max(0,n-\lfloor\log_2D\rfloor)}\mid [K(\beta):K].
\]
Any finite extension tower over $K$ containing $\beta$ has product of step degrees divisible by this power. In particular, without further extensions some pencil must have order at least $2^n$.
\end{theorem}
\begin{proof}
In a common finite Galois extension containing $K,\beta$ and a primitive $2^n$th root $\zeta$, lift the cyclotomic automorphism $\zeta\mapsto\zeta^5$ to $g$. This negates $\sqrt2$ (expressed by primitive eighth roots), so if $g\beta=\zeta^a\beta$, then $a$ is odd. Thus $g^t\beta=\zeta^{a(5^t-1)/4}\beta$ and the exponent has two-adic valuation $v_2(t)$ for $t>0$, by the doubling identity and the odd geometric sum. The orbit of each $\zeta^j\beta$ has length $2^n$, since changing $\beta$ to $\zeta^j\beta$ changes $a$ to $a+4j$. Put $e=\operatorname{lcm}(1,\ldots,D)$. The permutation action of $g$ on each determinant root set gives $g^e|_K=1$. Its cycles on the conjugates over $K$ all have size $2^n/\gcd(2^n,e)$, which divides their number. Multiplicativity proves the tower claim. For the positive root the bound is attained by a companion of $X^{2^h}-2$, $h=\min(n,\lfloor\log_2D\rfloor)$, followed by $n-h$ square roots; this sharpness allows nonreal spectra and is not a real tensor implementation.
\end{proof}

\begin{theorem}[Prime-degree obstruction at arbitrary depth]\label{thm:prime}
There exist sparse quartics with $O(n)$ variables and bounded integer coefficients for which exact minimizing coordinates cannot be returned from any finite number of rational regular pencils of order at most $2^n$ and any finite sequence of univariate algebraic root operations of degree at most $2^n$, even with coefficients formed by field operations on prior outputs. Root selection, conjugation and rational or Gaussian-rational tensor fits are permitted.
\end{theorem}
\begin{proof}
For $n\ge2$, Bertrand's postulate gives a prime $2^n<p<2^{n+1}$. Encode $x^p=2$ by repeated squaring and conditional multiplication according to the binary digits of $p$, each with a fresh output variable, and sum the squares of all defining residuals and the last residual $w-2$. This is a quartic with linearly many variables/monomials, bounded coefficients, and minimum zero at a real positive root; all minimizers satisfy $x^p=2$. Eisenstein gives prime degree $p>2^n$.

Start with a finite normal extension of degree prime to $p$ containing the rational or Gaussian-rational data (adjoin $i$ if necessary). At each step adjoin the splitting fields of the selected nonzero polynomial and all its coefficient conjugates over $\Q$. Their relative groups embed in symmetric groups of degree at most $2^n<p$, hence all degrees are prime to $p$. The compositum is normal over $\Q$ by construction and remains of degree prime to $p$ by the tower law. The same argument covers the finite eigenvalue sets of rational pencils and all computation branches. Field operations, conjugation and zero-polynomial conventions stay in the resulting field. Thus it cannot contain $x$. Neither approximate witnesses nor high-degree root gates or simultaneous polynomial systems are covered. See \cite{jointproof}, Section 81.
\end{proof}

\section{Regular source charts and coupled rational sections}
The following local result concerns the zero-tilt incidence source used in the price-transfer argument. It does not assert full source calibration.
\begin{corollary}[Regular analytic center at the specified source packet]\label{thm:regularcenter}
For the zero-tilt packet with the rank, menu, graph and pivot bounds of Sections 59--75 of \cite{jointproof}, independent slacks on original tests and the masked output rectangles of the source, and with the paired labels completed by the $U$ slices spanning the leading plane, the local analytic regularity hypothesis of Section 50 of \cite{jointproof} holds. In particular, its parametrized array map has reciprocal-tame derivative conorm and tame first two derivative norms on the prescribed free ball, the centered residual is small and all competitive minimizing sequences in the stated onset are covered. This establishes analytic regularity conditional on the packet data, not polynomial encoding complexity or the simultaneous global source-price calibration.
\end{corollary}
\begin{proof}[Proof map]
The detailed proof is in Sections 82--85 of \cite{jointproof}. Recover the leading plane from the retained minor, isolate each pivoted product by the base derivative left inverse and use real minor solves for analytic, conjugation-equivariant reads. The kernel tests give normalized products $q_b$, and expansion in them yields the multiplier $\lambda$ from the ratio of the central diagonal entries of the measured matrices. The inverse incidence chart gives $(h,F(R))=\lambda(\eta,\beta)$ for the transverse and arithmetic errors. A pivot-compatible complement and independent row-scale equations fix row-last pivots (one common sample scale controls the pinned row). Conversely, for chart coordinates satisfying $F(R)=\lambda\beta$, set $h=\lambda\eta$ and undo the measured expansion with $J=\lambda C'$. The array formulas extend across zero and the $U$-completed paired sublist persists by its minor. Normalize the simple-spectrum address by its fixed real analytic reads.

Write $w$ for the small ideal endpoint, $\theta=s^p$, and express the regular coordinates $r$ around their ideal zero-bit values as $r=r_0(s)+\theta\rho$, $T=\theta V$, $\lambda=\theta^2 a$. The small-fit tests force the zero bit root within the stated onset, and give $\|\rho\|\le B\epsilon/\xi$, $a-1=O(B\epsilon)$ and $|s|\le2w$. Definition errors carry $\theta^2$, regular residuals divide by $\theta$ and the terminal solves using $V$ near identity. For each masked test keep the output-rectangle slack free and solve exterior slack entries using the principal block of left multiplication by $V$. All generated weight, scan, state and copy equations admit the prescribed divisions; the earlier strip-division estimates cost fewer than $9000d^3$ powers of $s$, whereas $p=d^8$, leaving at least six powers in the perturbations at the stated large-padding onset. At zero the comparison pivots are units, the seed and successor equations are squarings with inverse row sums at most two, and the other blocks are tame difference and matrix solves. The inverse derivative thus persists on a reciprocal-tame disk by the quantitative implicit function theorem with the endpoint temporarily omitted.

The omitted endpoint is $s=w+s^6J_1(s,v)$ with $J_1$ analytic and tame by bounded inversion and the normalized recurrence. On $|s-w|\le w/2$ it is a contraction with derivative $O(Bw^5)$ and displacement $O(Bw^6)$. The remaining independent test solves for $z$ with coefficient $\kappa I+O(B\theta)$, where $\kappa=\xi^{1000}$. Coverage follows by reading every sufficiently competitive actual fit into these solves: its regular coordinates obey the above bounds, normalized states/copies/scans are within $B|s|^6$ of their ideal values, and all divided primed and off-strip variables follow by the unit solves. Conversely the entire prescribed free ball of radius $\sqrt w$ produces actual fits, since $s,a$ stay nonzero. The center error is $O(Bw)$. All free parameters other than $\rho,a-1$ have the ambient reads, while the regular slack derivative at zero in $\rho$ has a reciprocal-tame inverse conorm by the fixed address, scan and bit equations; the terminal slack has identity derivative in $a$. Their stacked conorm persists on the free ball. This yields the derivative and coverage estimates for the array map and the local strict-convexity conclusion of \cite[Section 50]{jointproof}. No polynomial-time center computation or fixed-degree $O(d^2)$-variable normalized arithmetic encoding follows solely from this analytic argument; Theorem~\ref{thm:fixedmenu} supplies these additional deductions for the stated fixed menu.
\end{proof}

\begin{corollary}[Direct approximate recovery with coupled rational zero sections]\label{thm:coupledsection}
Retain the transfer hypotheses of Theorem~\ref{thm:fibers} and choose the retained graph tolerance sufficiently small for the specific geometric and spectral inverse bounds. Let
\[
 P(x,y)=\sum_{i=1}^k F_i(x_i)+G(x,y),
\]
where the $F_i$ are as in Theorem~\ref{thm:fibers}, and $G$ is nonnegative with a supplied rational zero section $y=N(x)/D(x)$ whenever $D(x)\ne0$, with nonzero sparse polynomial denominator. Assume polynomial-size sparse expanded data, polynomial total degree, and unary precision. Every literal constant-relative factor list and the input data yield a rational $2^{-s}$-sublevel witness in time polynomial in those lengths, retaining both field attainment switches and the shifted price and output guarantees. No test of attainment of $P$ is required.
\end{corollary}
\begin{proof}
Use a shifted derivative pencil per coordinate. Compare measured critical values separately as in Theorem~\ref{thm:fibers}, then round the selected ratios to rational centers $c_i$ within $\delta=2^{-s}/(4L)$ of minimizing roots, where $L\ge1$ bounds the sum of absolute base derivatives on the enlarged root-bound interval. Find a rational $q$ with $D(q)\ne0$ as follows: specialize variables successively, retaining a nonzero coefficient group in the remaining variables by choosing a value in $\{0,\ldots,\deg D\}$. Sparse term count never increases and coefficient heights are polynomial after clearing original denominators (evaluation multipliers bounded by a power of $\deg D+1$). The line restriction $D(c+t(q-c))$ is nonzero at $t=1$. Test $\deg D+1$ distinct positive rationals with $t\le\delta/(1+\|q-c\|_\infty)$. One avoids its zeros. Return that $x=c+t(q-c)$ and $N(x)/D(x)$. The penalty is identically zero and the base cost is within $2L\delta$ of its lower bound; arbitrary precision establishes that bound as the infimum. Evaluation cost is polynomial in the sparse data, degree and unary precision, with no denominator bound at the limiting minimizing tuple required. This includes $G=\sum_jH_j(x,D(x)y-N(x))^2$ when $H_j(x,0)$ vanishes identically and expansion meets the stated degree and size conditions. The added exact zero-price pencils are unchanged, and the preceding source-conditioned transfer proves the tensor guarantees. See Sections 86--87 of \cite{jointproof}. This is not an arbitrary-polynomial direct decoder.
\end{proof}

\section{One implicit root for arbitrary polynomial witnesses}
\begin{theorem}[Indexed determinant witness representation]\label{thm:oneroot}
For any sparse rational polynomial $p$ and unary precision $s\ge1$, a polynomial-time procedure writes a polynomial-size indexed determinant and common root expression for a real point $x$ satisfying $p(x)\le\inf p+2^{-s}$ for finite infimum and $p(x)<-2^s$ for infimum $-\infty$. One least real zero of a square-free univariate polynomial is the only root selection for this approximate point; coordinates are determinant derivative ratios at that root. Rows are specified by indices of polynomial bit length, entries by rational arithmetic and powers of two with binary exponents. Constant polynomials may return zero directly. The representation does not bound expanded matrix size, root isolation or printed output length. Additional algebraic rounding recovers an exact minimizer when one exists, but need not have polynomial evaluation cost.
\end{theorem}
\begin{proof}[Proof map]
Use the regularization and scales of Theorem~\ref{thm:noncompact}. For the inherited even regularizer degree $e>\deg p+1$, parameter vector $b$, and tiny positive $t$, put $h_b(X)=p(X)+t\sum_iX_i^e-\sum_i b_iX_i$, $r_*=e-1$. Index rows and columns by monomials of total degree at most $n(e-2)+e$. There are $N=r_*^n$ box monomials with exponents below $r_*$. Box rows are $X^\alpha(z-h_b)$; remaining rows use $X^{\alpha-r_*e_i}\partial_i h_b/(et)$ at the first exponent $\alpha_i\ge r_*$. Elimination by degree makes the nonbox block triangular with diagonal one, since replacement strictly lowers degree. The determinant $\chi(z,b)$ is monic of degree $N$ in $z$ and vanishes at every stationary value by the nonzero monomial evaluation vector.

For generic simplicity choose positive weights $c_i$ with all order-$r_*$ root-of-unity sums $\sum_i c_i^e\xi_i$ distinct, by avoiding finitely many proper linear collision spaces. At $b_i=etT^{r_*}c_i^{r_*}$ and $X=TY$, the scaled gradient tends to $Y_i^{r_*}=c_i^{r_*}$. Its $N$ simple solutions persist, with distinct scaled values tending to $-(e-1)t\sum_i c_i^e\xi_i$ (up to consistent choice of the root-of-unity labels). Thus the discriminant is not identically zero. On the simple open set differentiation of the stationary value yields $\partial_{b_i}z=-x_i$ and
\[
 x_i=\frac{\partial_{b_i}\chi(z,b)}{\partial_z\chi(z,b)}.
\]
Substitution into the value and gradient identities, clearing denominators and dividing by monic $\chi$ gives remainders of degree below $N$ vanishing on every root in an open parameter set. Their coefficients vanish identically. Therefore at every simple specialization each real root yields a real critical point with that value.

The coefficient and degree estimates of Section 90 of \cite{jointproof} bound a nonzero integer multiple of the discriminant by total parameter degree and log coefficient norm less than $U=H^{20}$, where $H$ is the large regularization exponent from the stated input scale. Set $M=U+1$, $L=H^{32}$ and $b_i=2^{-L M^{i-1}}$. Distinct parameter monomials map to distinct powers of $2^{-L}$; after removing the smallest power, the nonzero integer leading coefficient dominates the tail. Thus all roots are simple and exponent descriptions are polynomial in input length. By coercivity the minimum of $h_b$ is a real critical value and every real root represents such a point; hence the least real root gives its global minimum. Both perturbed and unperturbed minimizers are in the radius-$R$ cube by the regularization dominance bound. Comparing their values gives $0\le g_t(x)-v(t)\le2nR\max_i|b_i|<\Delta$. The regularization cutoff then gives the specified witness, and the exact-rounding tests use the unperturbed regularized value $g_t(x)$. Constants and the bit estimates are those of Sections 88--90 of \cite{jointproof}; the determinant derivatives are indexed sums with a differentiated row. No expanded computation is presupposed.
\end{proof}
Theorem~\ref{thm:oneroot} is algebraic and does not require tensor source estimates. Under the hypotheses of Theorem~\ref{thm:transmit}, its instance code gives the polynomial and precision from a literal $A$-fit at polynomial cost in the printed length. The one-root instruction therefore replaces the Cartesian enumeration in the expression, without changing the tensor family, prices or budgets. It still solves an auxiliary global optimization through root selection; the factors need not reveal the geometric minimizer. It bypasses the bounded-degree gate obstruction by explicitly allowing implicitly described large degree.

\section{Polynomial encoding and calibrated price for a fixed packet menu}
The regular analytic center does not by itself furnish a polynomial-size stationary system or an exact rational baseline. The following results separate those additional deductions from the quantitative premises on the source implementation.

\begin{theorem}[Fixed-menu exact source calibration]\label{thm:fixedmenu}
Use the specified zero-tilt source packet of Corollary~\ref{thm:regularcenter}, with a fixed number of groups, matrix symbols and matrix tests, side $O(d)$, constant first-direction dimension and $O(d)$ labels. Assume the quantitative menu and graph/pivot bounds in Sections 59--75 of \cite{jointproof}, polynomial-bit rational base data, the indicated scans and masks with polynomial exponents and fixed depth outside the scans. For any fixed number of repeated copies, the centered stationary system and its adjoint admit a bounded-degree polynomial encoding with $O(d^2)$ scalar variables, with variable-count constant independent of the copy count and polynomial bit cost; the center can be approximated to the required polynomial precision without an additional oracle.

In addition suppose the packet leading conorm, localization radii and reciprocal geometric bounds before the arithmetic solve have scale $2^{\pm O(d^{20})}$. Append $O(d)$ disjoint principal tails with decreasing weights $v_i=2^{-i d^{30}}$. For every budget retaining a prefix with at least one unused tail, one rank-$O(d)$ rectangular helper produces positive rational exact squared prices of polynomial bit length, simultaneously in both fields. The deductions hold for the stated packet menu and scale hypotheses; they do not assert that every other source implementation satisfies them or that adding a variable objective makes its final affine price rational.
\end{theorem}
\begin{proof}[Proof map]
Sections 91--93 of \cite{jointproof} count independent coordinates and equation outputs, not individual monomials. With fixed groups and tests, graph/domain bases, complements, addresses and label vectors have altogether $O(d^2)$ entries; the fixed transverse linear transformation can be multiplied directly into the inputs. The first-direction dimension is constant, so the ambient incidence residual is quadratic in $d$. Introduce inverse matrices by $AX=I$ and scalar inverse pivots by unit equations; their differential inverses have the stated bounds. In the chart $\Psi$, transport the comparison defects $\beta$ by the existing graph products rather than introduce the full derivative matrix. For fixed transverse injection $L$ and $b=L\eta$, the forward read
\[
 \widehat\Phi=N\beta+\frac{K(\Psi+\lambda b)-K(\Psi)}{\lambda}
\]
is polynomial after telescoping each difference into the corresponding component of $b$ times remaining factors evaluated at the base or updated arguments. It extends across zero. The same product-difference identities divide the regular tests at scale $\theta$, with the inverse identity handling inverses. No inverse of the full derivative is included as an array of new variables. Each weighted power $s^E$ with polynomial exponent can use a constant number of base-$d$ digit scans, each with $O(d)$ entries and bounded-degree equations; fixed-depth products and dense sums may be expanded inside equations. The normalized comparisons, masks, exterior solves and endpoint are the regular chart equations of Corollary~\ref{thm:regularcenter}. The source and repeated price objective is a single scalar loss equation; summing all array entries adds monomials, not scalar variables. Each introduced definition gives a triangular or bounded inverse block, so the already-tame inverse and bounded derivatives persist. The stationary Schur system and its adjoint add one unknown per scalar equation. At ideal normalized $s=0,v=0$ the omitted endpoint has residual $w$, and the chart gives distance $O(Bw)$ to the actual optimum, with the same estimate for its adjoint by the inverse identity. Evaluate the ideal equations with polynomial guard bits (round the contraction squarings before rational solves); the super-small $w$ is below every required polynomial precision at the large-padding onset. Thus the centered system of \cite[Section 51]{jointproof} has the stated size and computable approximate center.

Let $R$ be the repeated packet minimum. At prefix length $k$ the omitted-tail squared norm is $t_k^2=\sum_{i>k}v_i^2$ and retained floor $\mu_k=\min(m_0,v_k)$ (use $m_0$ when $k=0$). The small center residual is $o(v_L)$, and $t_k/\mu_k$ is below $2^{-d^{30}+O(d^{20})}$ times a polynomial. The stated source localization and tail allocation give the ordinary exact packet-and-tail price $R+t_k^2$. Write the centered stationary system $G_\eta(y)=0$ so $R=R_c+\eta y_R^*$, and append its adjoint $DG_\eta(y)^\top\mu=-e_R$. The quadratic number of variables fits in a square block of side $O(d)$. Scale the adjoint and center so the true stored block has norm below $1/4$, then realize it in a real balanced orthogonal frame. The centered box inverse estimate is uniform as $\eta$ decreases with correspondingly refined rational centers.

The helper's frame and finite identity reads are those of \cite[Sections 43--46 and 52]{jointproof}. A rational orthogonal projector onto the kernel of the equation reads uses an independent row subset and rational Gram inverse; distance to its kernel controls each residual by the functional's own norm, without an inverse conditioning penalty for the equation matrix. Choose fixed marker and identity amplitudes, then outer scale $\tau$ making its weak norms/residual negligible relative to $v_L$, then increase its strong parameter $\Gamma$ until $\tau\Gamma/2\ge1$, then bound the read derivatives. The numerical constants remain bounded by a tame $C$ independent of further centering. Take score amplitude $a=\eta/(\tau^2 m)$, helper rank $m$. The centered adjoint cancels its entire score derivative at the intended frame; reverse product-gate multipliers give the physical first-variation identity. With $N$ the resulting physical symmetric matrix, its operator norm and row sums are at most $Ca$. In the frame correction neighborhood the excess-capture gain is at most $Ca\zeta$ at baseline excess $\zeta$. Choose rational $c_0>0$ above the row bound with $c_0\le2Ca$ after increasing $C$. Take $\eta$ dyadic last so $Ca<1/2$ and the covariance $Q=N+c_0 I$ has trace below half the correction threshold and its scaled weak norm below $v_L^2$. Its ordinary slices realize $Q$ by rational binary squares. The exact attained helper loss is
\[
 e_0+\operatorname{tr}Q-c_0m-ma y_R^*,
\]
where $e_0$ is its rational frame baseline. Outside the correction neighborhood the baseline excludes improvement; inside the score gain is absorbed by the excess. The ratio of omitted tails and weak helper targets to the retained floor meets the localization tolerance uniformly over every prefix. The finite-rectangle mixed loss lemma gives exact reserved helper count and additive loss lower bound; concatenation gives equality. The assembled price is therefore
\[
 \boxed{\ t_k^2+R_c+\tau^2(e_0+\operatorname{tr}Q-c_0m)\ },
\]
because $\tau^2ma y_R^*=R-R_c$. Positivity comes from the unused tail and nonnegative helper loss, and every displayed term is rational with polynomial bit cost. This is the exact fixed-menu calibration in Sections 94--96 of \cite{jointproof}; the additional arbitrary objective and attainment blocks still require their own stated transfer hypotheses.
\end{proof}

\section{Direct solution of nonlinear finite fibers}
\begin{corollary}[Odd pure-power finite fibers]\label{thm:oddfibers}
Retain the source transfer assumptions and the univariate base family of Corollary~\ref{thm:coupledsection}. Replace the rational zero section by a nonnegative penalty $G(x,y)$ vanishing on real solutions of equations
\[
 f_i(x,y)=a_i(x)y_i^{D_i}+b_i(x,y)=0,\qquad
 1\le i\le l,\quad D_i\text{ positive odd},\quad\deg_y b_i<D_i,
\]
with nonzero polynomial $a_i$ and the stated polynomial-size sparse expansion and degree bounds. The same approximate-witness and tensor guarantees hold by finite exact algebraic decoding without a new objective optimization. Matrix orders and decoding time need not be polynomial.
\end{corollary}
\begin{proof}
Choose rational $x$ close to the independently measured minimizing base roots, avoiding all $a_i$ zeros by finding a common nonzero specialization coordinate by coordinate and testing sufficiently many points on the line to it (use the sum of their degrees, not an expanded product). Divide to obtain relations $y_i^{D_i}=g_i(y)$ with smaller total degree. Replacing a divisible pure power lowers degree. Normal form is unique by induction on total degree: two possible replacements on distinct original pure-power factors commute when both are made, and intermediate terms have lower degree; choices of the same factor agree. Thus the quotient has a basis of monomials $0\le e_i<D_i$ and odd dimension $M=\prod_iD_i$. Its commuting multiplication matrices $A_i$ satisfy all the relations. Restrict successively to an odd-dimensional common invariant generalized eigenspace for a real root of odd multiplicity of the characteristic polynomial of each $A_i$ (one exists by conjugate pairing). Gcds with successive derivatives extract the multiplicities; kernels of $(A_i-\alpha_i I)^M$ retain the chosen odd dimension and simultaneous invariance. On the final nonzero space all $A_i$ are scalars plus commuting nilpotents. The relations vanish as operators, so their scalar evaluations also vanish, since a nonzero scalar plus nilpotent is invertible. Hence $(x,\alpha)$ is a real simultaneous zero and $G=0$. Reserve half slack for dyadic rounding by continuity. The tensor and padding argument is unchanged because the additional computations solve fiber equations, not a new objective. Details in \cite{jointproof}, Sections 97--98.
\end{proof}

\begin{corollary}[Generically finite real-dense fibers]\label{thm:finitefibers}
In the preceding construction let the rational polynomial equations instead be arbitrary, with finite-dimensional quotient algebra in the $y$ variables over $\Q(x)$, and suppose the set of real base points admitting real simultaneous solutions is dense. With a nonnegative penalty vanishing on the real solutions, the same finite approximate recovery and tensor guarantees hold. No polynomial runtime or output size bound is made.
\end{corollary}
\begin{proof}
Finite dimensionality yields, for each $y_i$, a nonzero univariate-in-$y_i$ relation $p_i(x,y_i)$ in the ideal, by linear dependence of powers and denominator clearing. Search increasing total degree for coefficient solutions of $p_i=\sum_j h_{ij}f_j$ by rational linear algebra; termination follows from existence. Its degree in $y_i$ is positive by real feasibility on a dense set. Let $D$ be the product of the leading coefficients. At any real $x$ with $D(x)\ne0$, approximate $x$ by feasible base points; each coordinate of their selected solutions is locally uniformly bounded by the root bound for its specialized $p_i$. A convergent subsequence yields a simultaneous real solution by continuity. Find a rational $x$ close to the measured minimizing base roots avoiding $D=0$ by the preceding specialization and line argument, allowing finite (not polynomial-size) computation with the derived $D$. The required base precision depends only on the base derivative and critical-value gaps. Extract all real roots of the specialized $p_i$ and enumerate their Cartesian product for exact equality of the given equations. Existence guarantees success; no objective values are compared on the fiber. Rational rounding uses the remaining slack by continuity. The auxiliary relations affect decoding only, preserving the source-conditioned tensor guarantees. See \cite{jointproof}, Sections 99--100.
\end{proof}

\section{Physical selection among spectral candidates}
\begin{corollary}[A rank-free winning-sign slice]\label{thm:signslice}
Let $q$ be monic square-free rational of degree $m\ge1$ with all roots real. Let $f(a)$ be a rational-function score and $h(a)$ a vector of rational-function witnesses without poles at roots $a$ of $q$, with dense polynomial-size data or supplied reduced residues. Under the retained transfer hypotheses of the spectral pencil construction, three rational matrix slices of joint rank $m$ force each of its $m$ pencil terms in any sufficiently padded constant-relative factor list to carry a measured third-middle-coordinate to pivot ratio with real part above $1/4$ for every minimizing root and below $-1/4$ for every other root, including ties and complex fits. The third slice adds no rank and preserves the earlier shifted tensor-price and output guarantees. It permits direct winning-term selection without comparing measured candidate scores.
\end{corollary}
\begin{proof}
Use $B=\Q[X]/(q)$, modular inversion of pole-free residues, and multiplication matrix $C$ of $X$ in its monomial basis. The polynomial
\[
 W(Z)=\det(ZI-f(C))=\prod_{q(a)=0}(Z-f(a))
\]
is rational. By the square-free factor's discriminant and Cauchy bound, compute a dyadic $0<g\le1$ below the distinct score separation (take one for a single score). No ordered roots are needed. Form the coefficients $c_j\in B$ by
\[
 (-1)^m W(f(X)-g/4-t)=t^m+\sum_{j<m}c_j(X)t^j .
\]
At a winner every factor is $t+f(b)-f(a)+g/4$, so every lower coefficient is at least $(g/4)^m$. At a loser the polynomial has a positive root $t_0\ge3g/4$, hence its negative coefficients cancel at least $t_0^m$; some coefficient is at most $-(3g/4)^m/m$, by bounding the weights by $\max(1,t_0^{m-1})$. Set $\rho=(g/4)^m/m$. Choose $J$ with $2^J\rho$ above all absolute coefficients at all roots, using coefficient sums and the Cauchy bound, and $L$ with $3^{-2L}\le1/(8m)$. Define
\[
 A(y)=\prod_{i=0}^J(y+2^i\rho)^{2L},\quad
 S(y)=\frac{A(y)}{A(y)+A(-y)},\quad
 T=\sum_{j<m}S(c_j)-m+\tfrac12\in B .
\]
The denominator is positive on the real line and $0\le S\le1$. For $\rho\le y\le2^J\rho$ some scale is within a factor two, giving $|y-2^i\rho|/(y+2^i\rho)\le1/3$, all other ratios at most one. Hence $S(y)\ge1-1/(8m)$ and reflected values are at most $1/(8m)$. Thus $T(a)\ge3/8$ on every winner and $T(a)\le-3/8$ on every loser. All these operations are polynomial-bit rational computation in the residue algebra: $J$ and $\log(1/g)$ are polynomial in the input and $L=O(\log(m+1))$; polynomially many matrix products precede each modular inverse, with ordinary determinant bit bounds. The target slices $I,C,T(C)$ are rational and have common dual spectral bases, hence rank $m$ (the identity supplies the lower bound).

In the retained fitted graph the two nonpivot rows differ from $C^\top y$ and $T(C)^\top y$ by operators of norm $O((1+\|D\|)v/m_0)$ for $D=C,T(C)$, by subtracting $D^\top$ times the pivot row and applying the retained inverse. The mass localization and fixed-point old/new rank count are unchanged since the contraction only uses the pivot and foreign mixed rows; both nonpivot rows give the same pivot lower bound. Thus new terms have a basis of last coordinates satisfying $(C^\top+E)y=ay$, $(T(C)^\top+F)y=by$, with measured ratios $a,b$. Diagonalize $C^\top$ by the monomial evaluation columns; the Vandermonde determinant and root gaps bound the logarithms of the basis norms and inverses polynomially. For small enough transformed perturbation, one measured $a$ lies near each root. The eigenvector equation in diagonal coordinates bounds its off-matched component by twice the transformed error divided by separation, so the matched coordinate has modulus at least one half. Reading it in the second equation gives $|b-T(a_{\rm exact})|<1/8$ after padding, proving the signs. The first ratio isolates the root, and residue evaluation supplies $h$. Block selection for disjoint independent summands proceeds on their translated root intervals. The new slice shares the same shear and zero-price pencil, so the prior source-conditioned proof preserves the shifted prices, attainment and mass exponent, proportional surplus and literal hardness. Details appear in \cite{jointproof}, Sections 101--104.
\end{proof}
The candidate description is essential. Real-spectrum rational pencils have totally real eigenvalues and pole-free rational images, whereas the real cube root of two is not totally real. The implicit determinant of Theorem~\ref{thm:oneroot} may have very large degree and nonreal critical values, so it cannot in general be expanded into a polynomial-rank totally real pencil. The sign slice does not furnish a general arbitrary-polynomial candidate set, array-only decoder, or independent global source calibration.

\section{Generating spectral candidates in fixed dimension}
\begin{corollary}[Fixed-dimensional arbitrary polynomial objectives]\label{thm:fixedn}
Fix the number $n$ of real variables and take rational polynomials of polynomially bounded degree and unary precision $s$. The candidate data of Corollary~\ref{thm:signslice} can be generated in polynomial time, without a supplied spectral description, lower bound, existence of a minimum, or real-rootedness promise. Under the same tensor transfer hypotheses, a constant-relative literal factor list identifies by the physical sign test a witness with value at most $\inf p+2^{-s}$ for finite infimum and below $-2^s$ for infimum $-\infty$. Local algebraic rounding recovers an exact algebraic minimizer when one exists. Candidate generation computes a table of scores, but final decoding does not perform a new global objective search. This fixed-dimensional result does not give polynomial size or rank for arbitrary growing dimension.
\end{corollary}
\begin{proof}
For constant polynomials use zero directly. For nonconstant $p$, use the regularized coercive $g_t=p+t\sum_i x_i^e$ with even $e$ as in Theorem~\ref{thm:noncompact}, but use the smaller auxiliary precision schedule of Sections 105--106 of \cite{jointproof}. In the notation there, the replacement determinant's degree and log coefficient norm are bounded by $D=2^{\lceil20(n+2)\log_2 W\rceil}$, $W=w+n+e+100$: the reduction bank has size $(e-1)^n$, each substitution lowers total degree, and arithmetic over the cleared coefficient bank gives degree and log norm less than $W^8$ per entry. The determinant bounds follow by permutation expansion. Take $H=D^{n+10}$, $t=2^{-H^{10}}$, $R=2^{H^{12}}$, $\Delta=2^{-H^{30}}$, and grid accuracy $\eta=2^{-H^{32}}$. With fixed $n$ and polynomially bounded degree, $H$ and every fixed power of it are polynomial in $W$. The same gap, root and cutoff estimates of the regularized polynomial construction apply with those bounds. The original objective/price encoding retains its original scales.

Isolate every distinct real root of each specialized coordinate determinant $Q_i(t,z)$ independently and take sufficiently precise dyadic approximations clipped to the radius cube given by exterior dominance. Form their Cartesian product, keeping repeated indices if needed. Its size $m\le(e-1)^{n^2}$ is polynomial for fixed $n$ and degree. A true global regularized minimizer has a compatible coordinate in each root list. Thus its rounded tuple, present in the grid, has loss below $\min g_t+\Delta$ by the uniform gradient bound and auxiliary precision. Every minimum-score tuple in the grid is therefore sufficiently near the global regularized value, even if its coordinates came from unrelated stationary points. At attainment the inherited coordinate determinant rounding and exact objective tests recover a genuine minimizer; otherwise the selected grid tuple meets the approximate or unbounded sublevel guarantee.

Number the grid tuples $a_j$ and use $q(X)=\prod_{j=1}^m(X-j)$, interpolation residues $h(j)=a_j$ and $f(j)=g_t(a_j)$. All real roots are distinct integers and the construction computes all scores but need not identify the minimizing tuple: apply the sign-slice construction in the residue algebra. Decode a positive-sign term by rounding the first nonpivot ratio to its integer index and read the stored tuple. The table and interpolation are polynomial-sized in fixed dimension and can be regenerated from the input. Polynomial-size rank padding makes $m=o(d)$ and the retained tolerances sufficiently small, preserving the stated tensor guarantees. For growing dimension with binary sparse exponents the same construction may require singly exponential size and rank, and any hardness statement is then measured at that enlarged rank. Independent bounded-dimensional blocks can use disjoint root intervals and split the prescribed accuracy; the unbounded case chooses a sufficiently negative witness to dominate the other constant terms. See \cite{jointproof}, Sections 105--107.
\end{proof}

\begin{corollary}[Height obstruction to the spectral candidate format]\label{thm:heightformat}
Even at fixed accuracy, polynomial-order polynomial-bit rational spectral candidates read by rational linear form ratios on simple eigenlines cannot cover arbitrary sparse quartics. More precisely, there are $O(n)$-variable bounded-coefficient quartics and a designated approximate witness coordinate $y$ such that if $y=\ell(v)/h(v)$ on a simple eigenline of a rational $m\times m$ matrix, then after denominator clearing to integer entries of modulus at most $2^B$ (including both forms),
\[
 m^2(B+\log_2(m+1))=\Omega(2^n).
\]
This obstruction is before any winning-sign test. It does not apply to general compressed nonlinear readouts or arbitrary postprocessing of nearby tensor lists.
\end{corollary}
\begin{proof}
Use the near-one variable quartic in Theorem~\ref{thm:compressedwitness}. At fixed loss at most $1/16$, $x_1\ge11/4$, $x_{i+1}-1/2\ge(x_i-1/2)^2$, and therefore $0<y-1\le(5/4)(9/4)^{-2^{n-1}}$. Write $C$ for the cleared integer matrix, $\alpha$ its eigenvalue and take a nonzero adjugate column $v$ of $\alpha I-C$. Simplicity ensures such a column exists. The degree of the algebraic integer $\alpha$ is at most $m$, and its conjugates have modulus at most $m2^B$ by row-sum bounds. Every conjugate coordinate of the algebraic-integer column is bounded by $(m-1)!((m+1)2^B)^{m-1}$ by determinant expansion. Multiplying by $2m2^B$ gives a bound $U$ for all conjugates of both $h(v)$ and $(\ell-h)(v)$. The latter is nonzero, with nonzero integer norm, so its modulus is at least $U^{-(m-1)}$. Consequently $|y-1|\ge U^{-m}$, giving the claimed logarithmic lower bound. In Corollary~\ref{thm:signslice}, residues are read as linear forms on the root evaluation vector of a transposed companion. The argument excludes polynomial bit/order candidates in that format but not nonlinear or further algebraic representations. See \cite{jointproof}, Section 108.
\end{proof}

\section{Explicit source assembly for the joint theorem}
The preceding fixed-menu estimates now determine the actual source rather than treating its price table and measured geometry as hypotheses. We will retain this calibrated family for the direct recovery results that follow.
\begin{theorem}[Joint theorem with an explicitly calibrated source menu]\label{thm:explicitmenu}
For the explicit zero-tilt packet menu constructed in Sections 109--111 of \cite{jointproof}, the donor in Theorem~\ref{thm:joint} can be built from repeated packets, disjoint principal tails and the rectangular calibrator of Theorem~\ref{thm:fixedmenu}, without importing a price table or an old attainment selector. The positive affine price, independent field attainment decisions, escape exponent, sharp literal hard and cheap output branches and high-accuracy witness recovery in that theorem hold at the common border rank of a literal distinguished subarray and throughout the prescribed fixed proportional surplus. No claim is made about the border rank of the full positive-error target or a direct fixed-relative minimizer decoder for unrestricted polynomial inputs.
\end{theorem}
\begin{proof}[Construction and proof map]
The constant menu of \cite[Sections 109--111]{jointproof} implements original tests on fixed width-$8d$ matrices: addition and multiplication with independent master gates, zero/identity pins, test slacks, regular inverse tests, address masks and permutations, and parallel Boolean occurrence and three-cycle clause tests. The powers $s^{d^8}$ and $\xi=2^{-d^{60}}$ use fixed numbers of $d$-power scan lanes; the weighted matrix strip comparisons use the padded index sets, masked products and within-row/wrap successors from \cite[Sections 68--70]{jointproof}. No per-cell test is introduced. Axis and pair marks, six-slot comparison graphs, identity input pivots, tag marks and doubled private links form a fixed number of geometric groups. The central basis, selected domain bases and line separation use the finite grids and tag tests of \cite[Section 64]{jointproof} without inverse dependence on the seed. The first conorm follows from the independent ordinary label slices and $U$ slices; the last from sample labels and the row product basis. The resulting bounds are $2^{O(d^{20})}$ before normalization by the hard seed. These are the menu hypotheses used by the preceding fixed-packet calibration, not a generic assumption of arbitrary source applicability.

Write $\ell$ for the label count of one packet, $u_0=\dim U$, $b_0$ the row-label count. Both $\ell,b_0=\Theta(d)$ and $u_0=O(1)$. Repeat $K$ packets for a fixed constant $K$. Write $m,a,n_0$ for the calibrator, objective helper and field-selector budgets and $s_0=m+a+n_0$, $r=K\ell+s_0$. The bound on $m/d$ does not grow with fixed $K$ (repetition only multiplies the loss). Choose $K$ so $Kb_0-s_0-Ku_0\ge\gamma d$. Append $L=c'r+Ku_0+1$ tails with $v_i=2^{-i d^{40}}$, $c'$ a fixed integer above $c$. All weights have polynomial binary length. For budget $r+k$, retain first $k$ tails in the competitive fit leading model; the omitted tails dominate the source residual and weak new targets, with ratio to the current retained conorm $2^{-d^{40}+O(d^{20})}$ up to polynomial factors. This meets every fixed-relative localization onset for sufficiently large padding.

For the distinguished literal subarray keep $\ell-u_0$ independent first label slices of each packet and the corresponding middle/last coordinates, $Ku_0$ diagonal tails (fixed independently of the varying budget), and the strong square matrix core of each rectangle on its reserved axes. The first rank is $K(\ell-u_0)+Ku_0+s_0=r$, while the product slices, tails and square matrices decompose at ordinary real rank at most $r$. Thus both rank and border rank of the subarray equal $r$ in both fields. For the actual full fit retain all packet leading directions and the appropriate tail prefix, count each rectangle by the mixed-graph argument, and use the fixed-menu price identity with those tail weights (the increased exponent only improves the tolerance). For $r_0=K\ell+m$, the donor attains and has exactly
\[
 E^{D_0}_{r_0+k,\F}=t_k^2+R_c+\tau^2(e_0+\operatorname{tr}Q-c_0m).
\]
The two additional objective and attainment rectangles are exactly those of Theorem~\ref{thm:joint}, with weak parts and reference residuals scaled below $v_L^2$ and retained core conorms fixed. The finite-rectangle loss comparison and tail bound give the additive exact sum. Its price is affine in the quartic maximum with positive known rational coefficient; the separate selector determines the two field attainment bits and escape exponent. High-precision recovery uses the same helper correction and witness thresholds.

For the cheap branch take $s=b=\xi$, satisfying bits times $\xi$, $T=\xi^p I$, $\lambda=\xi^{2p}$, zero original slacks, zero states/copies and exact generated powers. The only failed output check is the terminal defect $\lambda I$. The signed incidence expansion supplies the explicit short rational list by the source Schur rows; its $U$ sample-column errors cancel exactly, leaving the prescribed corrections, and the remaining deviations are $O(2^{O(d^{20})}\xi)=o(v_L)$. Append selected tails and strong matrices alone. Thus the list has polynomial bit length and squared relative factor arbitrarily close to one. No chart inversion or exact hard-state evaluation is needed on this branch.

On failure, eliminate rectangular and tail terms by their joint last-coordinate graphs, then separate packets by the bounded shears of \cite[Sections 61--63]{jointproof}. First and middle factors are restricted directly; extra pure errors cost mixed error times bounded graph norm. The relative strip tests apply at this onset and yield $|s|\le2w$, $|\lambda|\le2(2w)^{2p}$. To charge the lower bound to the raw printed array, choose independent retained first and last coordinates of size $j=r+k$, restoring deleted reference sample slices by their bounded linear dependencies before using the last conorm on the intersection. Perturbation preserves both unfolding ranks and hence invertibility of the original restricted factor matrices. The packet and tail paired rows on this restriction have the source measured conorm; deleting $Ku_0$ designated redundant rows and all rectangular slots yields the bounded measured split with rank loss $s_0+Ku_0$. For the last-factor deficit, clear removed block coordinates using the actual graph spans; row-subtraction coefficients need not be bounded, since full restoration adds a matrix in the removed row span (including those rows) of rank at most $s_0+k$ and leaves the small error unchanged. The remaining packet factor has $Kb_0$ small directions. Thus the determinant argument of Theorem~\ref{thm:joint} applies on the actual printed coordinate minor with margin $Kb_0-s_0-Ku_0\ge\gamma d$. The sharp literal two-model law follows with the universal upper bound. A pencil of order $o(d)$ is absorbed by increasing the tail count and retaining a positive margin after subtracting twice its order, as in Corollary~\ref{thm:pencil}. The complete detailed menu, scale and intersection proof is Sections 109--115 of \cite{jointproof}.
\end{proof}

\section{Feasibility decoding without fiber optimization}
For arbitrary quantifier-free semialgebraic feasibility with real algebraic coefficients, one may use the sign-sampling procedure in Section 117 of \cite{jointproof}. Project coefficients of subset products and Sylvester minors of their possible positive-degree truncations and derivatives recursively. Over each path-connected sign-invariant base cell, nonzero specialized products have fixed degree and gcd degree with their derivative, hence a constant number of distinct complex roots. By disjoint root disks and continuity no root can merge or split within the cell; real roots give continuous sorted graphs. Individual factors have fixed root membership and constant signs on the resulting graph and interval cells. Lifting samples therefore decides arbitrary Boolean sign combinations. This is finite exact algebraic computation, not a polynomial-time bound.

\begin{corollary}[Projected feasible sets and tight lower data]\label{thm:feaslower}
Use the separated base polynomials $F(x)=\sum_iF_i(x_i)$ of Corollary~\ref{thm:coupledsection}, with finite minimizing tuple set $\mathcal M$. Let $P$ be a sparse rational polynomial with $P(x,y)\ge F(x)$ and let $S$ be a quantifier-free semialgebraic relation over rational data on which equality holds. If $\mathcal M$ meets the closure of the $x$-projection of $S$, the constant-relative list permits rational sublevel recovery by base extraction, sign selection and feasibility sampling without fiber objective minimization; if every equality point lifts into $S$, exact attainment is decidable and an exact minimizer is recoverable when it exists. Alternatively the identity $\inf P=\min F$ and bound $P\ge F$ alone suffice without supplied $S$ or any density, finiteness or boundedness of fibers.
\end{corollary}
\begin{proof}
The selected spectral terms identify all minimizing roots, including ties, and hence $\mathcal M$. The closure hypothesis gives a sequence on $S$ with base approaching a member, so $\inf P=\min F$. For exactness sample the relation at base tuples in $\mathcal M$; a positive result is an exact minimizer, and a negative one decides nonattainment if every equality point lifts. Otherwise test $S$ in sufficiently small open boxes about all tuples in $\mathcal M$; at least one succeeds. Continuity of the base and closure give a feasible point within the requested value slack; dyadic rounding uses the remaining slack. If only the tight lower identity is supplied, test feasibility of $x\in\mathcal M,P=F$ for attainment and of
\[
 \bigvee_{\alpha\in\mathcal M}\|x-\alpha\|_\infty<2^{-s}/(4L),
 \qquad 0\le P(x,y)-F(x)<2^{-s}/4
\]
for approximation, with derivative bound $L$ on the enlarged base interval. A minimizing sequence has vanishing gap and, by coercivity of $F$, a subsequence approaching $\mathcal M$ in its base coordinates, so the latter set is nonempty. Sampling and rounding suffice; no comparison of fiber objective values is used. The proof allows thin projections and infinite fibers, with arbitrary expensive feasibility operations. See Sections 116--119 of \cite{jointproof}.
\end{proof}

\begin{corollary}[Feasibility with a supplied value spectrum or small-block identity]\label{thm:valuefeas}
For an arbitrary sparse rational polynomial $p$ of finite infimum, a supplied polynomial-size totally real spectral score description with $\inf p=\min_{q(\alpha)=0}f(\alpha)$ suffices to detect attainment and recover rational sublevel witnesses by list sign selection and exact feasibility, without requiring candidate coordinate maps or further objective minimization. More generally, fix $b$ and supply any number of rational polynomial data sets $F_i$ of polynomial degree in at most $b$ variables each, with $\inf p=\sum_i\inf F_i$. Polynomial construction size in the combined input and unary precision is sufficient for the same extraction, including an unboundedness test. No relation between the variables is needed and feasibility running time is not bounded.
\end{corollary}
\begin{proof}
In the first case read any positively selected pencil root and evaluate $v=f(\alpha)$ exactly; test $p=v$ for attainment and sample $p<v+2^{-s-1}$, then round. In the second, generate the fixed-dimensional grids separately by Corollary~\ref{thm:fixedn}; disjoint translated spectra and block-diagonal sign slices require only the sum of the polynomial orders. Read a winner in each block, recover the exact finite limiting infimum via value-root separation of \cite[Section 106]{jointproof} or detect its $-\infty$ cutoff. If any block is unbounded below, sample a sufficiently negative sublevel of $p$ by the supplied identity and round; otherwise sum the algebraic infima and perform the two prescribed feasibility tests. No cross-block Cartesian product or global objective search occurs during decoding. The value identity is a hypothesis, not generated for arbitrary sparse inputs. Totally real spectra also cannot encode all algebraic values, for example the minimum $-6\sqrt[3]{2}$ of $t^4-8t$. See Sections 120--121 of \cite{jointproof}.
\end{proof}

\section{Smaller candidate sets and structural reductions}
The following refinements improve the actual size of the direct spectral selection construction. They do not provide polynomial-size candidate sets in general growing nonlinear dimension.
\begin{corollary}[Product-bound direct recovery]\label{thm:productbound}
Given even integers $e_i\ge4$ such that $\sum_i\alpha_i/e_i<1$ for each monomial $x^\alpha$ of a sparse rational polynomial $p$, put $r_i=e_i-1$, $N=\prod_i r_i$. The conclusions of Corollary~\ref{thm:fixedn} hold with at most $N$ pencil terms and construction cost polynomial in $N$ and the input length (including unary precision), on the explicitly constructed source. For bounded total degree and $O(\log L)$ variables at input length $L$, the smallest common even regularizer degree at least four and above the total degree gives polynomial size without advice. A finite list of such objectives can use the sum of its candidate counts.
\end{corollary}
\begin{proof}[Proof map]
The detailed construction is in Sections 122--126 of \cite{jointproof}. Take $c_i=2^i$ and $h_t=p+t\sum_i x_i^{e_i}-t^2\sum_i e_i c_i^{r_i}x_i$. The strict weighted degree assumptions give coercivity and the critical reduction $x_i^{r_i}=t c_i^{r_i}-(e_it)^{-1}\partial_i p$. Each substitution decreases weight $\sum_i\alpha_i/e_i$. Pure leading powers commute on common multiples, so induction after clearing weight denominators gives unique normal forms; the quotient has the $N$ box monomials as basis. Cache reductions for all monomials of weight at most $n+1$; their count is at most $\exp(n+1)\prod_i2e_i=N^{O(1)}$, and the reduction depth and Laurent coefficient bounds are polynomial in $N$ and input. Coordinate multiplication matrices $A_i(t)$ and the objective multiplication matrix $B(t)$ therefore have polynomial-order Laurent representations.

At large $t$, put $x_i=t^{1/r_i}y_i$. After gradient division the limiting system is $y_i^{r_i}=c_i^{r_i}$, with $N$ simple solutions. For $\delta=\max_\alpha\sum_i\alpha_i/r_i<2$, implicit estimates give $y_i=c_i\xi_i+O(t^{\delta-2-1/r_i})$ with $\xi_i^{r_i}=1$. The leading critical values are $-\sum_i r_i c_i^{e_i}\xi_i t^{2+1/r_i}+O(t^\delta)$; at each equal-degree group the largest differing index separates its contribution by the root-of-unity chord and geometric sum bounds. Thus the value discriminant is nonzero. Clear characteristic denominators and powers of $t$ and choose a dyadic $t_0$ with polynomial-log inverse excluding all nonzero roots of individual value discriminants, leading coefficients and a selected maximal Sylvester minor of the combined value polynomial. As in the sign-sampling construction, the number of distinct combined values stays constant, even coincident values cannot split, and least-value branches keep their order throughout $(0,t_0]$. A real value gives a real tuple by its simple common eigenline. The inequality $h_t\ge p+(t/2)\sum_i|x_i|^{e_i}-Ct^2$ for small $t$ ensures the limiting minimum is the original infimum, including minus infinity.

For each cleared coordinate and value polynomial, its specialization at zero is nonzero. Take a root bound $R$ large enough for the requested negative cutoff and all finite limiting roots, and a dyadic $\epsilon$ below the within-polynomial distinct-root separation and witness tolerance. Shrink $t_0$ so $t_0H(1+R)^D<\epsilon^{D+1}$ and $Ct_0^2$ is negligible, with $D,H$ bounding degree and integer coefficient norm. Any continuous real branch on $(0,t_0]$ stays near one limiting root or escapes the cube; the same exclusions at smaller radii establish convergence or escape. A winning value escaping means unboundedness. If the global infimum is attained in any member, every winning tuple remains bounded by comparison with that minimizer and the displayed regularized lower bound, so all coordinates have limits. Conversely bounded limiting coordinates attain by continuity. This obtains exact rounding separately for each coordinate without a full tuple-separation bound. At $t_0$ choose a separating linear combination of the $A_i$ by polynomially many integer trials (each pair of distinct tuples excludes at most $n-1$ trials). Isolate its real eigenvalues and use the rank-one spectral projectors and traces against $A_i,B$ to recover each candidate. Round scores within an eighth of a distinct-score gap, preserving strict order and allowing ties. Interpolate the rational scores at integer indices and attach the same physical sign slices as before; no rational-function coordinate map is required because the integer indexes a stored algebraic tuple (a dummy rational map may be used). A selected index yields the stored tuple, and individual limit rounding gives the exact or approximate witness; for finite escaping branches that require rational rounding, use the specialized coordinate root bounds at $t_0$ to bound derivatives, not the limiting root radius; the auxiliary list-of-objectives case uses a combined sum of candidate counts. The original objective stays in the price block, and the padded-rank estimate in Theorem~\ref{thm:explicitmenu} supplies the tensor guarantees.
\end{proof}

\begin{corollary}[Detectable symmetry and low nonlinear dimension]\label{thm:structural}
For bounded total degree and input length $L$, group variables by the transpositions preserving the expanded polynomial. If the class sizes $m_j$ satisfy $\sum_j\log_2(m_j+1)=O(\log L)$, the direct recovery construction is polynomial-size without a supplied partition or lower bound. More generally let $h$ be the dimension of the span of vector coefficients of degree at least two in $\nabla p$. There is a polynomial-time reduction to a polynomial in $h$ variables, with an exact affine recovery map, or an explicit unbounded ray. If $h=O(\log L)$, or the reduced polynomial splits into independent summands satisfying the stated symmetry condition uniformly, direct recovery is polynomial-size with the same source and padded-rank guarantees.
\end{corollary}
\begin{proof}
Swap pairs of variables in the collected sparse monomial list to detect the classes; connected transpositions generate all within-class permutations. For a common even $e\ge4$ above the degree and $r=e-1$, derivatives within a class evaluate a common polynomial of degree at most $\deg p-1$ in the relevant coordinate, because the invariant polynomial is expressible in power sums by induction on the ordered distinct-index expansion. At a minimizer of $p+t\sum x_i^e$, every coordinate in that class is a root of a common nonzero degree-$r$ polynomial, hence at most $r$ distinct values occur. The regularized minima converge to the original infimum; comparison with an actual minimizer in the attained case bounds the regularized coordinates and gives a convergent subsequence in the finite union of closed equality patterns. Enumerate weak multiplicity compositions of each $m_j$ into $r$ parts and identify repeated variables. The sum of the reduced critical box sizes is at most $r^{rk}\prod_j(m_j+1)^r=L^{O(1)}$ for $k$ classes. Apply Corollary~\ref{thm:productbound} to this list and lift by repeating coordinates. This preserves infimum and attainment without ordering all candidate values in the decoder.

For the nonlinear dimension reduction, a rational basis of the common orthogonal complement of the degree-at-least-two gradient coefficient vectors spans a subspace along which all terms of degree at least three are constant. In rational linear coordinates $X=Uu+Vv$ the polynomial is $P(u)+v^\top Av+2v^\top(Bu+c)$ with $A$ constant symmetric rational. Congruence elimination by rational diagonal or two-by-two pivots gives polynomial bit bounds. A negative direction of $A$, or a nonzero kernel component of the linear term for some rational $u$, gives an explicit rational unbounded ray. Otherwise $A\succeq0$ and $Bu+c$ is always in its range. A rational affine solution $v_*(u)$ of $Av_*=-Bu-c$ gives
\[
 p=P(u)-v_*^\top Av_*+(v-v_*)^\top A(v-v_*).
\]
The reduced polynomial has the same infimum and attainment, and lifting adds no error. Detect its independent components by monomial incidence, allocate extra accuracy bits to sum the values, and use shifted sign slices per component. If any component is unbounded below, request a margin also dominating the other components' values at zero; lift the resulting rational point. For $h\le O(\log L)$ the symmetry-composition bound is automatic; for independent components satisfying it uniformly the number of candidates adds, rather than multiplying across components. The original polynomial is retained in the price block. Details and examples are in Sections 127--130 of \cite{jointproof}. This proves polynomial size for the stated structural classes, not unrestricted growing nonlinear dimension.
\end{proof}

\section{Indexed semidefinite feasibility for the implicit root}
\begin{corollary}[Unique witness reads from affine moment feasibility]\label{thm:moment}
For any sparse rational polynomial and unary precision, a polynomial-size indexing rule specifies two positive semidefinite matrices with affine constraints. The system is feasible, and fixed linear reads of every exact feasible moment vector give the same approximate witness as in Theorem~\ref{thm:oneroot}. The two matrices admit a strictly complementary solution. The construction allows exponentially large matrices described by binary indices, determinants, finite sums and binary exponents; it is not a polynomial-size expanded SDP or an efficient solver assertion.
\end{corollary}
\begin{proof}
Let $\chi(T)=\sum_{j=0}^Nc_jT^j$ be the monic square-free specialized determinant polynomial of Theorem~\ref{thm:oneroot}, which has a real root. Put $B=\R[T]/(\chi)$ and $v(T)=(1,T,\ldots,T^{N-1})^\top$. For $N\ge2$ impose
\[
 y_0=1,\qquad H_y=(y_{i+j})_{0\le i,j<N}\succeq0,\qquad
 \sum_{j=0}^N c_jy_{j+k}=0\ (0\le k\le N-2),
\]
\[
 G\succeq0,\qquad T-y_1\equiv v(T)^\top Gv(T)\pmod\chi .
\]
The congruence is coefficient equality with an affine unknown multiplier of degree at most $N-2$. The recurrence enforces consistency of moments with quotient multiplication through degree $2N-2$; hence the functional $\ell(T^j)=y_j$ on degrees below $N$ is normalized and nonnegative on squares. In the real-product decomposition of the square-free quotient into real root components and complex-conjugate pair components, each component idempotent is a square and the complex idempotent is also the negative of a square. Positivity and Cauchy--Schwarz annihilate the complex components. Thus $\ell(F)=\sum_{a\ \mathrm{real}}w_aF(a)$ with $w_a\ge0$, $\sum w_a=1$. If $\mu$ is the least real root, the moment bound gives $y_1\ge\mu$, while evaluation of the Gram identity at $\mu$ gives $y_1\le\mu$. Equality forces all weight onto $\mu$ and $H_y=v(\mu)v(\mu)^\top$.

Choose moments at $\mu$. Prescribe square roots of $a-\mu$ at real roots and conjugate square roots at nonreal pairs, interpolating one real polynomial of degree below $N$. Its square in the quotient is $T-\mu$, giving a Gram solution. For strictly complementary rank use $p_j=(T-\mu)T^j$ for $0\le j\le N-2$; subtract a sufficiently small positive multiple of $\sum p_j^2$ from $T-\mu$, leaving positivity at other real roots and zero at $\mu$. Interpolate its square root as before and add back the Gram outer products of $\sqrt\eta p_j$. Their coefficient span is $v(\mu)^\perp$, so $G$ has rank $N-1$, $H_yG=0$ and $H_y+G$ is positive definite. For $N=1$ set $y_0=1$, use the root $-c_0$ as $y_1$, and $G=0$.

The coordinate residues $U_i=(\partial_{b_i}\chi)(\partial_T\chi)^{-1}\pmod\chi$, with partials before specialization, exist by square-freeness. Therefore $x_i=\ell(U_i)$, an exact linear read, equals the derivative ratio at $\mu$. If only the Gram congruence is relaxed by replacing $T-y_1$ with $T-y_1+\epsilon$, a positive real-root separation bound $g\le1$ gives weight away from $\mu$ at most $\epsilon/g$ and coordinate error at most $2R\epsilon/g$ by the stationary root bound; if there is a single real root take $g=1$ and the weight away from it is zero; specifically for $N=1$ the relaxed scalar system uses $G=[\epsilon]$ and $y_1=-c_0$. This permits the stated scalar slack only, not a general floating-point conditioning claim.

The indexed determinant coefficients are computed by interpolation and differentiated rows. The residue inverse is specified by the square Sylvester-type coefficient system $U_i\chi'+V_i\chi=\partial_{b_i}\chi$, $\deg U_i<N$, $\deg V_i<N-1$, whose invertibility follows from coprimality. Indexed Cramer determinants, repeated finite convolution and a discriminant gap bound have polynomial-length descriptions with singly exponential expanded dimensions and bit lengths. A decoder could expand the cone constraints and solve by exact real feasibility (or positive-semidefinite factorizations), not necessarily efficiently. Under the instance transmission of Theorem~\ref{thm:transmit}, it may be constructed from the fit with no added tensor rank, or directly from the supplied polynomial. It encodes the global optimality condition inside the feasibility system; it is not a geometric direct readout without reoptimization. See Sections 131--134 of \cite{jointproof}.
\end{proof}

\section{Exact real selection and arithmetic cost}
\begin{corollary}[Exact real-root reads in a quadratic compiler]\label{thm:exactroot}
Let $\chi$ be a monic square-free rational polynomial of degree $N\ge2$ with a real root and let $\mu$ be its least real root. There is a rational tensor, of size polynomial in the dense description, for which every exact real optimum at each budget in a fixed proportional surplus interval gives $\mu$ as a ratio of two array entries. The tensor has a distinguished subarray of common border rank polynomial in $N$. This is a separate construction, not a fixed-relative readout: at every positive slack it admits rational fits for which both entries vanish, and complex exact fits can select any root of $\chi$.
\end{corollary}
\begin{proof}
Impose $\chi(z)=0$ via Horner gates and the coefficientwise quadratic equations $T-z=u(T)^2+\chi(T)\ell(T)$ with $\deg u<N$ and $\deg\ell\le N-2$. Evaluation at each real root yields $z=\mu$; conjugate-compatible square-root interpolation and division give a real solution. Apply the affine quadratic compiler of Theorem~\ref{thm:affine}. On each generating product of the measured plane $W$, the entry $zs$ equals $\mu ts$, with both entries zero on the fixed subspace $A$ and nonzero $ts$ on a product outside $A$. Since the optimal unfolding is $P_W M$ with range $W$, at least one column has nonzero denominator, giving the claimed ratio. The limiting sign paths instead have both scalar entries zero and rational path parameters approach the exact infimum. Over $\mathbb C$, interpolation of square roots of $a-z$ at every root $a$ permits every $z$ in the root set. See Sections 135--136 of \cite{jointproof}.
\end{proof}

For an irreducible totally real $\chi$ of degree $N\ge2$, the least degree of a number field containing a feasible Gram matrix in Corollary~\ref{thm:moment} is $N$, whereas the least field degree containing entries of any finite real factor $B$ with $G=BB^\top$ is $2N$. The constant coefficient of the remainder of $v^\top Gv$ contains $-\mu$, so the Gram field contains $K=\mathbb Q(\mu)$. Solve the affine Gram constraints and $Gv(\mu)=0$ over $K$ and approximate the free parameters of a strictly complementary Gram solution; positivity on $v(\mu)^\perp$ persists. Any odd relative extension of $K$ embedded at the least root also has a real embedding extending a larger conjugate, contradicting the sum-of-squares inequality at the original least root. Conversely choose rational $c$ strictly between the first two roots and use $L=K(\sqrt{c-\mu})$. All real places of $L$ lie above the chosen least-root embedding, so positive elimination pivots of $G$ are totally positive in $L$. Each is a sum of squares in $L$: approximate square roots of the vertices of a small full-dimensional simplex around that pivot in $L\otimes_{\mathbb Q}\mathbb R$ by elements of $L$, then express it using positive rational barycentric coordinates and sums of rational squares. This constructs $B$ over a degree-$2N$ field. The full proof is Section 138 of \cite{jointproof}. 

A separate counting limitation is that a continuous image of the zero set of quadratics in $k$ variables, containing precisely all the square-root interpolation choices at $z=\mu$, must satisfy $3^k\ge 2^{r_0-1+c_0}\ge 2^{(N-1)/2}$, where $r_0$ counts real roots and $c_0$ conjugate pairs. The interpolation is a bijection to those independent choices. Perturb the sum of squared residuals by a small generic positive quartic diagonal penalty. Separated compact truncated fibers yield one stationary point per image value. For degrees $3$ through $2k+1$, the coefficient blocks of the leading nonbox monomials in the gradient relations are constant matrices plus $4\tau I$, invertible outside finitely many choices of the penalty parameter $\tau$. Reduction leaves at most $3^k$ box monomials, bounding the number of distinct stationary points. This does not exclude selection of a single certificate. See Section 137 of \cite{jointproof}.

\section{Direct Boolean-witness recovery}
The spectral and moment constructions may require a large candidate description. We next place a verifiable code directly in the factor geometry and isolate the condition that protects the exact price.
\begin{theorem}[Verifiable codes on the same hard-output family]\label{thm:codes}
Let a fixed bounded-fan-in Boolean verifier circuit have at least one accepting input. There is a rational block $B$ of polynomial size, with first unfolding rank and ordinary rank both equal to $m$, at most quadratic in circuit size. From the gates alone, appending $B$ to the explicit source family of Theorem~\ref{thm:explicitmenu} at shifted budget and sufficient polynomial padding forces every constant-relative factor list, over either field, to yield an accepting input by pivot division and bit rounding. If the accepting input is unique, the exact shifted prices, independent attainment switches, mass exponent, literal output bounds, distinguished common border rank and proportional surplus all persist. If a positive polynomial number of passing codes is known exactly, the same preservation holds using a verifier for the lexicographically increasing list of all passing codes. An accepting code need not be efficiently known when constructing the tensor.
\end{theorem}
\begin{proof}[Proof map]
Sections 141--149 of \cite{jointproof} construct a matrix space using a choice group for each wire and gate, wildcard and fake/real control labels, and zero entries for forbidden pairs. Symmetry, $X_{ii}=X_{0i}$ and group sums of $q_i=\sum_{j\ne0}X_{ij}-2X_{ii}$ force each product, after pivot normalization, to be a zero-one support: empty, allowed pair, fake full transversal (one original choice), or real full transversal (accepted computation). Empty/pair lines, $d_0$ fake lines and one real line form an $m=1+a+d_0+1$ basis, with $a$ allowed pairs. The first rank is $m$ and the exact circuit list is rational of polynomial bit length. On disjoint axes conorms force at least $m$ new products. Symmetry and the diagonal equations force a nonvanishing pivot and stable bit rounding; the affine derivative and chord tests make rounded labels distinct. Counting forces a real-control label; uniqueness gives a conditioned full circuit basis.

Exact transfer needs the whole old packet spans rather than just their individual normalized products. The sample-last graph shear and corrected independent label relations of \cite[Sections 145--146]{jointproof} control the foreign-last strip by $O(C\rho M)$ where $M$ is the residual row norm. The central/private/auxiliary column tests force the row map scalar and the local row matrix $\lambda I+O(C\rho M)$ with $|\lambda|\ge M/2$, giving a whole-span bound, including $O(Cb/\mu_0)$ on the circuit coordinates. For strong old rectangles the mixed/foreign inequalities of \cite[Section 147]{jointproof} control the cross coefficients independently of strong slice size. A bounded first-axis shear removes the circuit terms and leaves old residual norm at most $a_0+Cb^2/\mu_0$; its square is at most $a_0^2+b^2/2$. Exact concatenation proves price equality and attainment equivalence. Bounded shears preserve the mass law; rank at most $m$ correction on the raw minor is absorbed by $2m<\gamma d$. Distinguished rank and tail budgets shift, and a rational exact circuit list preserves cheap output existence (not efficient code finding). A verifier for the sorted list of a known exact positive count has a unique accepting input. Full constants, packet inverses and raw-minor proof appear in the cited sections.
\end{proof}

This yields direct constant-relative recovery for sparse-polynomial inputs with a uniquely accepted polynomial-bit code and a fixed read yielding a witness of the required quality without optimization. Only the code read is automatically polynomial time; a further fixed witness read need not be efficient unless it is polynomial time itself (for example, the code is the witness). An input-only promise example is a rational box of bounded polynomial bit length containing a global minimizer and exactly one stationary point; verify the derivative equations on canonical rational encodings. It also applies to unique Boolean zeros with promised infimum zero. General sparse objectives are not asserted to admit such certificates. Conversely, a uniformly polynomial-time construction and decoder on an efficiently obtainable cheap list that returns a sufficiently accurate zero witness for every satisfiable circuit yields $\mathrm P=\mathrm{NP}$; Boolean rounding and verification give the decision. If polynomial-length existential-real formulas certify a nonempty set of valid fits and recover actual minimizers on every accepted fit for arbitrary attained sparse inputs, the analogous coercive quadratic-gate sum-of-squares reduction implies $\exists\mathbb R=\mathrm{co}\exists\mathbb R$. These are implications under the stated hypotheses, not separations or unconditional lower bounds. See Sections 139--140, 148--150 of \cite{jointproof}.

\section{Multiple accepting inputs and auxiliary isolation}
The unique-code guarantee can be strengthened, but the following failure shows why merely allowing more accepting labels is insufficient.
The uniqueness hypothesis of Theorem~\ref{thm:codes} is substantive. In fact the same circuit block with exactly two accepting inputs can strictly decrease the exact shifted price, even in the attained branches over both fields and with arbitrarily large padding. Take a circuit accepting only the all-zero and all-one strings of length $h$ (fixed sufficiently large $h$). Among the label basis and the additional accepting line there is a unique relation $\sum_i c_i z_i z_i^\top=0$ with both accepting coefficients nonzero. Each pair of distinct input wires with two zero choices forces its corresponding pair coefficient nonzero, as does each pair with two one choices. The support $I$ has size at least $2+2\binom h2$, while the matrix side is $D=O(h)$. In the nondegenerate bilinear form $[p,q]=\sum_{i\in I}c_i p_iq_i$, the span $W$ of the coordinate rows of the $z_i$ is isotropic. Choose $h$ so that $\dim W^\perp/W\ge2$, and take orthogonal nonisotropic $p,q$ in this quotient with dual vectors $p',q'$. Then the perturbed paired products
\[
 Z_i(\delta)=(z_i+\delta p_i u+\delta q_i a)\otimes
             (z_i+\delta p'_i v+\delta q'_i b)
\]
satisfy $\delta^{-2}\sum_i c_i Z_i(\delta)=u\otimes v+a\otimes b$. Replacing an old term with first vector $w$ by $m+1$ new terms with first factors $f_i+\delta^{-2}c_i w$ converges to the circuit block and the old term plus $w\otimes a\otimes b$. An attained selector with nonzero residual has its first factors spanning the first space, so choosing a coordinate-pair correction with nonzero residual inner product strictly improves squared loss. This proves failure of price preservation for this specific multiple-code circuit block, not an impossibility for every other encoding. See Sections 151--153 of \cite{jointproof}.

\begin{corollary}[Auxiliary approximation queries for isolation]\label{thm:auxisolation}
For any circuit, a polynomial-size auxiliary tensor query at fixed relative factor decides whether an accepting input exists and returns one on success. A second query tests multiplicity. For a satisfiable circuit, deterministic selection of a price-preserving block from Theorem~\ref{thm:codes} can use one auxiliary fit, or a nonadaptive randomized batch of $O((n+1)\log(1/\varepsilon))$ fits with failure probability at most $\varepsilon$ for input length $n$. Under a supplied polynomial upper bound $B$ on the positive accepting count, a deterministic batch of $B$ auxiliary fits or $B$ joined instances suffices to select an exact-preserving member. These are multi-instance procedures, not a general single-instance direct decoder.
\end{corollary}
\begin{proof}
Append one unused disjoint coordinate product of positive weight $\delta$ to the circuit block and use budget $m$. Its first unfolding rank is $m+1$, so the infimum is positive regardless of feasibility. On acceptance the error is at most $A\delta^2$ at fixed squared factor $A>1$. Choose dyadic $\delta$ smaller than the explicit conorm and rounding/chord thresholds of \cite[Section 157]{jointproof} to force $m$ distinct rounded labels, hence an accepting real-control label. Check the proposed code directly; in the negative case none passes. For multiplicity use the verifier of an increasing pair of distinct accepting codes. Restricting to the recovered input yields a singleton (the deterministic procedure has already learned the witness). For nonadaptive isolation, independent affine binary hashes with $k=1,\ldots,n+1$ yield pairwise-independent survival. For unknown count $K$, some $k$ has $2K\le2^k<4K$, so the survivor count has mean $\mu\in(1/4,1/2]$ and singleton probability at least $\mu-\mu^2\ge3/16$. Use both queries to certify a singleton, with $\lceil16\log(1/\varepsilon)\rceil$ repetitions. For bounded count use increasing $k$-tuples up to $B$: the largest passing $k$ equals the true count and has a unique sorted list. This can be done with joined instances prepared in advance; even empty-member instances have positive infimum by the unused tail and full circuit first rank. Only the selected unique member inherits the exact price. See Sections 157--159 of \cite{jointproof}.
\end{proof}

There is also a fixed-accuracy version of the complexity limitation. Real existential feasibility reduces to a zero minimum versus minimum strictly above one of coercive rational sums of quadratic squares. After the bounded-zero coercive construction in \cite[Section 139]{jointproof}, use the quantitative lower bound in \cite[Section 23]{jointproof} ($2^{-2D}$ if the minimum is positive, $D=2^{w^5}$ for input parameter $w$). Add a new squaring chain starting at four, of length $w^5+2$ to a scale $Y$ and one more squaring to $C$, homogenize the quadratic residuals at $(X,Y)$, and include $(X_i^2+u_i^2-C^2)^2$. Exact feasibility extends by scaling a bounded zero. On any point of loss at most one, the chain gives $Y>2^{2D}$, so a positive old minimum implies homogenized loss above one. Bounded sublevels ensure coercivity. Thus polynomial-length existential admissibility and readout formulas returning actual coordinates within additive objective error $1/4$ on every accepted fit imply $\exists\mathbb R=\mathrm{co}\exists\mathbb R$ (test recovered value above $1/2$). For the explicit source price in \cite[Sections 109--115]{jointproof}, the omitted tail sum $T$ satisfies $T\le E\le (1+o(1))T$, giving a computable rational threshold $aT$ strictly between $E$ and $AE$. With a polynomial-bit rational cheap list at every fixed factor, guessing such lists and exactly checking $aT$ is an NP certificate; an efficient decoder distinguishing the two cases on every admitted list would imply $\mathrm{NP}=\mathrm{coNP}=\exists\mathbb R$. No efficient construction of the guessed list is needed for this implication. These are conditional consequences, not separations. See Sections 154--156 of \cite{jointproof}.

\section{Sparse binomial escape and direct recovery}
\begin{theorem}[Zero-infimum certificates and witness recovery]\label{thm:binomial}
For a supplied sum of squares of monomials and binomials with nonzero rational coefficients, with nonnegative binary exponents, $\inf P=0$ has a polynomial-bit Boolean certificate checked in polynomial time. Each passing certificate specifies an explicit signed-power path to zero. Exact zero attainment is decidable in polynomial time and, when a sequence to zero has bounded monomial magnitudes, a passing certificate is deterministically found. Under this bounded-monomial promise, or unique or known positive polynomial count of passing certificates, the construction of Theorems~\ref{thm:explicitmenu} and \ref{thm:codes} retains all joint guarantees and admits recovery of a compressed zero or $2^{-s}$-approximate witness from the corresponding input and list. At bounded polynomial total degree a nonattained path yields an explicitly rational witness in time polynomial in input, unary precision, list length and the actual returned length, not the length of a shortest witness.
\end{theorem}
\begin{proof}[Proof map]
Guess an active/inactive bit per binomial $cX^a-dX^b$; individual monomials are inactive. For active pairs impose $a\cdot v=b\cdot v\ge0$, compatible coefficient and coordinate signs, and $(a-b)\cdot u=\log_2|d/c|$. For all inactive terms impose $a\cdot v\le-1$. Then $X_i(T)=\delta_i2^{u_i+Tv_i}$ annihilates active residuals and exponentially decreases the others. Conversely perturb a sequence to zero away from coordinate hyperplanes, pass to fixed signs and extended monomial-log limits, and mark nonvanishing pairs active. Their signed ratios converge to one, so closedness of the linear map supplies $u$. Project log-coordinate vectors to the kernel of active difference rows and finite-limit exponent rows. The correction is bounded, hence a late projection gives feasible $v$. Solve slope equations by rational linear programming (clear denominators), signs by binary elimination and log compatibility by gcd-free bases: split shared gcds until distinct bases are coprime, then vanishing rational log combinations are exact integer exponent equalities. This is polynomial in the binary input.

For exact attainment, start with empty support, and whenever one side of a binomial is supported, add both supports. The closure is contained in every zero's support. Reject a monomial supported there or inconsistent active sign/log constraints; otherwise realize the supported pairs and set the other coordinates to zero. For bounded monomial magnitudes impose all exponent rows nonpositive. Propagate forced zero rows to their pair partners, testing by linear programming. The sum of one feasible direction per nonforced row is negative precisely there, and compatibility of the forced pairs follows from the promised feasible mask. Otherwise send the mask, or sorted list of all masks of known count, through the verifier in Theorem~\ref{thm:codes}. Set $T=16(DU+L+s+1)$, where $D$ bounds total degrees, $U\ge1$ bounds $|u_i|$ from log coefficient bit lengths, and $L$ bounds the input size. This gives loss below $2^{-s-2}$ with polynomial-length compressed signed-power expressions. In nonattainment some integral slope is positive. With $M=U+T\max_i|v_i|$, some coordinate logarithm has absolute value at least $M-2U$; hence accurate dyadic output itself has length $\Omega(M)$. Approximate to $2^{-K}$ for $K=100(D+1)(M+L+s+1)$; the gradient on the enclosing cube is bounded by $8LD2^{2L+2D(M+1)}$. The mean-value bound preserves the required slack; log and exponential series with guard bits cost polynomial time in $K$ and input length. For polynomially bounded $D$ this charges actual printed length, while for binary large degrees only the compressed guarantee is polynomial. See Sections 160--163 of \cite{jointproof}.
\end{proof}

Zero infimum in this residual format is NP-complete even for quartics, including an explicit bijection between satisfying assignments and passing masks with no attained zeros. For a three-literal formula use residuals $t,x_i y_i-1,u_z-tz,z-u_z z$ (both $z=x_i,y_i$) and private clause residuals $d-u_{z_1}u_{z_2},du_{z_3}$. Put true literals at $t\to0$ and false ones at $1/t$. The mask equations force exactly one growing literal per variable and exclude three false literals per clause. Conversely any loss at most $1/256$ yields a satisfying assignment by taking the larger literal magnitude as false: its magnitude is above $1/2$, forcing $|u_z|\ge7/8$, and an all-false clause violates the last residual bound. No zero is possible because $t=0$ forces every $u_z$ and then every $z$ to vanish. The satisfying path at rational $t=1/(100(n+m+1))$ has polynomial length; thus a polynomial-time decoder measured in the length of a \emph{shortest} such witness, even on positive cases alone, would imply $\mathrm P=\mathrm{NP}$ by timeout and assignment verification. Sections 164--165 of \cite{jointproof} give the reduction and bit bounds in full.

\section{Structural selection without a known count}
\begin{corollary}[Unique sink or first-difference certificate]\label{thm:neighbor}
The uniqueness/known-count assumption in Theorems~\ref{thm:codes} and \ref{thm:binomial} may instead be replaced by a polynomial-time enumerable polynomial neighbor list such that exactly one passing word has no smaller passing neighbor in lexicographic order. The full guarantees persist. For affine passing words over $\mathbb F_2$, a polynomially enumerable set of shifts generating the unknown direction space through the passing shifts suffices. A distinct sufficient condition is that the count $k$ of possible pairwise first-difference positions is known and the projection onto these positions contains zero and every unit word; the set of positions itself need not be supplied.
\end{corollary}
\begin{proof}
Reject any passing word having a smaller passing neighbor. This is a deterministic unique-code verifier without following a path. In the affine case retain a shift iff the shifted word passes, form the reduced row-echelon basis, and use its basis shifts as neighbors; the all-pivot-zero word is the unique sink. In the last case verify $k$ increasing positions and passing words whose projections there are zero and the unit words, requiring agreement with the zero word before the corresponding position. These first differences certify the claimed set is the actual set. Projection there is injective, so the words and code are unique. By contrast, a deterministic membership-only verifier and reader required to select a unique code on all singleton and pair oracles must make at least $(2^n-1)/2$ queries on some singleton: if neither singleton transcript queries the other word, both persist on the pair, contradicting uniqueness or deterministic reading. Count covered unordered pairs. This is not a lower bound when the internal circuit description is supplied. See Sections 166--167 of \cite{jointproof}.
\end{proof}

\begin{corollary}[Separated monomial objectives from coefficients alone]\label{thm:monomial}
Let $p=c+\sum_i c_i x^{a_i}-\sum_j d_j x^{b_j}$ be an expanded sparse rational input with $c_i,d_j>0$, distinct nonzero exponent vectors, componentwise-even, linearly independent positive exponent rows $a_i$, and unique nonnegative weights $b_j=\sum_i w_{ji}a_i$ with pairwise disjoint supports $I_j=\{i:w_{ji}>0\}$. One can determine the extended infimum and attainment and recover exact or prescribed-accuracy witnesses without further polynomial minimization, although exact comparisons may be costly. A compressed approximate witness can be written in polynomial time without deciding finiteness. No extra tensor rank is required on the original source of Theorem~\ref{thm:explicitmenu}; the decoder uses the coefficients, not information from the fitted factors.
\end{corollary}
\begin{proof}[Proof map]
If the polynomial is constant, return that value and the zero vector. Otherwise absolute values cannot increase $p$. A rational right inverse of the positive exponent rows realizes any positive monomial values via logarithms. Each independent block, with $S=\sum_i w_i$, $y_i=c_i x^{a_i}/w_i$, and $K=d_j\prod_i(w_i/c_i)^{w_i}$, reduces by weighted AM--GM to $St-Kt^S$ at $t=(\prod_i y_i^{w_i})^{1/S}$, with equality for equal $y_i$. If $S<1$, use $t_*=K^{1/(1-S)}$ and value $(S-1)t_*$. If $S=1$, use infimum zero for $K\le1$ and $-\infty$ otherwise; $S>1$ gives $-\infty$. Unused positive rows have infimum zero. At finite infimum force all variables in negative-minimum blocks into the support. Neutral $S=K=1$ blocks with any supported positive row force all their rows' supports. Close under these rules and reject if any unused or $S=1,K<1$ row is supported. Otherwise assign the required positive values on surviving independent rows by the right inverse and set remaining coordinates to zero.

To produce one approximate power expression without comparing powers, let $D$ clear block weights and bound the numerator and denominator bits of $K^D$ by $H$ computed in binary. Use small $\epsilon=2^{-s}/(1+m)$ on unused rows, exact $t_*$ in negative-minimum blocks, and for $S=1$ choose $t=\epsilon+2^J\max(K-1,0)$, writing the max as $(K-1+\sqrt{(K-1)^2})/2$. If $K>1$, $K-1\ge2^{-H}/(2D)$, so choose $2^J>B(2D)^2 2^{2H}$ for $B=|c|+m+2^s+2$. The contribution is below $-B$ in the unbounded case and at most $\epsilon$ otherwise. For $S>1$ take $t=2^h>B$ with $(S-1)h\ge H+\lceil\log_2(S+1)\rceil$, so $Kt^{S-1}\ge S+1$ and the contribution is below $-B$. The right inverse gives the compressed rational-power expression, without expanding the powers. The full proof and exact attainment conditions are Sections 168--169 of \cite{jointproof}. This is a structured coefficient-side algorithm, not a general geometric readout.
\end{proof}

\section{Price-preserving blocks with redundant product lines}
We return from particular verifiers to the geometry of a general appended block, giving an exact criterion for one extra line and a sufficient elimination condition more broadly.
\begin{theorem}[Complementary elimination and the one-redundancy threshold]\label{thm:split}
Append to the explicit source of Theorem~\ref{thm:explicitmenu} a rational block with $m$ independent first slices spanning a paired-product space $V$ and an exact polynomial-bit rational $m$-term list. In each fitting field assume its $l$ product lines are finite and quantitatively separated: at plane distance $\eta$ their localization error is at most $C\eta$, their affine chart derivative conorm modulo $V$ at least $1/C$, and stable label tests and inverse bounds have polynomial logarithms. Take $m,l=o(d)$ by polynomial padding. If every $m$ distinct labels can be split into a middle-independent part and a last-independent part, each with singular value lower bound $1/C$ on unit representative columns, appending the block preserves the shifted exact prices, attainment switches, escape exponent, distinguished rank, surplus and sharp literal output laws. A test valid on some label in every such set is read from every constant-relative list. 

If $V$ has exactly $m+1$ labels, every set of $m$ labels linearly independent as paired products with the stated quantitative inverse bounds, write $r',s'$ for the spans of their respective factors. Universal transfer of the price across the original family holds exactly when $m+1-r'-s'\le1$; on this side the other guarantees persist.
\end{theorem}
\begin{proof}[Proof map]
Sections 170--172 of \cite{jointproof} use the mixed graph and chord bound to select $m$ distinct rounded new terms in a competitive list. Their old components are $O(Cb/\mu)$ for mixed residual $b$ and retained floor $\mu$. Let $U_0,U_1$ be the old/new middle columns of the first part; the map $P=U_0U_1^\dagger$ and its last-axis counterpart $Q$ on the second part have norms $O(Cb/\mu)$. Old first restriction with middle/last maps $[I,-P]$, $[I,-Q]$ kills the selected terms. Every changed entry on old first coordinates is mixed, so old residual $a$ becomes at most $a+O(b^2/\mu)$, squared at most $a^2+b^2/2$. The surviving budget is $j$, and concatenation gives exact price and attainment. Bounded maps preserve mass and ranks add. For the raw hard minor use the surviving extracted $F,L$ gauges and a Vandermonde contraction nonzero on each original middle vector. Old middle factors have bounded norm by the small shear; exceptional surviving new labels (at most $l$) may be unbounded, but zeroing their diagonal entries costs at most $l$ rank. Restoring the discarded terms and last shear costs at most $2m$ rank. Hence the raw contraction has rank at least $j-2m$ and is within $H'\lambda_*$ of rank $j-\gamma d+l+2m$, where $\log H'$ is polynomially bounded and $\lambda_*\le2^{-2^{\Omega(d^2)}}$. Since $l+4m=o(d)$, a nonzero minor of order $j-2m$ forces the original literal lower law.

Necessity of the one-redundancy threshold follows from a more general obstruction: for a minimally dependent set of $k$ paired products $x_i\otimes y_i$ with respective factor spans $r',s'$, a relation with all coefficients nonzero gives $X\perp Y$ for coordinate row spaces in the nondegenerate bilinear weighted form of \cite[Section 173]{jointproof}. The quotients $Y^\perp/X$ and $X^\perp/Y$ pair perfectly in dimension $k-r'-s'$. If this is at least two, choose two dual pairs and perturb the products exactly as in \cite[Sections 151--153]{jointproof}, realizing two old paired products with a single old first vector at net cost $m$. An attained selector with nonzero residual admits a strictly improving correction, refuting price transfer. If $k=m+1$ and $k-r'-s'\le1$, take a column basis of the middle factors. Orthogonality implies the complement spans the last factor space: a last row supported on the middle basis is necessarily zero. The two independent parts cover at least $m$ labels. If all $m+1$ labels occur, choose $m$ covered ones for elimination; if exactly $m$ occur, their paired products are conditioned independent and the whole-span argument of \cite[Sections 144--147]{jointproof} applies. The full proof and quantitative hypotheses are in \cite[Sections 173--174]{jointproof}.

For example, the symmetric $4\times4$ space with $X_{ii}=X_{0i}$ ($1\le i\le3$) has eight Boolean lines $zz^\top$ with $z=(1,x_1,x_2,x_3)^\top$, and dimension seven. Its unique parity relation has full support; the lower-weight four and their complements are independent sets, so seven slots suffice. Disjoint copies give $8^p$ product bases at $7p$ slots, not arbitrary interacting gates. Conversely the original circuit block's two accepting transversals differing on $t\ge2$ groups give a minimal relation with $k-r'-s'\ge t(4n-t+1)-4n-4\ge2$. Any changed input used by a gate changes at least two groups. Thus the original multiaccepting circuit block fails exact price transfer even though it gives valid reads. See \cite[Sections 175--176]{jointproof}.
\end{proof}

\section{Single-instance recovery or certified large output}
The multiple-code failure motivates encoding the verifier inside the existing source instead of appending a second block. This restores the calibrated guarantee for all short lists, with an explicit outcome on long lists.
\begin{theorem}[Direct recovery on every short competitive list]\label{thm:directlong}
Let $C$ be a satisfiable bounded-fan-in Boolean verifier of polynomial description size, with no accepting-count promise. On the explicit source of Theorem~\ref{thm:explicitmenu}, a polynomial-size construction preserves its field switches, rank/surplus, calibrated price structure, escape and literal output guarantees, with price recalibrated for the new encoding. For each constant-relative factor list, the packet read either returns an accepting input of $C$, or some term norm is at least $2^{2^{\Omega(d^2)}}$ and the literal reconstructed rational or Gaussian-rational array and any literal list representing it have length at least $2^{\Omega(d^2)}$. For literal rational or Gaussian-rational factors the read is polynomial time in construction and list lengths. Thus the read succeeds on every polynomial-length competitive factor list and on any admissible decomposition of a polynomial-length competitive array when its factors are available. On the certified long-list alternative, enumeration of all verifier bit strings gives a total decoder polynomial in the supplied literal length, but not direct recovery on those lists.
\end{theorem}
\begin{proof}[Proof map]
Replace the original output-switch predicate $\psi$ by $\psi\land C$ on disjoint inputs, using tautologies for unused wires. As $C$ is satisfiable, the switch truth is unchanged. Recompute the source price calibration and apply \cite[Sections 109--115]{jointproof}; there is no appended circuit block. In each actual isolated packet identify the paired labels, use the middle-side pivots and fixed tag/axis quotient and frame operations of \cite[Sections 66--67]{jointproof} to read the bit matrix $X$ and normalized branch trace $b$. No divergent first coefficient is needed. Try rounding the used diagonal entries of $X/b$ (real parts over either field), then verify. In the normalized address frame the tests in \cite[Section 69]{jointproof} give consistent bits with small errors $O(B\Delta/|b|^2)$ when $|b|^3>KB\Delta$, where $\Delta=B\epsilon h^p$, $h=|s|$, and $K$ accounts for the dimensions. The near-identity address change preserves these rounded values and the trace is invariant. If every read fails, all packets satisfy the actual small-branch inequality $|b|^3\le KB\Delta$. \cite[Section 70]{jointproof} then forces $h\le2w$ and $|\lambda|\le2(2w)^{2p}$; the row multiplier of \cite[Section 62]{jointproof} gives the large original term, and \cite[Section 115]{jointproof} forces the original raw determinant lower bound, even when the original $\psi$ was true. Rational pivot solves and comparisons cost polynomial time in input and actual literal list length. Increasing padding to put verifier input length at most $d$ makes $2^d$-time enumeration polynomial in the certified long input length. Detailed proof: Sections 177--179 of \cite{jointproof}.
\end{proof}

For sparse nonnegative input promised a Boolean zero, use the verifier checking vanishing by exact rational monomial evaluation on bits. For the binomial-square zero-infimum class of Theorem~\ref{thm:binomial}, use its polynomial-time mask verifier. This drops the mask-count and bounded-monomial promises on every polynomial-length competitive list in a single instance; on a long literal list the search fallback retains output-sensitive compressed recovery (and rational printing for polynomially bounded residual degree). Exact zero attainment is still decided by the support test. Numerical evaluation may discard identically canceled residuals, retaining the original verifier; over the reals the highest remaining homogeneous squares cannot cancel. These conclusions allow exponentially many witnesses but neither efficiently generate a short fit nor force direct reads on all long lists or general arbitrary-polynomial verifiers. See Section 180 of \cite{jointproof}.

\section{Overlapping monomial objectives and the cost of full direct recovery}
Two final refinements distinguish input-side tractability from genuine factor-side extraction. The first permits overlapping sparse terms; the second removes the long-list exception while explicitly relaxing the price information.
\begin{corollary}[Coupled reduced monomial equations]\label{thm:coupledmonomial}
Retain the independent componentwise-even positive exponent rows and nonnegative weights of Corollary~\ref{thm:monomial}, now allowing overlapping supports. For subcritical negative terms ($0<S_j=\sum_iw_{ji}<1$), the reduced infimum is uniquely attained in the used positive monomial coordinates $y_i=x^{a_i}$, with unused coordinates zero. Its values satisfy $c_i y_i=\sum_j w_{ji}d_j y^{w_j}$. Original attainment holds exactly when no unused row's support lies in the union of the used supports. Successive removal of a row occurring in only one negative term, merging coincident exponents, gives a polynomial-length shared rational-power formula if this exhausts all terms. When all optimal term values $t_j=d_j y^{w_j}$ instead are rational with a fixed polynomial bit bound, a unique deterministic verifier checks their fractions and the equations; Theorem~\ref{thm:codes} gives direct recovery on all competitive lists without a count promise.

More generally for arbitrary $S_j>0$, the extended infimum, attainment and witnesses can be determined by unique positive normalized equations and signs, of polynomial description with binary powers. No polynomial-time exact comparison is asserted. If $S_j\le1-\gamma$ uniformly with $1/\gamma$ polynomially bounded, a polynomial-size shared expression for prescribed-accuracy witnesses is computable in polynomial time. These coefficient-side procedures are separate from the list-side rational-term verifier.
\end{corollary}
\begin{proof}[Proof map]
By the log right inverse and absolute values reduce to $F=c+\sum_i y_i-\sum_jK_j y^{w_j}$, with $y_i=c_i x^{a_i}$ and $K_j=d_j\prod c_i^{-w_{ji}}$. Supercritical terms imply unboundedness along the all-ones ray. For $S_j\le1$ the Hessian of the negative monomial uses the nonnegative variance $\sum_i w_{ji}r_i^2-(\sum_iw_{ji}r_i)^2$, $r_i=h_i/y_i$. Join supports of critical terms into connected homogeneous components, including isolated vertices. For each component put $H_C=\sum_{i\in C}y_i-\sum_{j:S_j=1,\ I_j\subseteq C}K_j y^{w_j}$. On its unit simplex a unique strictly positive minimizer $v_C$ exists: a crossing term at a zero boundary improves by a power $t^a$ with $0<a<1$ against $O(t)$, and connectivity makes the variance strictly positive on nonzero tangents. Put $\lambda_C=H_C(v_C)$. The infimum is $-\infty$ if any $\lambda_C<0$ or a zero-$\lambda_C$ component meets a subcritical term. Otherwise touched components ($J$) have positive homogeneous coercive floors, and their combined objective has a unique positive stationary point $y_i=\sum_j K_jw_{ji}y^{w_j}$. Untouched components with positive floor vanish; zero-floor components minimize on their nonnegative rays. Force the variables supporting $J$, propagate any active neutral component to its full support and reject exactly if a positive-floor untouched row is supported there. Independent surviving exponent rows realize the required values by the right inverse. Set remaining entries to small positive values for approximate witnesses; use the unbounded ray when necessary.

Returning to unscaled $z_i=x^{a_i}$ in the all-subcritical case, remove a row appearing in a single term $-D z_i^a$: minimization replaces $c_i z_i-D z_i^a$ by $-(1-a)c_i(aD/c_i)^{1/(1-a)}/a$, recording the minimizing coordinate. Remaining exponent weights are restrictions divided by one minus removed weight, so shared power expressions have polynomial size. Rational $t_j$ give unique coordinates by linear sums, verified by gcd-free log equality. For general coupled equations the log update $T_i(u)=\log\sum_jK_j w_{ji}e^{w_j\cdot u}$ converges geometrically from any positive start: derivatives are substochastic, deficiencies at subcritical supports propagate along critical components over a compact invariant ball. If all sums are at most $1-\gamma$, global sup-norm contraction gives polynomially many steps for prescribed objective accuracy using the coefficient log bound. Evaluation or printing of the compressed expression may still cost more. See Sections 181--187 of \cite{jointproof}.
\end{proof}

\begin{theorem}[Direct recovery on all lists with a different price certificate]\label{thm:alllistvariant}
For a satisfiable polynomial-size Boolean verifier, the forward packet, separation and assembly estimates of Theorem~\ref{thm:explicitmenu} admit a distinct variant in which every competitive factor list at fixed relative factor directly yields an accepting input, including the long hard branch, with polynomial read time for literal factors. It preserves polynomial rank and construction size, distinguished rank and proportional surplus, independent field selectors, the objective and mass estimates, and cheap versus sharp exponential literal output distinction. It has positive attained donor prices, but does \emph{not} retain the exact rational affine or common field-independent baseline of the calibrated theorem. In particular the calibrated theorem and its short-list/direct-or-large alternative remain separate.
\end{theorem}
\begin{proof}[Proof map]
Sections 188--191 of \cite{jointproof} keep the original output lane $b$ and add masked verifier occurrences $Y$ with $Y^2=sY$, copy and cyclic clause tests at the nonzero packet scale $s$, without coupling $Y$ to $b$. Omit the calibrator; the enlarged forward menu and private-row count still give the separation margin. The small comparison has $b=X=0$, $Y=s\operatorname{diag}(\mathrm{bits})$ and exact verifier tests along the centered solves, leaving the same terminal defect; the cheap rational comparison uses $s=b=\xi$. In the normalized address frame, with $h=|s|>0$, the error is $\Delta\le B\epsilon h^p$. The divided bit errors, copy and clause residuals are $O(B\Delta/h^2)$, $O(B\Delta/h)$ and $O(B\Delta/h^3)$; all are uniformly small by the prefix tolerance. Division by the trace scalar and fixed-minor solves in the measured frame, whose change is near identity, round directly to an accepting input without any size-dependent fallback.

For fixed input a minimizing sequence for one isolated packet with error $O(Bw)$ cannot have $h\to0$: the bit test $b^2=\xi b$ in the limit gives $b=0$ or $b=\xi$, and the endpoint recurrence $s-b-((\xi-b)/16)^{2^{d^2-1}}=o(1)$ then gives a nonzero limit. Thus $|\lambda|$ has a positive instance-dependent lower bound; the normalized last matrix has bounded inverse, so contracting the bounded array by its duals bounds first factors in the pivot gauges. Compactness gives an actual donor optimum in each field. Reverse extraction and concatenation then give donor price $t_k^2+\eta_F$, $0\le\eta_F\le KB^2w^2$. The total squared price is $E_{j,F}=A_{j,F}-\omega m+\eta_F$, where $\omega>0$, $m$ is the encoded objective quantity in the original reduction and $A_{j,F}$ known. Choose polynomial padding so that $KB^2w^2/\omega<\kappa_o\Delta_o/(8B_{0,o})$, the original objective score rounding tolerance; the price still determines the same extended infimum at that precision. The extra offset need not be rational, equal across fields or known. The original verifier class and source hypotheses remain, so this does not solve direct recovery for arbitrary sparse polynomials.
\end{proof}
For the zero-infimum residual class of Theorem~\ref{thm:binomial}, unroll the mask verifier in Theorem~\ref{thm:alllistvariant}. Every competitive list now directly yields an accepted mask, without count or bounded-monomial promises and without long-list enumeration; the original exact-zero support test and compressed path, with the bounded-degree qualification for rational output, apply. See \cite[Section 191]{jointproof}.

\paragraph{A price isolating the witness root.}
Under the original calibrated source hypotheses, a polynomial-time modification of the objective circuit lets one exact squared price at any allowed budget isolate the single determinant root corresponding to a regularized, slightly tilted polynomial minimum, without an instruction to select the least root. In Sections 192--194 of \cite{jointproof} the specialized square-free determinant $\chi(z,b)$ has all distinct roots separated by more than $8\rho$, using the integer discriminant bound at $\rho=2^{-H^{100(n+1)}}$. Choose the terminal chain scale so the sphere-score bias contributes less than $\rho/8$ to the recovered critical value. The calibrated price relation $E=C_{j,\F}-\omega m$ is exact. Given $|\widehat E-E|\le\omega\kappa\rho/(8B_0)$, the estimate yields $z_0=B_0(1-(C_{j,\F}-\widehat E)/(\omega\kappa))$ within $\rho/4$ of the selected root. Dyadically round its center within $\rho/4$ and isolate on the resulting interval of radius $\rho$. Differentiating the local simple root branch gives each coordinate $x_i=\partial_{b_i}\chi/\partial_z\chi$; uniform nearby coercivity and the two directional comparisons of the minimum justify the derivative and identify the unique minimizer. Removing the tilt and applying the original cutoff and separation rounding preserves the prescribed finite or unbounded sublevel and attainment/escape recovery. The price itself may be irrational and expanded algebraic computation can be required.

For the separate all-list variant, fix the homogeneous quartic $f$ with sphere maximum $m$ and integer $D>1+\|f\|_1$. The coercive sextic $\|x\|^6-D\|x\|^4-f(x)$ has minimum $-4(D+m)^3/27$. Composing its nonzero value annihilator with $-4(D+Z)^3/27$ gives one for $m$ with separated roots on $[-D,D]$. The actual price ratio $(A_{j,\F}-E)/\omega=m-\eta_F/\omega$ can be made closer than one eighth of this separation by polynomial padding. Isolate $m$ and then compute $\eta_F=E-A_{j,\F}+\omega m$ exactly. Thus price information separates the offset after decoding; it does not remove that offset physically or restore an exact common rational baseline. Neither result asserts access to this price precision from every fixed-relative fit.

\section*{Relation to earlier work}
The possible nonexistence of a best low-rank tensor approximation is classical; de Silva and Lim~\cite{desilva} study this phenomenon and its geometric causes. Hillar and Lim~\cite{hillarlim} establish hardness of numerous tensor computations, and Shitov~\cite{shitov} relates exact tensor rank to polynomial-system feasibility over integral domains. The universality in the present article is different in scope: the objects optimized are ordinary Frobenius errors at specified budgets, often strictly positive, and the construction separates optimal value, attainment over the two fields, and output resources. The exact-rank universality result is not itself an assertion about such positive-error optimizer sets. Shitov's universality for nonnegative matrix factorizations~\cite{shitovnmf} also gives a geometric precedent in a distinct constrained factorization model.

The closest algorithmic comparison is relative-error tensor approximation by Song, Woodruff and Zhong~\cite{swz}. Their parameterized algorithm for rank-preserving approximation assumes bounds on the optimal factors and input precision in the finite-word setting, while their bicriteria algorithms allow rank inflation. The output bounds here concern existence of explicit rational or Gaussian-rational lists and the full reconstructed arrays at the original rank, including arbitrarily ill-conditioned factors and unattained infima. They do not imply a matching runtime. Our quantitative sextic argument uses standard effective real-algebraic ideas; quantitative bounds on points of semialgebraic sets are classical, for example Basu and Roy~\cite{basuroy}. The tensor-specific reduction uses approximate mode frames when the unfolding size exceeds the budget, rather than rounding unstable factors directly. The sharpness comparison is with the explicit lower bound of~\cite{alter}; it is not a claim that singly exponential real-algebraic estimates are new.

In algebraic complexity, Lehmkuhl and Lickteig~\cite{ll} bound approximation order of triadic decompositions over algebraically closed fields; Ganesh, Koiran and Oliveira~\cite{gko} give sharper bounds for classes specified by conditions on matrix slices. These study algebraic degeneration/error degree, not the binary size of finite near-optimal factor lists for arbitrary targets of positive squared infimum. The recent preprint of Ganz~\cite{ganz} concerns robust constant-factor border-cactus-rank hardness on binary graph tensors. Its gap and recovery setting is distinct from independently controlled attainment, exact price and fixed-relative literal-output bounds; we cite it as related work, not as an externally verified theorem for the present construction.

The use of moment matrices and Gram certificates to find real polynomial roots is also established, as surveyed by Laurent and Rostalski~\cite{laurent}; our indexed construction applies such a certificate to the selected determinant root and distinguishes an implicit indexed representation from an efficiently solvable expanded SDP. Randomized isolation of accepting inputs goes back to Valiant and Vazirani~\cite{vv}; the unique-code construction here realizes selection through ordinary tensor approximation geometry rather than proposing a new general isolation lemma. Exact binomial systems have a developed algebraic theory (Eisenbud and Sturmfels~\cite{es}) and polynomial-time nonzero solving algorithms (Grigoriev and Weber~\cite{gw}); gcd-free log equality is also established, as discussed by Rojas~\cite{rojas}. Theorem~\ref{thm:binomial} concerns paths approaching zero even without a zero, rather than just exact equations, and distinguishes polynomial-size compressed descriptions from their explicit output. The factor-space split in Theorem~\ref{thm:split} is a familiar type of matroid partition condition (Edmonds and Fulkerson~\cite{edmonds}); the new assertion is its quantitative effect on the approximation price and literal output. Ordinary rank itself is not generally additive under direct sums, as Shitov~\cite{directsum} proved. Accordingly our price-preservation result requires explicit elimination and gives a scoped failure of transfer when redundant product lines permit extra corrections. The weighted geometric-mean reductions for special sparse objectives also belong near geometric programming and nonnegative circuit-polynomial bounds, as in Ghasemi and Marshall~\cite{gm} and Iliman and de Wolff~\cite{idw}. Our contribution there concerns the stated exact attainment and witness-transfer classes, not the general convexity of weighted geometric means. These comparisons concern the stated results and models, not an assertion of absolute priority.

\section{Scope and further questions}
The universal upper bound and cited lower bound determine the literal worst-case exponent, not the runtime of finding such outputs. Theorems~\ref{thm:affine}--\ref{thm:twomax} are separate optimizer geometries; the polynomial-infimum comparator implication uses the earlier order guarantee. Theorems~\ref{thm:fields}--\ref{thm:precision} build independent field switches anew and recover noncompact objectives and witnesses at specified precision. Those particular covariance families do not inherit fixed-relative hardness. The separate construction in Theorem~\ref{thm:joint} provides the joint fixed-relative result conditional on the explicitly stated inherited source estimates. The spectral and fiber results provide direct recovery only on their stated classes. The specified fixed packet menu has a local analytic regular center, polynomial-size normalized calibration encoding and exact rational packet-plus-helper-plus-tail price. Theorem~\ref{thm:explicitmenu} supplies its outer rank, price, localization and hard/cheap transfer using the explicit source menu. An arbitrary polynomial objective can give an algebraic total price. Theorem~\ref{thm:codes} gives direct verifiable code reads without candidate enumeration, with exact price and output preservation under uniqueness, known exact count or structural singleton certificates. Independently, Theorem~\ref{thm:split} preserves prices for quantitatively separated finite blocks satisfying its factor-space split, and gives a read when the test is valid on at least one label in every $m$-set. Theorem~\ref{thm:directlong} removes the count promise on all short lists via a different source encoding; long lists may require search. Theorem~\ref{thm:alllistvariant} removes the long-list exception in a separate attained-donor variant, sacrificing exact rational and common field calibration. General direct geometric readout for arbitrary sparse objectives remains open; tight lower-bound or spectral value data are explicit hypotheses for the prescribed feasibility decoders. Unbounded program descriptions and bounded computational representations are different models.

\paragraph{AI provenance and verification.} Jonathan M. Alter directed this research, developed with ChatGPT and subjected to two independent AI-assisted mathematical reviews. No independent human verification or Lean formalization of the new results is claimed. The earlier lower bound is cited for the separate universal sharpness comparison. The explicit source construction of Theorem~\ref{thm:explicitmenu} rederives the joint theorem on its specified menu; the full technical arguments and precise dependencies are in the accompanying proof record.

\end{document}